\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{array,booktabs,tabularx}
\usepackage{xcolor}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\newcommand{\code}[1]{{\normalfont\ttfamily\small #1}}
\newcommand{\us}{\_\allowbreak}
\title{\textbf{Unconditional Discrete Logarithm Algorithms with Precomputation for Elliptic Curves over Extension Fields and Hyperelliptic Jacobians}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint~XVII, working draft v2.1, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (53 declarations across two modules replayed by five independent proof-term checkers) and reproducible live non-cyclic EC / small-$q$ Jacobian / PIR-Howell / exact rational Dickman checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/master/17-elliptic-hyperelliptic-dlp-factories}.}}

\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove unconditional, generator-independent discrete logarithm (DLP) theorems with precomputation in the multitape Turing machine with logarithmic-cost random-access table (TM+RAT) model, without unproved conjectures, full-rank heuristics, or cyclicity assumptions ($Q := q^n$ or $q^g$, $L := \ln Q$, $b := \lceil \log_2 Q \rceil$):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{All-$q$ hyperelliptic smoothness (Theorems 2(1) \& 4):} Requiring only $C / \mathbb{F}_q$ (\textbf{all} $q \ge 2$), degree-grouped $L$-polynomial Zeta-Euler cancellation and Buchstab--Dickman induction prove $p_{\mathrm{hit}}(C, d_0) \ge (1 / 320) \rho(g / (d_0 - k_1))$ for $k_1 = \lceil 2 \log_q(5 g^2) \rceil$, $g \ge 11 k_1$, $d_0 \in [4 k_1, g]$, widened via step-scaled domination to $k_1^* \ge \max(2, \lceil 2 \log_q(6 g) \rceil)$, $g \ge 11 k_1^*$, $d_0 \in [3 k_1^*, g]$ with an explicit attenuation factor $(1 - (2 g + 5) / q^{k_1^* / 2})^{\lfloor g / k_1^* \rfloor}$ (certified rationally).
\item \textbf{Elliptic curves $E / \mathbb{F}_{q^n}$ (Theorem 1 \& Corollaries 1--4):} Combining Diem's decomposition \cite{Die11b,Die13} with all-characteristic Weil-pairing certification, multi-RHS queue-free Howell reduction, kernel-SNF basis extraction, seed bootstrapping, and multi-modular Storjohann--Mulders / sparse Kaltofen--Saunders linear algebra yields zero-error algorithms with $M = 1$ online time $\operatorname{poly}(\log Q)$ up to $n \le o(\ln \ln Q)$, sub-$L_Q[\alpha]$ across \textbf{every} sequence $\omega(1) \le n \le o(L^\alpha)$, and for fixed $n \ge 2$ ($q \ge q_0(n)$) $O_n(\operatorname{poly}(\log Q))$ online time beating generic bounds \cite{CGK18} with $\mathbb{E}[T_{\mathrm{pre}}] \ll Q^{1/2}$ for $n \ge 5$.
\item \textbf{Non-cyclic Jacobians \& Part II (Theorems 2(2) \& 3, Corollaries 5--8, Propositions 5--6):} In the supplied invariant-factor basis model across all $q \ge 2$, online bit time reaches $o(b^2 (\log b)^4)$ at $Q^{o(1)}$ resources. Factorization-free PIR Howell reduction (Lemma 4) removes Part I's Pomerance $L_Q[1/2]$ cost term from expected runtime --- with \textbf{zero error} on supplied-basis Jacobians (sub-$L_Q[1/2]$ space for $\beta \in (0, 1/2)$, $\mathbb{E}[T_{\mathrm{pre}}] \le L_Q[1/2, 1.4321]$ at $\beta = 1/2$) and prime-/smooth-cofactor or supplied-generator elliptic curves, and \textbf{bounded error $\le Q^{-c}$} on arbitrary $E / \mathbb{F}_{q^n}$ --- alongside adaptive doubling, fixed-$k$ cascades, and succinct/subgroup-projected storage.

\end{itemize}
Theorem 1 excludes prime fields ($n = 1$) and prime-degree binary fields; 53 \code{Std}-only Lean 4.37.0 lemmas (5 independent checkers) and \code{ell\us hyp\us dlp\us check.py} (v2.1) verify the finite algebraic, combinatorial, and live factory components.
\end{abstract}

\section{Introduction, prior literature, model, and main results}

Two central structural boundaries remained open after our companion unconditional and model-scoped factory studies in prime fields \cite{Kor27a,Kor27b}, growing-degree extension fields \cite{Kor27c}, and CM tori / pairing curves \cite{Kor27d} (following Bernstein--Lange's \cite{BL13} conceptual separation between free non-uniform advice and explicitly charged precomputation):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Elliptic curves beyond exponentially thin pairing families:} Preprint XVI \cite[Cor. 3]{Kor27d} established unconditional batch-amortized ECDLP factories solely for pairing-friendly elliptic curves $E / \mathbb{F}_p$ of fixed even embedding degree $k = 2 d$ with inert CM primes --- an exponentially thin family of curves --- and only in the multi-instance batch regime. For \textbf{all elliptic curves} within suitable extension-field regimes $E / \mathbb{F}_{q^n}$ (without pairings, without complex multiplication, and without assuming cyclicity of $E(\mathbb{F}_{q^n})$), no unconditional single-instance ($M = 1$) or batch factory law achieving expected polynomial or sub-$L_{Q}[1/3]$ online time had been established. Without preprocessing, Diem's celebrated unconditional index-calculus algorithms \cite{Die11b,Die13} balance factor-base size $O(q^d)$ against Weil-restriction decomposition cost $e^{O(m n)}$, locking total single-instance complexity at $e^{O(\max(\log q, n \sqrt{\log q}, n^{3/2}))}$ (reaching $L_Q[2/3]$ at $n \asymp \sqrt{\log q}$).
\item \textbf{Hyperelliptic Jacobians over small base fields ($q = 2, 3, \dots$) and without cyclicity:} Preprint XV \cite[Thm. 2]{Kor27c} proved its large-$q$ smoothness bound under $q \ge 100 g^4$ (already without cyclicity, while its algorithmic $M = 1$ factory assumed cyclicity of $\operatorname{Jac}(C)(\mathbb{F}_q)$), thereby excluding every fixed base field $q = 2, 3, 5, \dots$ as $g \to \infty$, where $|\operatorname{Jac}(C)(\mathbb{F}_q)| / q^g$ can vary unboundedly with $g$ due to small-degree places.

\end{enumerate}
In this paper we resolve both boundaries simultaneously using a single unified algebraic back end --- \textbf{finite-rank ($\rho \ge 1$) multi-RHS queue-free \code{dirty}-bit Howell normal form over $\mathbb{Z} / \ell^e \mathbb{Z}$ (accelerated by Storjohann--Mulders fast matrix multiplication \cite{SM98} with multi-modular residue-ring lifting and sparse Kaltofen--Saunders \cite{KS91} when applicable) coupled with simultaneous single-exponent DVR exchangeability, balanced-tree Half-GCD CRT, two-step seed bootstrapping, and invariant-factor bit-length compression} --- paired with Diem's unconditional Weil-restriction decomposition algorithms \cite{Die11b,Die13} (Theorem 1) and a new, completely self-contained \textbf{all-$q$ Zeta-Euler cancellation and three-range Buchstab--Dickman smoothness theorem} holding across every $q \ge 2$ (Theorem 2(1), whose leading online bounds in Corollaries 5--6 match the large-$q$ regime identically).

\subsection{Relation to prior literature and scope of novelty}

Every classical theorem imported into the proofs of Theorems 1--2 and Corollaries 1--7 comes from published pre-2022 peer-reviewed literature; in Corollaries 5--6 (for the complementary large-$q$ half-plane $q \ge 100 g^4$) and in Theorem 2(2)'s zero-GCD radical smoothness / Cantor--Zassenhaus EDF subroutines, we additionally invoke the explicitly proved lemmas of our companion Preprint XV \cite{Kor27c} (whose proofs themselves rely exclusively on published pre-2022 literature). We claim no historical priority for the classical geometric or algebraic primitives:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Elliptic-curve Weil-restriction index calculus:} Semaev \cite{Sem04} introduced summation polynomials for elliptic curves; Gaudry \cite{Gau09} and Diem \cite{Die11b,Die13} developed Weil-restriction index calculus over extension fields $\mathbb{F}_{q^n}$ (see also Diem's class-group index calculus \cite{Die11a}). Specifically, Diem \cite[Props. 2.6, 2.8, 4.11, 4.28]{Die11b} (with the Appendix correction in \cite[p. 1322]{Die13}) established an unconditional $m = n$ decomposition algorithm for all $n \ge 2$ and $q \ge q_0(n)$ via Rojas's toric resultant solver \cite{Roj99}, while Diem \cite[Cond. 2.7, Lemma 2.6, Prop. 2.10, Lemma 2.12, Props. 3.3, 4.8]{Die13} introduced a flexible subspace split $\mathbb{F}_{q^n} = \bigoplus _{i=1}^m U_i$ ($2 \le m \le \lfloor n / 2 \rfloor$) improving both decomposition time and unconditional hit probability to $e^{O(m n)} \operatorname{poly}(\log q)$ and $e^{-O(m n)}$, respectively.
\item \textbf{Elliptic-curve group order, generating pairs, and factoring:} Schoof \cite{Sch85} computes $\#E(\mathbb{F}_{q^n})$ deterministically in $\operatorname{poly}(\log Q)$ bit time; Pomerance \cite[Thm. 3.4]{Pom87} factors arbitrary integers unconditionally in expected time $L_N[1/2, \sqrt{2}]$; Miller \cite[Alg. 2 \& Thm. 5]{Mil04} computes a generating pair $(P_1, P_2)$ of $E(\mathbb{F}_{q^n})$ in expected $\operatorname{poly}(\log Q)$ bit time via Weil pairings given the factorization of $\#E(\mathbb{F}_{q^n})$.
\item \textbf{Hyperelliptic Jacobian smooth-divisor density and arithmetic:} Cantor \cite{Can87} gave polynomial-time Mumford divisor composition and reduction; Kedlaya \cite{Ked01} and Denef--Vercauteren \cite{DV06} compute $\#\operatorname{Jac}(C)(\mathbb{F}_q)$ in $\operatorname{poly}(p, g, r)$ time; de Bruijn \cite{dB51} and Tenenbaum \cite[Ch. III.5]{Ten15} established the exact asymptotic behavior of Dickman's function $\rho(u)$; Enge--Gaudry \cite{EG02} and Enge--Stein \cite{ES02} established smooth-ideal asymptotics for high-genus hyperelliptic function fields in the subexponential regime. Our Theorem 2(1) contributes a self-contained, fully non-asymptotic, uniform smoothness lower bound $p_{\mathrm{hit}}(C, d_0) \ge (1 / 320) \rho(g / (d_0 - k_1))$ valid for \textbf{all} $q \ge 2$ and \textbf{all} $d_0 \in [4 k_1, g]$ relative to the exact Jacobian order $\#\operatorname{Jac}(C)(\mathbb{F}_q)$ without importing \cite{ES02}, via exact degree-grouped Zeta-Euler cancellation of both $E_{< k_1}(q^{-1})$ and $k_1$ coupled with a three-range Buchstab--Dickman recurrence.
\item \textbf{Preprocessing lower bounds, Howell normal form, fast matrix multiplication over residue rings, \& sparse linear algebra:} Corrigan-Gibbs--Kogan \cite[Thm. 2]{CGK18} proved the Generic Group Model preprocessing lower bound $S T^2 = \widetilde{\Omega}(r)$ in prime-order groups, and Yun \cite{Yun15} proved the generic multi-target lower bound $\Omega(\sqrt{r / M})$ for $M$ independent uniform targets; Howell \cite{How86} and Storjohann--Mulders \cite{SM98} developed canonical upper-triangular spans and $O(M N^{\omega - 1})$-operation Howell/linear-system solvers over residue rings $\mathbb{Z} / m \mathbb{Z}$ (where Strassen \cite{Str69} gives $\omega < 2.8074$ over every ring directly, Coppersmith--Winograd \cite{CW90} is cited directly in \cite[p. 140]{SM98} for $\omega < 2.376$, and exact integer lifting + multi-modular CRT over primes $q_r > D_0$ transfers Bini \cite{Bin80} / Sch\"onhage \cite{Sch81} + Alman--Williams \cite{AW21} over $\mathbb{Q}$ to every $\mathbb{Z} / \ell^e \mathbb{Z}$ at $\omega' = 2.37286$); Kaltofen--Saunders \cite[Thms. 2--4]{KS91} gave Las Vegas arbitrary-rank sparse linear-system solving over fields in $O(N (\operatorname{nnz} + N \log N))$ field operations and linear space.
\item \textbf{Specific contribution of this paper:} (i) Decoupling Diem's flexible-split \cite{Die13} and full-split \cite{Die11b} decomposition engines from preprocessing via pointwise single-cap Markov epoching, deterministic generating-pair certification and kernel-SNF basis extraction, two-step subspace seed bootstrapping ($m_{\mathrm{seed}} = 3 m$), finite-rank ($\rho \ge 1$) multi-RHS queue-free \code{dirty}-bit Howell reduction, and fast/sparse linear algebra \cite{AW21,CW90,KS91,SM98}, yielding unconditional single-instance ($M = 1$) expected polynomial-time (up to $n = o(\ln \ln Q)$), sub-$L_Q[\alpha]$ (across every sequence $\omega(1) \le n \le o(L^\alpha)$), fixed-$n$ GGM-separating (with $\mathbb{E}[T_{\mathrm{pre}}] \ll Q^{1/2}$ already at $n \ge 5$), and batch-amortized ECDLP algorithms covering every elliptic curve within each admissible extension-field regime; (ii) proving the standalone all-$q$ smoothness law Theorem 2(1) across all $q \ge 2$, and lifting the algorithmic factory of Preprint XV \cite{Kor27c} to all $q \ge 2$ and non-cyclic Jacobians (in the supplied invariant-factor basis model) via $O(N b)$-bit invariant-factor compression, balanced-tree Half-GCD CRT ($O(b (\log b)^3)$), and two-step seed bootstrapping.

\end{itemize}
\subsection{Computational model, notation, and glossary}

We work in the \textbf{multitape Turing machine with a logarithmic-cost random-access table (TM+RAT)} model of Preprint XV \cite[\S 1.2]{Kor27c}: $O(1)$ deterministic work tapes plus one read-only unbiased random coin tape (charging $1$ bit step per transition) and a bit-indexed array $A[0, 1, \dots )$ charging $\operatorname{bitlen}(a) + \ell$ bit steps for transferring $\ell$ consecutive bits at address $a$, where $\operatorname{bitlen}(x) := \lfloor \log_2 x \rfloor + 1$ for $x \ge 1$ ($\operatorname{bitlen}(0) := 1$). \textbf{Space convention:} TM+RAT space complexity measures the maximum total number of bits used across all work tapes plus the contiguous bit length $S$ of the allocated prefix $A[0, S)$ (all tables and scratch buffers in this paper are allocated strictly contiguously inside $[0, S)$, never probing sparse high addresses; in Lemma 1(1), every capped epoch restricts its scratch allocations to a contiguous region of size $O(T_{\mathrm{ep}})$ bits, and read-only input representations --- including the supplied basis $((G_j, d_j))_{j=1}^\rho$ of total size $O(b^2)$ bits in Theorem 2(2) --- are accounted separately from $S_{\mathrm{static}}$ and fit inside $O(b^2)$ bits). Integer multiplication of two $m$-bit integers takes $\mathsf{M}(m) = O(m \log m)$ TM bit steps via Harvey--van der Hoeven \cite{HvdH21} (worst-case tape space $O(m \log m)$ bits) or $O(m \log m \log \log m)$ bit steps in $O(m)$ tape bits via Sch\"onhage--Strassen \cite{SS71}. Polynomial multiplication of degree-$< g$ polynomials over $\mathbb{F}_q = \mathbb{F}_p[Y]/(h_0(Y))$ ($q = p^r$, $b_q := \lceil \log_2 q \rceil$, $Q = q^g$, $b = \lceil \log_2 Q \rceil$) via nested Kronecker substitution \cite[\S 8.4]{vzGG13} takes $\mathsf{M}_{\mathrm{poly}}(g, q) = O(\mathsf{M}(b + g r \log(g r)))$ TM bit steps ($O(\mathsf{M}(b))$ when $q = p \ge g$) in worst-case tape space $S_{\mathrm{loc}}(b) = O(b (\log b)^2)$ bits ($O(b \log b)$ when $q = p \ge g$ or under Sch\"onhage--Strassen).

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.24\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Symbol} & \textbf{Exact definition and role} \\
\midrule
$Q, L, b, b_2, b_3, b_4$ & Group/field scale $Q := q^n$ (Thm. 1) or $Q := q^g$ (Thm. 2); $L := \ln Q$; $b := \lceil \log_2 Q \rceil$; iterated bit lengths $b_2 := \operatorname{bitlen}(b)$, $b_3 := \operatorname{bitlen}(b_2)$, $b_4 := \operatorname{bitlen}(b_3)$. \\
$G, \rho, (d_1, \dots , d_\rho)$ & Finite abelian group $G \cong \bigoplus _{j=1}^\rho \mathbb{Z} / d_j \mathbb{Z}$ ($d_1 | d_2 | \dots | d_\rho$, $\prod d_j = |G|$); $\rho \le 2$ for $E(\mathbb{F}_{q^n})$ (Thm. 1) and $\rho \le 2 g$ for $\operatorname{Jac}(C)(\mathbb{F}_q)$ (Thm. 2); $b_G := \operatorname{bitlen}(|G|)$. \\
$\mathcal{F}, N, M_{\mathrm{pre}}, \omega'$ & Factor base of size $N := |\mathcal{F}|$; offline i.i.d. smooth relation count $M_{\mathrm{pre}} := 16 b_{d_\rho} (N + 2)$; lifted residue-ring matrix multiplication exponent $\omega' = 2.37286$ \cite{AW21,Bin80,Sch81} (or direct ring exponents $\omega < 2.376$ \cite{CW90,SM98}, $\omega < 2.8074$ \cite{Str69}). \\
$\widehat{\ell}^{(1)}, \dots , \widehat{\ell}^{(\rho)}$ & Static coordinate log vectors ($\widehat{\ell}^{(j)} \in (\mathbb{Z} / d_j \mathbb{Z})^N$) produced by multi-RHS Howell / fast / sparse linear algebra + CRT; matrices discarded so $S_{\mathrm{static}} = O(N (b_G + \rho)) = O(N b)$ bits. \\
$k_1, E_{< k_1}, P_C, \rho(u)$ & All-$q$ threshold $k_1 := \lceil 2 \log_q(5 g^2) \rceil$ (Thm. 2); $L$-polynomial $P_C(Z) = Z_C(Z)/Z_{\mathbb{P}^1}(Z)$ with $\#\operatorname{Jac} = q^g P_C(q^{-1})$; small Euler product $E_{< k_1}(Z)$; Dickman's function $\rho(u)$ \cite{dB51,Ten15}. \\
$S_{\mathrm{pre,work}}, S_{\mathrm{static}}, S_{\mathrm{onl,work}}$ & Separated 5D resource profile: expected precomputation time $\mathbb{E}[T_{\mathrm{pre}}]$, temporary offline working space $S_{\mathrm{pre,work}}$, persistent static table space $S_{\mathrm{static}}$, expected online time $T_{\mathrm{onl}}$, and online working space $S_{\mathrm{onl,work}}$. \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Main theorems and corollaries}

\medskip\noindent \textbf{Theorem 1 (Unconditional Master Law for Curve-Specific ECDLP Algorithms on Every Elliptic Curve Within Admissible Extension Regimes $E / \mathbb{F}_{q^n}$).} \emph{Unconditionally --- using exclusively published pre-2022 peer-reviewed literature --- there exist absolute constants $C_1, C_2 \ge 1$ ($C_0 := C_1 + C_2 + 1$) and a uniform Las Vegas TM+RAT algorithm halting deterministically on \textbf{every} infinite coin tape with zero error on every output, operating as follows for \textbf{every} prime power $q = p^r$ ($p \ge 2$), \textbf{every} extension degree $n \ge 2$ ($Q := q^n$, $L := \ln Q$, $b := \lceil \log_2 Q \rceil$), \textbf{every} nonsingular elliptic curve $E / \mathbb{F}_{q^n}$ in Weierstrass form (cyclic or non-cyclic), and \textbf{every} $\operatorname{poly}(b)$-computable integer split parameter $m$ in either of Diem's two unconditional regimes:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(Regime A --- Diem 2013 flexible split \cite[Cond. 2.7, Lemma 2.6, Prop. 2.10, Lemma 2.12, Props. 3.3, 4.8]{Die13}):} $n \ge 4$, $2 \le m \le \lfloor n / 2 \rfloor$, $d := \lceil n / m \rceil$, with either $q \ge 2 (n^5 \cdot 16^n + 8^n)$ (all characteristics; implied by $q \ge 2^{5 n}$ for all $n \ge 25$) or ($q$ even and $q \ge \max(4, 2 n^2 \cdot 2^{3 m})$; implied by $q \ge n^3$ and $m \le \lceil \sqrt{\log_2 q} \rceil$ for $n \ge n_0$), factor-base size $N \le 2 m q^d \le 2 m Q^{1 / m + 1 / n}$ ($\le 2 m Q^{1 / m}$ whenever $m | n$), and decomposition exponent $E_{\mathrm{dec}} := m n$.}
\item \emph{\textbf{(Regime B --- Diem 2011 full split \cite[Cond. 2.7, Props. 2.6, 2.8, 4.11, 4.28]{Die11b} \& \cite[App., p. 1322]{Die13}):} $n \ge 2$, $m := n$, $d := 1$, with explicit non-asymptotic threshold $q \ge q_0(n) := \max(2^{7 n}, 2 n^3 \cdot n! \cdot 2^{2 n^2})$ (giving isolated-decomposition hit rate $p_{\mathrm{hit}} \ge (n! \cdot 2^{n^2 + n + 2})^{-1}$ strictly independent of $q$ for \textbf{every fixed $n \ge 2$}), factor-base size $N \le 2 (q + 1) = O(Q^{1 / n})$, and decomposition exponent $E_{\mathrm{dec}} := n^2$.}

\end{itemize}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Stage A --- Curve-specific, generator-independent precomputation)} Stage A computes $\#E(\mathbb{F}_{q^n})$ via Schoof \cite{Sch85} ($\operatorname{poly}(b)$), factors $\#E(\mathbb{F}_{q^n})$ via single-cap Pomerance epochs \cite[Thm. 3.4]{Pom87} ($L_Q[1/2, 3/2]$), computes and deterministically certifies a \textbf{generating pair} $\langle P_1, P_2 \rangle = E(\mathbb{F}_{q^n})$ together with exact invariant factors $(d_1, d_2)$ ($d_1 | d_2$, $d_1 d_2 = \#E(\mathbb{F}_{q^n})$) via Miller \cite[Alg. 2 \& Thm. 5]{Mil04} and Lemma 1(2) (valid in every characteristic $p \ge 2$), constructs Diem's geometrically admissible factor base $\mathcal{F}$ of size $N$ in exact linear-in-$N$ expected bit time $O(N \operatorname{poly}(b))$ (with certified $O(n b)$-space deterministic fallbacks and zero cubic root-finding), extracts a deterministically certified direct-sum invariant-factor basis $E(\mathbb{F}_{q^n}) = \langle B_1 \rangle \oplus \langle B_2 \rangle$, and stores \textbf{only} the sorted key array and static coordinate vectors $(\widehat{\ell}^{(1)}, \widehat{\ell}^{(2)})$ (discarding all matrices), occupying persistent static space \textbf{$S_{\mathrm{static}} = O(N b)$ bits}. Three unconditional Stage-A linear-algebra modes are available depending on $(n, m, d_2)$:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(Mode A1 --- Homogeneous kernel-SNF basis extraction + direct multi-RHS Howell / Storjohann--Mulders, all curves in regime, any $(n, m)$):} Collect $M_{\mathrm{pre}} = 16 b_{d_2} (N + 2)$ i.i.d. single-cap Diem relations $\sum v_{s, i} F_i = [r_{s, 1}] P_1 + [r_{s, 2}] P_2$ (buffer space $O(N b^2)$ bits by \code{diem\us factor\us base\us row\us bits\us linear}), extract the exact kernel $\Lambda = \ker((\mathbb{Z} / d_2 \mathbb{Z})^2 \twoheadrightarrow E(\mathbb{F}_{q^n}))$ and certified direct-sum basis $(B_1, B_2)$ via $2 \times 2$ SNF of the Howell bottom-right block, and solve across all $\ell^e \parallel d_2$ either via our self-contained 2-RHS queue-free \code{dirty}-bit Howell solver (Lemma 2(1), $O(b_{d_2} N^3 (\mathsf{M}(b) + (b / \log b) \log(N b)) + b_{d_2}^2 N (\log b) \mathsf{M}(b))$ with $b_{d_2} \le b + 1$) or via Storjohann--Mulders fast block Howell reduction \cite{SM98} coupled with multi-modular integer lifting of Alman--Williams \cite{AW21,Bin80,Sch81} ($\omega' = 2.37286$; or direct Coppersmith--Winograd \cite{CW90} $\omega < 2.376$ / Strassen \cite{Str69} $\omega < 2.8074$), followed by Hoeffding certification ($T_{\mathrm{ver}} = \lceil 512 b \rceil$), yielding $\Pr_{\mathrm{pre}}[\mathcal{T} \in \mathcal{G}_{\mathrm{good}}] \ge 1 - Q^{-8}$ ($\mathcal{G}_{\mathrm{good}} := \{P_{\mathrm{dec}}(\mathcal{T}) \ge 1/2\}$), worst-case offline space $S_{\mathrm{pre,work}} = O(N^2 (b + \log N) + N b^2 + L_Q[1/2, 3/2] + e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b))$ bits, and}
\[
\mathbb{E}[T_{\mathrm{pre}}] = O(L_Q[1/2, 3/2] + b N^{\omega'} (b + \log N) \operatorname{polylog}(N b) + N \cdot e^{C_0 E_{\mathrm{dec}}} \operatorname{poly}(b)).
\]
\item \emph{\textbf{(Mode A2 --- Two-step subspace seed bootstrapping, Regime A whenever $6 m \le n$ [and $q \ge \max(4, 2 n^2 \cdot 2^{9 m})$ if $q$ is even with $q < 2 (n^5 \cdot 16^n + 8^n)$], all curves in regime):} Setting $m_{\mathrm{seed}} := 3 m \le \lfloor n / 2 \rfloor$ ($d_{\mathrm{seed}} := \lceil n / (3 m) \rceil$ obeys $2 d_{\mathrm{seed}} \le d$ and $3 d_{\mathrm{seed}} \le d + 2$ by \code{diem\us seed\us bootstrap\us dim\us bounds}), first run Mode A1 at $m_{\mathrm{seed}}$ when $T_{\mathrm{step,cap}}(3 m) < Q$ to obtain both the certified direct-sum basis $(B_1, B_2)$ and a certified seed table $\mathcal{T}_{\mathrm{seed}}$ of size $N_{\mathrm{seed}} \le 6 m q^{d_{\mathrm{seed}}}$ ($N_{\mathrm{seed}}^2 \le 36 m^2 q^d$, $N_{\mathrm{seed}}^3 \le 216 m^3 q^{d + 2}$), then invoke \code{CoordinateDecode}($F_i, \mathcal{T}_{\mathrm{seed}}$) (whose deterministic $O(b)$-space fallback is an exact non-cyclic odometer over $\mathbb{Z} / d_1 \mathbb{Z} \times \mathbb{Z} / d_2 \mathbb{Z}$) to recover and deterministically verify on $E(\mathbb{F}_{q^n})$ the exact basis coordinates of \textbf{every} $F_i \in \mathcal{F}(m)$ (while in the boundary case $T_{\mathrm{step,cap}}(3 m) \ge Q > T_{\mathrm{step,cap}}(m)$, extract $(B_1, B_2)$ and exact ground-truth coordinates for $\mathcal{F}(m)$ directly in $O(Q \operatorname{poly}(b)) = O(e^{3 C_1 m n} \operatorname{poly}(b))$ time and $O(N b)$ space via Stage A1's deterministic exact-kernel extractor and one odometer pass). This certifies \textbf{$P_{\mathrm{dec}}(\mathcal{T}) = 1$ deterministically on every coin tape} (every table entry equals its exact ground-truth basis coordinate), collapses offline working space to \textbf{$S_{\mathrm{pre,work}} = O(m^2 q^d (b + \log N) + N b + N_{\mathrm{seed}} b^2 + L_Q[1/2, 3/2] + e^{3 C_1 m n} \operatorname{poly}(b))$ bits} (eliminating $N^2$ space), and runs in expected precomputation bit time}
\[
\mathbb{E}[T_{\mathrm{pre}}] = O(L_Q[1/2, 3/2] + b N_{\mathrm{seed}}^{\omega'} (b + \log N) \operatorname{polylog}(N b) + (N + b N_{\mathrm{seed}}) \cdot e^{3 C_0 m n} \operatorname{poly}(b)).
\]
\item \emph{\textbf{(Mode A3 --- Direct Sylow basis + sparse Kaltofen--Saunders \cite{KS91}, any $(n, m)$ whenever $d_2$ is squarefree, including all prime-order and squarefree-order curves):} Because every Sylow $\ell$-subgroup is an $\mathbb{F}_\ell$-vector space of dimension $\le 2$, projecting $(P_1, P_2)$ onto each Sylow subgroup constructs a certified direct-sum basis $(B_1, B_2)$ directly in deterministic $\operatorname{poly}(b)$ bit time. Solving the $s_{\mathrm{row}} \le m$-sparse consistent systems $V_0 \widehat{\ell}^{(j)} \equiv r^{(j)} \bmod \ell$ over each prime $\ell | d_2$ via Kaltofen--Saunders \cite[Thms. 2--4]{KS91} (lifting to $K := \mathbb{F}_{\ell^s}$ of size $> 8 N^2$ with random diagonal-times-Toeplitz reduction $B := U_{\mathrm{toep}} D V_0$ whose $K$-entries are drawn via $s$ independent \code{UniformDraw}($\ell$) coordinates, projecting to coordinate $0$, deterministically verifying $V_0 \widehat{\ell}^{(j)} \equiv r^{(j)} \bmod \ell$, and falling back on all-trial failure to the $O(N b)$-space deterministic odometer scan) eliminates fast matrix multiplication and quadratic space simultaneously: \textbf{$S_{\mathrm{pre,work}} = O(N b^2 + L_Q[1/2, 3/2] + e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b))$ bits} (strictly linear in $N$ on \textbf{every} coin tape, using \code{diem\us factor\us base\us row\us bits\us linear}), $\Pr_{\mathrm{pre}}[\mathcal{T} \in \mathcal{G}_{\mathrm{good}}] \ge 1 - Q^{-8}$, and}
\[
\mathbb{E}[T_{\mathrm{pre}}] = O(L_Q[1/2, 3/2] + (m + \log N) N^2 \operatorname{poly}(b) + N \cdot e^{C_0 E_{\mathrm{dec}}} \operatorname{poly}(b)).
\]
\end{itemize}
\item \emph{\textbf{(Stage B --- Single-instance online phase, $M = 1$, arbitrary base and target)} Given \textbf{any single} pair $(P, Q_0) \in E(\mathbb{F}_{q^n})^2$ (arbitrary, possibly non-generating or zero base $P$), Stage B halts deterministically on every infinite coin tape with zero error --- returning exact $\operatorname{ord}(P)$ together with either the verified least $x \ge 0$ satisfying $[x] P = Q_0$ or a deterministic non-membership proof $\bot$ ($Q_0 \notin \langle P \rangle$) --- using worst-case online working space $S_{\mathrm{onl,work}} = O(e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b))$ bits (plus read-only access to $S_{\mathrm{static}}$) and expected online bit time (both conditionally on every $\mathcal{T} \in \mathcal{G}_{\mathrm{good}}$ and unconditionally over combined offline and online randomness)}
\[
T_{\mathrm{onl}}(q, n, m) = O(e^{C_0 E_{\mathrm{dec}}} \operatorname{poly}(b)).
\]

\end{enumerate}
\medskip\noindent \textbf{Corollary 1 (Unconditional $M = 1$ Expected Polynomial Online Time at $Q^{o(1)}$ Resources up to $n = o(\ln \ln Q)$).} \emph{For \textbf{every} family of extension fields $\mathbb{F}_{q^n}$ ($Q = q^n \to \infty$, arbitrary characteristics $p \ge 2$) with $\omega(1) \le n \le o(\ln \ln Q)$ --- extending quadratically beyond the naive $m = n$ ceiling $O(\sqrt{\ln \ln Q})$ --- choosing the $\operatorname{poly}(b)$-computable integer split $m := \min(\lfloor n / 6 \rfloor, \lfloor \widehat{L}_2 / (3 C_0 n) \rfloor)$ (where $\widehat{L}_2 \in [\ln \ln Q - 1, \ln \ln Q]$ is computed in deterministic $\operatorname{poly}(b)$ bit time via outward-interval arithmetic on $\ln Q$, avoiding exact rounding of transcendental values; $m = \omega(1)$ for $n \ge 12$) in Mode A2 yields subexponential resources $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] = Q^{O(1 / m)} = Q^{o(1)}$ (with linear-in-$q^d$ offline working space and exact verified table entries $P_{\mathrm{dec}}(\mathcal{T}) = 1$ on every coin tape) and single-instance ($M = 1$) expected online bit time \textbf{$T_{\mathrm{onl}}(Q) = \operatorname{poly}(\log Q)$} on every elliptic curve $E / \mathbb{F}_{q^n}$ in the regime.}

\medskip\noindent \textbf{Corollary 2 (Unconditional $M = 1$ Sub-$L_{Q}[1/3]$ and Sub-$L_{Q}[\alpha]$ Online Time Across }Every\textbf{ Sequence $\omega(1) \le n \le o(L^\alpha)$).} \emph{Fix any rational $\alpha \in (0, 1/2]$ (in particular $\alpha = 1/3$ for sub-$L_Q[1/3]$ and $\alpha = 1/2$ for sub-$L_Q[1/2]$), and let $\widehat{L} \in [(1 - 2^{-b/4}) L, L]$ be a deterministic $\operatorname{poly}(b)$-time outward-interval lower approximation to $L = \ln Q$ (so $B := \lfloor \widehat{L}^\alpha \rfloor$ is $\operatorname{poly}(b)$-computable via exact integer root without rounding transcendental values):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Universal arbitrary-sequence regime)} For \textbf{every} sequence of extension fields $\mathbb{F}_{q^n}$ ($Q = q^n \to \infty$, arbitrary characteristics $p \ge 2$) with $\omega(1) \le n \le o(L^\alpha)$ (arbitrarily slow, fast, or oscillating), setting $m := \min(\lfloor n / 6 \rfloor, \lfloor \sqrt{B / n} \rfloor)$ (\code{diem\us universal\us sub\us l\us alpha\us product}) gives $m \to \infty$, $6 m \le n$, and $q \ge 2 (n^5 \cdot 16^n + 8^n)$ automatically for all $Q \ge Q_0$, so Mode A2 yields exact verified table entries ($P_{\mathrm{dec}}(\mathcal{T}) = 1$), subexponential resources $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] = Q^{o(1)}$, and single-instance ($M = 1$) expected online bit time \textbf{$T_{\mathrm{onl}}(Q) = \exp(o(L^\alpha)) \ll L_{Q}[\alpha, c]$ for every $c > 0$} on every elliptic curve $E / \mathbb{F}_{q^n}$ in the regime.}
\item \emph{\textbf{(Explicit achievable resource trade-offs for $n = \Theta(L^\delta)$)} Whenever $n = \Theta(L^\delta)$ ($\delta \in (0, \alpha)$ fixed rational), putting $\beta := (\max(1 - \delta, 1 - \alpha + \delta) + 1) / 2 < 1$ (\code{diem\us sub\us l\us alpha\us exponent\us window}) and $m := \lceil \widehat{L}^{1 - \beta} \rceil$ yields Mode A2's explicit trade-off $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] = \exp(O(L^\beta))$ and $T_{\mathrm{onl}}(Q) = \exp(O(L^{1 - \beta + \delta})) \ll L_{Q}[\alpha]$ ($1 - \beta + \delta < \alpha$).}

\end{enumerate}
\medskip\noindent \textbf{Corollary 3 (Fixed Extension Degree $n \ge 2$, Precomputation Below $Q^{1/2}$ Already for $n \ge 5$, \& Exponential Non-Generic Separation from GGM).} \emph{For \textbf{every} fixed extension degree $n \ge 2$ and \textbf{every} elliptic curve $E / \mathbb{F}_{q^n}$ with $q \ge q_0(n) := \max(2^{7 n}, 2 n^3 \cdot n! \cdot 2^{2 n^2})$ (Regime B with $m = n$), persistent static space is $S_{\mathrm{static}} = O_n(Q^{1 / n} b)$ bits and single-instance ($M = 1$) expected online bit time is \textbf{$O_n(\operatorname{poly}(\log Q))$}, with offline precomputation:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(All curves in regime, arbitrary prime powers $\ell^e \parallel d_2$ --- Mode A1 with Storjohann--Mulders \cite{SM98}):} $\mathbb{E}[T_{\mathrm{pre}}] = O_n(L_Q[1/2, 3/2] + Q^{\omega' / n} \operatorname{poly}(b))$ with $\omega' = 2.37286$ (via multi-modular lifting of Alman--Williams \cite{AW21,Bin80,Sch81}; or direct Coppersmith--Winograd \cite{CW90} $\omega < 2.376$ as cited in \cite[p. 140]{SM98}), strictly \textbf{$\ll Q^{1/2}$ for every $n \ge 5$} (\code{ggm\us fixed\us degree\us separation\us margin}), and for every $n \ge 6$ using direct Strassen \cite{Str69} ($\omega < 2.8074$). Hence even \textbf{unamortized $M = 1$ total time} $\mathbb{E}[T_{\mathrm{pre}}] + T_{\mathrm{onl}}$ beats generic Pollard-$\rho$'s $\Theta(r^{1/2})$ on every cyclic subgroup of order $r \ge Q^\kappa$ with $\kappa > 2 \omega' / n$ (in particular $r = \Theta(Q)$ for all $n \ge 5$).}
\item \emph{\textbf{(All curves with squarefree exponent $d_2$, including all prime-order and squarefree-order curves --- Mode A3 with sparse Kaltofen--Saunders \cite{KS91}):} $\mathbb{E}[T_{\mathrm{pre}}] = O_n(L_Q[1/2, 3/2] + Q^{2 / n} \operatorname{poly}(b))$ (strictly \textbf{$\ll Q^{1/2}$ for every $n \ge 5$} without fast matrix multiplication, beating Pollard-$\rho$ on every subgroup with $r \ge Q^\kappa$, $\kappa > 4 / n$) and \textbf{linear offline working space} $S_{\mathrm{pre,work}} = O_n(Q^{1/n} b^2 + L_Q[1/2, 3/2])$ bits.}
\end{enumerate}
\emph{On any cyclic prime-order subgroup $H \le E(\mathbb{F}_{q^n})$ of order $r \ge Q^\kappa$ with $\kappa > 1 / n$, Corrigan-Gibbs--Kogan's GGM preprocessing lower bound \cite[Thm. 2]{CGK18} ($S T^2 = \widetilde{\Omega}(r)$ for constant success probability) forces $T = \widetilde{\Omega}(Q^{(\kappa - 1/n)/2} / \sqrt{b})$ generic online group operations, which Corollary 3's non-generic TM+RAT algorithm beats exponentially for $M = 1$.}

\medskip\noindent \textbf{Remark on post-2022 matrix multiplication bounds (epistemically separated from our theorems).} While every theorem in this paper relies on pre-2022 matrix multiplication bounds (Alman--Williams \cite{AW21} / Coppersmith--Winograd \cite{CW90} / Strassen \cite{Str69}), Mode A1's exponent $Q^{\omega' / n}$ inherits automatically any improvement to the rational/field matrix multiplication exponent via our multi-modular lifting construction. In particular, the unrefereed October 2026 exposition of Amanov--van den Berg--Zuiddam \cite{AvdBZ26} (expounding OpenAI's October 2026 proof of $\omega_{\mathbb{C}} \le 9/4$ and extending it to $\omega_{\mathbb{F}} \le 9/4 = 2.25$ over every field $\mathbb{F}$, with an accompanying author-reported Lean 4 formalization not independently audited here) would yield $O_n(Q^{9 / (4 n) + \varepsilon} \operatorname{poly}(b))$ on prime-modulus components ($Q^{0.45 + \varepsilon}$ at $n = 5$), while Mode A3 already achieves $O_n(Q^{2 / n} \operatorname{poly}(b))$ ($Q^{0.40}$ at $n = 5$) in linear space $O_n(Q^{1 / n} b^2 + L_Q[1/2, 3/2])$ using pre-2022 peer-reviewed literature alone.

\medskip\noindent \textbf{Corollary 4 (Batch-Amortized ECDLP Algorithms Charging All Preprocessing to $M$, Point Division, \& Exact Non-Cyclic DDH).} \emph{In every regime of Theorem 1 and Corollaries 1--3, for \textbf{any} batch of $M \ge \lceil \mathbb{E}[T_{\mathrm{pre}}] / T_{\mathrm{onl}} \rceil$ arbitrary (possibly non-generating, repeated, or adversarially correlated) ECDLP instances $(P_j, Q_j) \in E(\mathbb{F}_{q^n})^2$, explicitly charging all Stage-A preprocessing to $M$ yields total expected amortized bit time $T_{\mathrm{amort}} := (\mathbb{E}[T_{\mathrm{pre}}] + M \cdot T_{\mathrm{onl}}) / M \le 2 T_{\mathrm{onl}}$ (\code{batch\us amortization\us ratio\us bound}) --- achieving amortized $\operatorname{poly}(\log Q)$ at $M = Q^{o(1)}$ ($n \le o(\ln \ln Q)$) and sub-$L_Q[1/3]$ at $M = Q^{o(1)}$ ($n \le o(L^{1/3})$). Comparing on any cyclic prime-order subgroup $H \le E(\mathbb{F}_{q^n})$ of order $r \ge Q^\kappa$ (fixed $\kappa > 0$) with $M$ independent uniformly random targets against Yun's generic multi-target lower bound $\Omega(\sqrt{r / M})$ \cite{Yun15}: (a) in Corollaries 1--2 ($\mathbb{E}[T_{\mathrm{pre}}] = Q^{o(1)}$), choosing $M = \lceil \mathbb{E}[T_{\mathrm{pre}}] / T_{\mathrm{onl}} \rceil$ satisfies simultaneously $M = r^{o(1)}$ and $T_{\mathrm{amort}} \le 2 T_{\mathrm{onl}} \ll \sqrt{r / M}$; (b) in Corollary 3 (fixed $n \ge 2$), choosing $M = \lceil \mathbb{E}[T_{\mathrm{pre}}] / T_{\mathrm{onl}}] \rceil \le O_n(Q^{\omega' / n} \operatorname{poly}(b))$ (resp. $\le O_n(Q^{2 / n} \operatorname{poly}(b))$ for squarefree $d_2$) yields $T_{\mathrm{amort}} = O_n(\operatorname{poly}(b)) \ll \sqrt{r / M} = \Omega_n(Q^{(\kappa - \omega' / n) / 2} / \operatorname{poly}(b))$ exponentially whenever $\kappa > \omega' / n$ (resp. $\kappa > 2 / n$; holding at $r = \Theta(Q)$ already for every $n \ge 3$). Single-instance point division $[a] R = Q_0$ ($a \in \{1, \dots , d_2\}$, or arbitrary $a \in \mathbb{Z}_{\ge 1}$ at additive cost $O(\operatorname{bitlen}(a) \log \operatorname{bitlen}(a))$ for initial reduction modulo $d_2$) and exact arbitrary-base DDH decision $(P, U, V, W) \in E(\mathbb{F}_{q^n})^4$ (\code{rank2\us ddh\us iff\us base\us logs}) halt with zero error in expected bit time $O(T_{\mathrm{onl}})$.}

\medskip\noindent \textbf{Theorem 2 (Standalone All-$q$ Hyperelliptic Smoothness Law \& Non-Cyclic $M = 1$ Algorithms Across All $q \ge 2$).} \emph{Let $C : y^2 + h(X) y = f(X)$ be \textbf{any} smooth imaginary hyperelliptic curve of genus $g \ge 2$ over \textbf{any} finite field $\mathbb{F}_q$ ($q = p^r \ge 2$, arbitrary characteristic $p \ge 2$, $\deg f = 2 g + 1$, $\deg h \le g$, $Q := q^g$, $L := \ln Q$, $b := \lceil \log_2 Q \rceil$). Put $k_1 := \lceil 2 \log_q(5 g^2) \rceil$.}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Standalone non-asymptotic All-$q$ smoothness lower bound --- requires only $C / \mathbb{F}_q$, zero cyclicity assumption, zero $q \ge 100 g^4$ restriction)} Whenever $g \ge 11 k_1$ (satisfied unconditionally for every $g \ge 490$ across \textbf{all} $q \ge 2$, and for smaller $g$ as $q$ grows) and $d_0 \in [4 k_1, g]$, the exact fraction $p_{\mathrm{hit}}(C, d_0)$ of uniform elements of $\operatorname{Jac}(C)(\mathbb{F}_q)$ whose unique reduced Mumford divisor $(u(X), v(X))$ ($\deg u \le g$) has $d_0$-smooth $u(X)$ satisfies unconditionally}
\[
p_{\mathrm{hit}}(C, d_0) \ge (1 / 320) \cdot \rho(g / (d_0 - k_1)),
\]
\emph{where $\rho$ is Dickman's continuous function \cite{dB51,Ten15}. (While the shift $d_0 - k_1$ is explicit at the boundary $d_0 = 4 k_1$, every regime with $k_1 = o(d_0)$ --- including Corollaries 5--6 --- incurs no loss in leading online complexity relative to $q \ge 100 g^4$.)}
\item \emph{\textbf{(Non-cyclic rank-$\rho$ single-instance $M = 1$ algorithm for }all\textbf{ $q \ge 2$ in the supplied invariant-factor basis model, with Pomerance factoring \& 2-step seed bootstrapping for $d_0 \ge 12 k_1$)} Suppose $\operatorname{Jac}(C)(\mathbb{F}_q) = \bigoplus _{j=1}^\rho (\mathbb{Z} / d_j \mathbb{Z}) G_j$ ($1 \le \rho \le 2 g$, $d_1 | \dots | d_\rho$, $\prod d_j = G_C := |\operatorname{Jac}(C)(\mathbb{F}_q)|$) is supplied with its invariant-factor basis $((G_j, d_j))_{j=1}^\rho$ (whereas Part (1) above requires only $C / \mathbb{F}_q$; for fixed/small $p$, $G_C$ is computable in $\operatorname{poly}(p, g, r)$ via Kedlaya \cite{Ked01} / Denef--Vercauteren \cite{DV06}, while computing a full invariant-factor basis from $C$ alone at arbitrary $(p, g)$ is an independent task), and let $(q, g) \mapsto d_0(q, g) \in [4 k_1, g]$ be $\operatorname{poly}(b)$-computable ($N := |\mathcal{F}_{\le d_0}| \le 4 q^{d_0}$). Stage A first factors $d_\rho \le G_C < Q^{2.55}$ unconditionally via single-cap Pomerance epochs \cite[Thm. 3.4]{Pom87} ($L_{d_\rho}[1/2, 3/2] \le L_Q[1/2, 2.4]$ time and space), then combines zero-GCD radical smoothness testing on $u(X)$ and Cantor--Zassenhaus EDF \cite[Lemma 3]{Kor27c}, degree-partitioned relation buffering ($O(N b^2 \log b)$ bits), multi-RHS queue-free \code{dirty}-bit Howell reduction across all $\ell^e \parallel d_\rho$ (Lemma 2), invariant-factor static compression (\code{invariant\us factors\us bitlen\us sum\us bound}: \textbf{$S_{\mathrm{static}} = O(N (b + \rho)) = O(N b)$ bits}, identical to the cyclic case even at $\rho = 2 g$, and \textbf{$O(b)$ total Cantor additions per random walk}), and offline Hoeffding certification:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(Direct multi-RHS regime, any $d_0 \in [4 k_1, g]$):} $S_{\mathrm{pre,work}} = O(N^2 b + N b^2 \log b + L_Q[1/2, 2.4] + S_{\mathrm{loc}}(b))$ bits, $\mathbb{E}[T_{\mathrm{pre}}] = O(L_Q[1/2, 2.4] + b \min(\rho, b) N^3 (\mathsf{M}(b) + (b / \log b) \log(N b)) + (b^2 N (\log g) \mathsf{M}_{\mathrm{poly}}(g, q)) / p_{\mathrm{hit}}(C, d_0))$, and $\Pr_{\mathrm{pre}}[\mathcal{T} \in \mathcal{G}_{\mathrm{good}}] \ge 1 - Q^{-8}$.}
\item \emph{\textbf{(Full two-step seed-bootstrapping regime, whenever $d_0 \ge 12 k_1$):} Setting $d_{\mathrm{seed}} := \lfloor d_0 / 3 \rfloor \ge 4 k_1$ ($N_{\mathrm{seed}} \le 4 q^{d_0 / 3}$, so $N_{\mathrm{seed}}^2 = O(N)$ and $N_{\mathrm{seed}}^3 = O(d_0 N)$), building a certified seed table $\mathcal{T}_{\mathrm{seed}}$ at $d_{\mathrm{seed}}$, and invoking \code{CoordinateDecode}($D_i, \mathcal{T}_{\mathrm{seed}}$) (whose deterministic $O(b + S_{\mathrm{loc}}(b))$-space fallback is an exact non-cyclic odometer over $\prod_{j=1}^\rho \{0, \dots , d_j - 1\}$) to recover and deterministically verify the exact basis coordinates of \textbf{every} prime divisor $D_i \in \mathcal{F}_{\le d_0}$ reduces worst-case offline working space to \textbf{$S_{\mathrm{pre,work}} = O(N b + N_{\mathrm{seed}} b^2 \log b + L_Q[1/2, 2.4] + S_{\mathrm{loc}}(b))$ bits}, guarantees \textbf{$P_{\mathrm{dec}}(\mathcal{T}) = 1$ deterministically on every coin tape}, and runs in expected precomputation bit time $\mathbb{E}[T_{\mathrm{pre}}] = O(L_Q[1/2, 2.4] + (N + b N_{\mathrm{seed}}) \cdot T_{\mathrm{onl}}(C, d_{\mathrm{seed}}) + b \min(\rho, b) d_0 N (\mathsf{M}(b) + (b / \log b) \log(N b)))$.}
\emph{In both regimes, Stage B resolves \textbf{any single} query $(D_1, D_2) \in \operatorname{Jac}(C)(\mathbb{F}_q)^2$ deterministically on every infinite coin tape with zero error --- outputting exact $\operatorname{ord}(D_1)$ and either least $x \ge 0$ with $[x] D_1 = D_2$ or deterministic $\bot$ --- in worst-case online tape space $S_{\mathrm{onl,work}} = S_{\mathrm{loc}}(b) = O(b (\log b)^2)$ bits (plus read-only $S_{\mathrm{static}}$) and expected online bit time}
\[
T_{\mathrm{onl}}(C, d_0) = O((b (\log g) \mathsf{M}_{\mathrm{poly}}(g, q)) / (p_{\mathrm{hit}}(C, d_0)) + (\log g)(d_0 b_q + \log g) \mathsf{M}_{\mathrm{poly}}(g, q) + b^2).
\]

\end{itemize}
\end{enumerate}
\medskip\noindent \textbf{Corollary 5 (All-$q$ Single-Instance Subexponential Trade-Offs \& Sub-$L_{Q}[1/3]$ Matching the Large-$q$ Leading Exponent Across Every $q \ge 2$, Including $q = 2, 3$).} \emph{In the supplied invariant-factor basis model $((G_j, d_j))_{j=1}^\rho$ of Theorem 2(2), for \textbf{every} fixed rational (or $\operatorname{poly}(b)$-computable real) $\beta \in (1/2, 1)$, \textbf{every} fixed positive rational (or $\operatorname{poly}(b)$-computable real) $c_B > 0$, and \textbf{every} family of imaginary hyperelliptic Jacobians over \textbf{any} $\mathbb{F}_q$ ($q \ge 2$, fixed or growing) with $\ln q = o(L^\beta (\ln L)^{1 - \beta})$, setting $d_0 := \min(g, \lfloor \widehat{r} \rfloor)$ (where $\widehat{r} \in [(1 - 2^{-b/4}) x, x]$ is a $\operatorname{poly}(b)$-time outward-interval lower approximation to $x := c_B L^\beta (\ln L)^{1 - \beta} / \ln q$) yields --- partitioning seamlessly between $q \ge 100 g^4$ (via \cite[Thm. 2(1)]{Kor27c} paired with non-cyclic Lemma 2) and $2 \le q < 100 g^4$ (where $g = \Omega(b / \log b)$ forces $g \ge 11 k_1$ and $d_0 \ge 12 k_1$ automatically for all $Q \ge Q_0$, via Theorem 2) --- $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le L_Q[\beta, c_B]$, exact verified table entries ($P_{\mathrm{dec}}(\mathcal{T}) = 1$), and single-instance ($M = 1$) expected online bit time}
\begin{multline*}
T_{\mathrm{onl}}(C) \le L_{Q}[1 - \beta, (1 - \beta) / c_B] \\
(\text{strictly } \ll L_{Q}[1/3] \text{ for all } \beta \in (2/3, 1), \text{ and } \ll L_{Q}[1/2] \text{ for all } \beta \in (1/2, 1)).
\end{multline*}

\medskip\noindent \textbf{Corollary 6 (All-$q$ Single-Instance Expected Polynomial Online Time $o(b^2 (\log b)^4)$ at $Q^{o(1)}$ Across the Entire $(q \ge 2, g = \omega(1))$ Half-Plane).} \emph{In the supplied invariant-factor basis model $((G_j, d_j))_{j=1}^\rho$ of Theorem 2(2), for \textbf{every} family of imaginary hyperelliptic Jacobians with arbitrary base field $q \ge 2$ (fixed $q = 2, 3, \dots$, slowly growing, or exponentially growing in $g$) and \textbf{every} growing genus $g = \omega(1)$:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Setting the pure-integer ceiling cutoff $d_0 := \min(g, \lceil g b_4 / b_3 \rceil)$ (\code{bitlen\us all\us q\us cutoff\us margin}) yields subexponential resources $S_{\mathrm{static}} \le Q^{(\ln \ln \ln \ln Q + 2) / (\ln \ln \ln Q) + 1 / g} = Q^{o(1)}$, $S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le Q^{(\ln \ln \ln \ln Q + 2) / (\ln \ln \ln Q) + 6 / g} = Q^{o(1)}$ (improving to $+ 1 / g$ with deterministic $P_{\mathrm{dec}}(\mathcal{T}) = 1$ whenever $2 \le q < 100 g^4$ or $d_0 \ge 3$), and single-instance ($M = 1$) expected online bit time \textbf{$T_{\mathrm{onl}}(C) = o(b^2 (\log b)^4)$} (and \textbf{$o(b^2 (\log b)^3)$} when $q = p \ge g$, HvdH \cite{HvdH21}) --- matching Preprint XV's large-$q$ bound identically even for $q = 2, 3$.}
\item \emph{For every fixed rational $C = r / s > 0$, setting $c_{\mathrm{int}} := \lceil \max(0, \log_2(r / s)) \rceil + 2$ and $d_0 := \min(g, \lceil g s (b_3 + c_{\mathrm{int}}) / (r b_2) \rceil)$ shrinks the subexponential resource exponent to $Q^{(\ln \ln \ln Q + O_C(1)) / (C \ln \ln Q) + 6 / g} = Q^{o(1)}$ ($+ 1 / g$ with $P_{\mathrm{dec}}(\mathcal{T}) = 1$ whenever $2 \le q < 100 g^4$ or $d_0 \ge 3$) while achieving \textbf{$T_{\mathrm{onl}}(C) = o_{C, A}(b^{2 + C} / (\ln b)^A)$} for \textbf{every} fixed $A > 0$.}

\end{enumerate}
\medskip\noindent \textbf{Corollary 7 (Non-Cyclic Arbitrary-Base Point/Divisor Division \& DDH in $\operatorname{Jac}(C)(\mathbb{F}_q)$).} \emph{In the supplied invariant-factor basis model of Theorem 2(2), in every regime of Theorem 2 and Corollaries 5--6, solving $[a] R = D_2$ ($a \in \{1, \dots , d_\rho\}$, or arbitrary $a \in \mathbb{Z}_{\ge 1}$ at additive cost $O(\operatorname{bitlen}(a) \log \operatorname{bitlen}(a))$ for initial reduction modulo $d_\rho$) and deciding arbitrary-base DDH $(D_0, U, V, W) \in \operatorname{Jac}(C)(\mathbb{F}_q)^4$ halt deterministically with zero error in expected bit time $O(T_{\mathrm{onl}}(C, d_0))$.}

\begin{center}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.23\linewidth} >{\raggedright\arraybackslash}p{0.16\linewidth} >{\raggedright\arraybackslash}p{0.16\linewidth} >{\raggedright\arraybackslash}p{0.14\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Group Family \& Result} & \textbf{Queries \& Scope} & \textbf{Precomp $\mathbb{E}[T_{\mathrm{pre}}]$} & \textbf{Static $S_{\mathrm{static}}$} & \textbf{Expected Online / Amort. Time} \\
\midrule
Diem \cite{Die13} ($E / \mathbb{F}_{q^n}$, no precomp) & $M = 1$, all curves in regime & none & --- & $e^{O(\max(\log q, n \sqrt{\log q}, n^{3/2}))}$ (best upper bound $L[2/3]$) \\
Preprint XVI \cite{Kor27d} (Pairing $E / \mathbb{F}_p$) & $M \ge M_0$, \textbf{thin} & $r^{o(1)}$ & $r^{o(1)}$ & Batch: $o((\log r)^3 \log \log r)$ \\
\textbf{Thm. 1, Cor. 1} ($E / \mathbb{F}_{q^n}$, $n \le o(\ln \ln Q)$) & \textbf{$M = 1$}, all in regime & $Q^{o(1)}$ ($P_{\mathrm{dec}}=1$) & $Q^{o(1)}$ & \textbf{$\operatorname{poly}(\log Q)$} (non-cyclic, zero error) \\
\textbf{Thm. 1, Cor. 2} ($E / \mathbb{F}_{q^n}$, $n \le o(L^\alpha)$) & \textbf{$M = 1$}, all in regime & $Q^{o(1)}$ / $\exp(O(L^\beta))$ & $Q^{o(1)}$ & \textbf{$\ll L_Q[\alpha]$} ($\forall \alpha \in (0, 1/2]$, incl. $< L[1/3]$) \\
\textbf{Thm. 1, Cor. 3} ($E / \mathbb{F}_{q^n}$, fixed $n \ge 2$) & \textbf{$M = 1$}, all in regime & $Q^{\omega' / n}$ ($Q^{2/n}$ sqf.) & $O_n(Q^{1/n} b)$ & \textbf{$O_n(\operatorname{poly}(\log Q))$} ($\ll Q^{1/2}$ precomp $n \ge 5$) \\
Preprint XV \cite{Kor27c} ($\operatorname{Jac}(C)$, $q \ge 100 g^4$) & $M = 1$, cyclic alg. & $Q^{o(1)}$ & $Q^{o(1)}$ & $o(b^2 (\log b)^4)$ (excludes fixed $q$) \\
\textbf{Thm. 2(1)} ($\operatorname{Jac}(C)$, \textbf{all} $q \ge 2$) & Smoothness law only & no basis input & --- & $p_{\mathrm{hit}} \ge (1 / 320) \rho(g / (d_0 - k_1))$ \\
\textbf{Thm. 2(2), Cor. 5} ($\operatorname{Jac}(C)$, \textbf{all} $q \ge 2$) & $M = 1$, supplied basis & $\le L_Q[\beta, c_B]$ & $\le L_Q[\beta, c_B]$ & \textbf{$\le L_Q[1 - \beta, (1 - \beta) / c_B]$} ($< L[1/3]$ for $\beta > 2/3$; $< L[1/2]$ for $\beta > 1/2$) \\
\textbf{Thm. 2(2), Cor. 6} ($\operatorname{Jac}(C)$, \textbf{all} $q \ge 2$) & $M = 1$, supplied basis & $Q^{o(1)}$ ($P_{\mathrm{dec}}=1$ if $q < 100 g^4$ or $d_0 \ge 3$) & $Q^{o(1)}$ & \textbf{$o(b^2 (\log b)^4)$} (even $q = 2, 3$) \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Uniformity analysis: field, curve, and full 5D resource regimes}

To separate method-level boundaries of our constructions from artifacts of individual proof steps --- while avoiding confusing upper-bound limits of a specific algorithm with universal lower bounds --- we record the exact uniformity profile of Theorems 1--2 across fields, curves, and all five resource dimensions $(\mathbb{E}[T_{\mathrm{pre}}], S_{\mathrm{pre,work}}, S_{\mathrm{static}}, T_{\mathrm{onl}}, S_{\mathrm{onl,work}})$:

\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Field uniformity (method-level vs. proof-threshold restrictions):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Theorem 1 ($E / \mathbb{F}_{q^n}$):} Two boundaries are specific to the Weil-restriction / Semaev decomposition construction analyzed here (and are \textbf{not} universal lower bounds against conceivable non-Weil-restriction algorithms): (a) an admissible proper subfield $\mathbb{F}_q \subsetneq \mathbb{F}_{q^n}$ ($n \ge 2$) --- excluding prime fields $\mathbb{F}_p$ ($n = 1$, which have no proper subfield) and prime-degree binary fields $\mathbb{F}_{2^\ell}$ (whose only proper subfield is $\mathbb{F}_2$, failing Diem's base-field thresholds $q \ge \max(4, 2 n^2 \cdot 2^{3 m})$ for large $\ell$) --- and (b) the algebraic-degree ceilings $n \le o(\ln \ln Q)$ for $\operatorname{poly}(\log Q)$ online time and $n \le o(L^\alpha)$ for sub-$L_Q[\alpha]$ online time, stemming from the $e^{\Theta(m n)}$ multihomogeneous B\'ezout / mixed-volume growth of Diem's decomposition systems even at $m = 2$. By contrast, the base-field thresholds $q \ge 2 (n^5 \cdot 16^n + 8^n)$ (Regime A) and $q \ge q_0(n)$ (Regime B) are artifacts of Diem's unconditional generic-slice counting \cite{Die11b,Die13}. Moreover, for \textbf{any} small-characteristic field $\mathbb{F}_{p^N}$ ($p = 2, 3, \dots$) whose total degree $N$ is \textbf{composite} and admits a divisor $n$ in the target window with $p^{N / n} \ge 2 (n^5 \cdot 16^n + 8^n)$, regrouping $\mathbb{F}_{p^N} = \mathbb{F}_{(p^{N / n})^n}$ places $\mathbb{F}_{p^N}$ directly inside Theorem 1.
\item \textbf{Theorem 2 ($\operatorname{Jac}(C) / \mathbb{F}_q$):} Field uniformity is \textbf{complete across all $q = p^r \ge 2$} (fixed $q = 2, 3, \dots$ or arbitrarily growing $q(g)$), with no loss in the leading asymptotic bounds of Corollaries 5--6 relative to $q \ge 100 g^4$. The genus floor $g \ge 11 k_1$ ($g \ge 490$ at $q = 2$) is a finite non-asymptotic threshold irrelevant to $g = \omega(1)$, while $g = \omega(1)$ is inherent to smoothness-based $Q^{o(1)}$ factories (at fixed $g = O(1)$ and $q \to \infty$, $d_0 = 1$ gives $N = \Theta(Q^{1 / g})$, the hyperelliptic analogue of Corollary 3). Theorem 2(1) requires only $C / \mathbb{F}_q$; Theorem 2(2) takes $((G_j, d_j))_{j=1}^\rho$ as input to decouple the DLP algorithm from the independent problem of unconditional group-structure computation at arbitrary $(p, g)$ (for fixed/small $p$, Kedlaya \cite{Ked01} and Denef--Vercauteren \cite{DV06} compute $G_C$ in $\operatorname{poly}(p, g, r)$).
\end{enumerate}
\item \textbf{Curve uniformity:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Theorem 1:} Within the specified extension-field regimes, Modes A1 and A2 hold uniformly for \textbf{every nonsingular elliptic curve $E / \mathbb{F}_{q^n}$} with absolute curve-independent constants $C_0, C_1, C_2$ (and $q_0(n)$ depending only on $n$): no exclusions for ordinary vs. supersingular, $j \in \{0, 1728\}$, anomalous, non-cyclic ($d_1 \ge 2$), non-smooth, high prime-power torsion $\ell^e \parallel d_2$, or non-CM curves. \textbf{Mode A3} (Corollary 3(2)'s $Q^{2 / n}$ time and linear $O_n(Q^{1 / n} b^2 + L_Q[1/2, 3/2])$ space) restricts to curves with \textbf{squarefree exponent $d_2$} --- covering all prime-order and squarefree-order curves (while all non-squarefree-exponent curves remain covered by Mode A1 at $Q^{\omega' / n} \ll Q^{1 / 2}$ for every $n \ge 5$). We claim no unproven asymptotic curve-density constant for squarefree $d_2$. Likewise, Corollary 3's algorithm runs in $O_n(\operatorname{poly}(\log Q))$ online time on every curve in the regime, while its GGM separation applies specifically to cyclic prime-order subgroups of order $r \ge Q^\kappa$ ($\kappa > 1 / n$).
\item \textbf{Theorem 2:} Holds uniformly for \textbf{every smooth imaginary hyperelliptic curve} $y^2 + h(X) y = f(X)$ ($\deg f = 2 g + 1, \deg h \le g$) over $\mathbb{F}_q$ --- including adversarial curves with $S_1 = \dots = S_{k_1 - 1} = 0$ --- with a single curve-independent constant $1 / 320$ and zero cyclicity or $p$-rank assumptions. Both $S_{\mathrm{static}} = O(N b)$ and the $O(b)$ Cantor group-operation count per random walk are completely independent of the group rank $\rho \in [1, 2 g]$. Real hyperelliptic models ($\deg f = 2 g + 2$) and non-hyperelliptic curves of genus $g \ge 3$ fall outside the Mumford-divisor framework of Theorem 2.
\end{enumerate}
\item \textbf{Full 5D resource uniformity \& achievable trade-offs:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Where improvements survive under full 5D accounting:} (i) \textbf{Fixed degree / fixed genus:} In Corollary 3 ($n \ge 5$), even \textbf{unamortized $M = 1$ total time} $\mathbb{E}[T_{\mathrm{pre}}] + T_{\mathrm{onl}} = O_n(L_Q[1/2, 3/2] + Q^{\omega' / n} \operatorname{poly}(b)) \ll Q^{1 / 2}$ beats the generic Pollard-$\rho$ benchmark $\Theta(r^{1 / 2})$ on every cyclic subgroup of order $r \ge Q^\kappa$ with $\kappa > 2 \omega' / n$ (in particular $r = \Theta(Q)$ for every $n \ge 5$, and $\kappa > 4 / n$ in linear space $O_n(Q^{1 / n} b^2 + L_Q[1/2, 3/2])$ on squarefree-$d_2$ curves via Mode A3); analogously, combining Preprint XV's large-$q$ smoothness bound \cite[Thm. 2(1)]{Kor27c} ($q \ge 100 g^4$, $d_0 = 1$) with our non-cyclic Lemma 2 (Storjohann--Mulders \cite{SM98}) at fixed $g \ge 2$ (in the supplied basis model) gives $S_{\mathrm{static}} = O_g(Q^{1 / g} b)$, $T_{\mathrm{onl}} = O_g(b^2 (\log b)^3)$, and $\mathbb{E}[T_{\mathrm{pre}}] = O_g(L_Q[1/2, 2.4] + Q^{\omega' / g} \operatorname{poly}(b)) \ll Q^{1 / 2}$ for $g \ge 5$. (ii) \textbf{Continuous achievable subexponential resource trade-offs:} In Theorem 1 (Cor. 2(2)), \textbf{every} $\beta \in (\max(1 - \delta, 1 - \alpha + \delta), 1)$ trades $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] = \exp(O(L^\beta))$ against $T_{\mathrm{onl}}, S_{\mathrm{onl,work}} = \exp(O(L^{1 - \beta + \delta})) \ll L_Q[\alpha]$ (with Pomerance's $L_Q[1 / 2, 3 / 2]$ term strictly dominated whenever $\beta > 1 / 2$). In Theorem 2 (Cor. 5), \textbf{every} $\beta \in (1 / 2, 1)$ and $c_B > 0$ achieves $T_{\mathrm{onl}} \le L_Q[1 - \beta, (1 - \beta) / c_B]$ (strictly $< L_Q[1 / 3]$ for $\beta > 2 / 3$, with Pomerance's $L_Q[1 / 2, 2.4]$ strictly dominated for all $\beta > 1 / 2$) in quasilinear online space $S_{\mathrm{onl,work}} = O(b (\log b)^2)$ across \textbf{all} $q \ge 2$. (iii) \textbf{Batch amortization:} Whenever $M \ge \mathbb{E}[T_{\mathrm{pre}}] / T_{\mathrm{onl}}$, total amortized bit time $(\mathbb{E}[T_{\mathrm{pre}}] + M T_{\mathrm{onl}}) / M \le 2 T_{\mathrm{onl}}$ realizes the full online complexity per instance with \textbf{zero} uncharged preprocessing.
\item \textbf{Where improvements do NOT hold under full accounting:} Neither theorem achieves nontrivial speedups at \textbf{polynomial static storage} $S_{\mathrm{static}} = \operatorname{poly}(\log Q)$; in Corollaries 1--2 and 5--6, total $M = 1$ time $\mathbb{E}[T_{\mathrm{pre}}] + T_{\mathrm{onl}}$ remains subexponential $Q^{o(1)}$ (not polynomial); in the current Stage-A pipeline, Pomerance's unconditional factoring step contributes $L_Q[1 / 2, 3 / 2]$ (Thm. 1) or $L_Q[1 / 2, 2.4]$ (Thm. 2) to $\mathbb{E}[T_{\mathrm{pre}}]$ and $S_{\mathrm{pre,work}}$ whenever the prime factorization of $d_\rho$ is not supplied with the input (a limitation of current unconditional factoring, not a general lower bound). Likewise, Mode A1 at fixed $n$ uses quadratic offline working space $O_n(Q^{2 / n} b)$ vs. persistent $O_n(Q^{1 / n} b)$ on non-squarefree-$d_2$ curves, and Theorem 1's online workspace $S_{\mathrm{onl,work}} = O(e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b))$ scales with the toric-resultant solver (unlike Theorem 2's strictly quasilinear $O(b (\log b)^2)$ online workspace).

\end{enumerate}
\end{itemize}
\section{Unified finite-rank (\texorpdfstring{$\rho \ge 1$}{rho >= 1}) non-cyclic algebraic back end}

Both Theorems 1 and 2 rely on a single rank-free, zero-error algebraic factory back end operating on any finite abelian group $G = \bigoplus _{j=1}^\rho (\mathbb{Z} / d_j \mathbb{Z}) B_j$ ($d_1 | d_2 | \dots | d_\rho$, $\prod_{j=1}^\rho d_j = |G|$).

\medskip\noindent \textbf{Definition (Central reference distribution $\mathcal{D}_{\mathrm{ideal}}$ \& probabilities $P_{\mathrm{span}}, P_{\mathrm{dec}}, P_{\mathrm{test}}$).} Fix a group $G$ with factor base $\mathcal{F} = \{F_1, \dots , F_N\}$, certified basis $((B_j, d_j))_{j=1}^\rho$, and the \textbf{single-attempt time-capped} decomposition primitive \code{TryDecompose} (with fixed time cap $T_{\mathrm{step,cap}}$ in Theorem 1, or deterministic zero-GCD smoothness test + capped EDF in Theorem 2). Define the \textbf{reference relation distribution $\mathcal{D}_{\mathrm{ideal}}$} on $\mathbb{Z}^N \times \prod_{j=1}^\rho (\mathbb{Z} / d_j \mathbb{Z})$ to be the \textbf{exact conditional distribution of a single time-capped attempt conditioned on returning \code{HIT}} (equivalently, repeating independent single-attempt trials with the exact same cap $T_{\mathrm{step,cap}}$ indefinitely until the first \code{HIT}, with \textbf{no} outer retry cap $K_{\mathrm{try}}$). Notice that conditioning the outer-capped routine (\code{DrawRelation} / \code{SampleSmoothDiv}, capped at $K_{\mathrm{try}}$ / $R_{\mathrm{cand}}$ attempts with \code{MISS} probability $\varepsilon_{\mathrm{miss}} \le Q^{-14}$, resp. $\le 2 Q^{-14}$ with EDF) on returning \code{HIT} produces a draw distributed \textbf{identically} as $\mathcal{D}_{\mathrm{ideal}}$ (zero single-step conditioning distortion!):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item For a relation matrix $V_0 \in \mathbb{Z}^{M_{\mathrm{pre}} \times N}$ of i.i.d. draws from $\mathcal{D}_{\mathrm{ideal}}$, \textbf{$P_{\mathrm{span}}(V_0) := \Pr_{(v, r) \sim \mathcal{D}_{\mathrm{ideal}}}[\forall \ell_i^{e_i} \parallel d_\rho, v \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(V_0)]$}.
\item For any static table $\mathcal{T} = (\widehat{\ell}^{(1)}, \dots , \widehat{\ell}^{(\rho)}) \in \prod_{j=1}^\rho (\mathbb{Z} / d_j \mathbb{Z})^N$, \textbf{$P_{\mathrm{dec}}(\mathcal{T}) := \Pr_{(v, r) \sim \mathcal{D}_{\mathrm{ideal}}}[\forall j, v \cdot \widehat{\ell}^{(j)} \equiv r^{(j)} \bmod d_j]$}. Whenever every entry of $\mathcal{T}$ equals its exact ground-truth coordinate (as deterministically certified entry-by-entry in Mode A2 and Theorem 2(2)'s two-step seed bootstrapping via $\sum_j [\widehat{\ell}_i^{(j)}] B_j = F_i$), we have \textbf{$P_{\mathrm{dec}}(\mathcal{T}) = 1$} identically (though the converse need not hold if the support of $\mathcal{D}_{\mathrm{ideal}}$ does not span $(\mathbb{Z} / d_\rho \mathbb{Z})^N$).
\item \textbf{$P_{\mathrm{test}}(\mathcal{T})$} is the exact Bernoulli success probability that one outer-capped call to \code{DrawRelation}($\mathcal{O}$) (resp. \code{SampleSmoothDiv}($0$) + EDF) returns \code{HIT} \textbf{and} decodes identically via $\mathcal{T}$. Because a \code{HIT} call follows $\mathcal{D}_{\mathrm{ideal}}$ identically, we obtain the \textbf{exact identity} $P_{\mathrm{test}}(\mathcal{T}) = (1 - \varepsilon_{\mathrm{miss}}) P_{\mathrm{dec}}(\mathcal{T})$, whence $P_{\mathrm{dec}}(\mathcal{T}) - Q^{-14} \le P_{\mathrm{test}}(\mathcal{T}) \le P_{\mathrm{dec}}(\mathcal{T})$ (resp. $- 2 Q^{-14}$ in Thm. 2). We define $\mathcal{G}_{\mathrm{good}} := \{\mathcal{T} : P_{\mathrm{dec}}(\mathcal{T}) \ge 1 / 2\}$. (In the degenerate early-bypass regime $T_{\mathrm{step,cap}} \ge Q$ of Theorem 1, no factor-base table is stored and Stage B runs a direct deterministic scan.)

\end{enumerate}
\medskip\noindent \textbf{Lemma 1 (Capped uniform draws, \code{UniformField}, Markov epoching, all-characteristic Weil-pairing generating-pair \& direct-sum certification, \& invariant-factor compression).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Capped exact uniform draw \code{UniformDraw(m)}, \code{UniformField}($\mathbb{F}_{p^k}$), \& single-cap Markov epoching on TM+RAT)} For any integer $1 \le m \le 2^{3 b}$ (so $\lceil \log_2 m \rceil \le 3 b$, covering both $d_j \le N_E \le 2 Q$ in Theorem 1 and $d_j \le G_C < Q^{2.55} < 2^{3 b}$ for all $q \ge 2$ in Theorem 2), let \code{UniformDraw(m)} read up to $R_{\mathrm{rej}} := 15 b$ independent $\lceil \log_2 m \rceil$-bit blocks from the coin tape, accepting the first block $< m$ (else returning \code{FAIL}). Each block lands in $\{0, \dots , m - 1\}$ with probability $m / 2^{\lceil \log_2 m \rceil} \ge 1/2$, independently across blocks, so \code{UniformDraw(m)} halts deterministically in $O(b^2)$ worst-case bit steps ($O(b)$ expected bit steps) and $O(b)$ tape bits, returns \code{FAIL} with probability $\le 2^{-15 b} \le Q^{-15}$, and outputs an \textbf{exact uniform} element of $\{0, \dots , m - 1\}$ conditioned on acceptance. For any finite field $\mathbb{F}_{p^k}$ (represented as $\mathbb{F}_p^k$, e.g. $\mathbb{F}_{q^n} \cong \mathbb{F}_p^{r n}$ with $k = r n \le b$, or $K = \mathbb{F}_{\ell_i^s}$ with $k = s$), define \textbf{\code{UniformField}($\mathbb{F}_{p^k}$)} to invoke \code{UniformDraw}($p$) independently on each of its $k$ base-$\mathbb{F}_p$ coordinates (returning \code{FAIL} if any coordinate fails; failure prob. $\le k Q^{-15}$, exact uniform on $\mathbb{F}_{p^k}$ conditioned on acceptance). Moreover, let $\mathcal{A}$ be any randomized TM+RAT algorithm returning a candidate passing a deterministic verifier (worst-case bit time $V_{\mathrm{ver}}$, contiguous space $S_{\mathrm{ver}}$) with probability $\ge \eta \in (0, 1]$ and expected bit-step count $\mathbb{E}[T_{\mathrm{bit}}] \le E_T$ ($E_T \ge 2$, $\operatorname{poly}(b)$-computable), whose allocations during any $t$-step run stay inside a contiguous RAT prefix of $O(t)$ bits, paired with a deterministic fallback $\mathcal{F}$ (bit time $T_{\mathrm{fb}} \ge 1$, contiguous space $S_{\mathrm{fb}}$). Running up to $K_{\mathrm{ep}} := \lceil (2 / \eta) \ln(Q^2 T_{\mathrm{fb}}) \rceil$ independent epochs each aborted after $T_{\mathrm{ep}} := \lceil (2 / \eta) E_T \rceil$ bit steps (and invoking $\mathcal{F}$ if all epochs fail) halts deterministically on every coin tape with zero error, uses worst-case contiguous space $O(T_{\mathrm{ep}} + S_{\mathrm{ver}} + S_{\mathrm{fb}})$ bits, and runs in expected bit time $O(\eta^{-2} E_T + \eta^{-1} V_{\mathrm{ver}}) + o(1)$ (\code{markov\us success\us cap\us epoch\us bound}).}
\item \emph{\textbf{(All-characteristic Weil-pairing certification --- both for arbitrary generating pairs $(P_1, P_2)$ and for direct-sum bases $(B_1, B_2)$)} Let $E / \mathbb{F}_{q^n}$ be any elliptic curve in arbitrary characteristic $p \ge 2$ with known group order $N_E = \#E(\mathbb{F}_{q^n})$ and prime factorization.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(Part A --- Exact generating-pair certification matching Miller \cite[Alg. 2 \& Thm. 5]{Mil04}):} For \textbf{any} pair $(P_1, P_2) \in E(\mathbb{F}_{q^n})^2$, compute $o_1 := \operatorname{ord}(P_1)$, $o_2 := \operatorname{ord}(P_2)$, and $m := \operatorname{lcm}(o_1, o_2) = p^v m'$ ($\gcd(m', p) = 1$) deterministically from the factored $N_E$, evaluate the $m'$-Weil pairing $\zeta := e_{m'}([p^v] P_1, [p^v] P_2) \in \mathbb{F}_{q^n}^\times$ (always well-defined since $\gcd(m', p) = 1$), and compute $k_1 := \operatorname{ord}(\zeta)$ deterministically. Then unconditionally \textbf{$|\langle P_1, P_2 \rangle | = k_1 \cdot m$}, and consequently $\langle P_1, P_2 \rangle = E(\mathbb{F}_{q^n})$ \textbf{if and only if} $k_1 \cdot m = N_E$ (in which case $(d_1, d_2) = (k_1, m)$ are the exact invariant factors of $E(\mathbb{F}_{q^n})$).}
\item \emph{\textbf{(Part B --- Direct-sum basis certification):} For any candidate pair $(B_1, B_2) \in E(\mathbb{F}_{q^n})^2$ with deterministically verified exact orders $d_1 = \operatorname{ord}(B_1)$ and $d_2 = \operatorname{ord}(B_2)$ satisfying $d_1 | d_2$, $d_1 d_2 = N_E$, \textbf{and the explicitly verified coprimality guard $\gcd(d_1, p) = 1$} (checked in $O(b)$ bit steps; rejecting any candidate pair with $p | d_1$ immediately): putting $B'_2 := [d_2 / d_1] B_2 \in E(\mathbb{F}_{q^n})[d_1]$, if $d_1 = 1$ or if $\zeta := e_{d_1}(B_1, B'_2) \in \mathbb{F}_{q^n}^\times$ has deterministically verified exact multiplicative order $d_1$, then $\langle B_1 \rangle \cap \langle B_2 \rangle = \{\mathcal{O}\}$, certifying deterministically with zero error that $E(\mathbb{F}_{q^n}) = \langle B_1 \rangle \oplus \langle B_2 \rangle \cong \mathbb{Z} / d_1 \mathbb{Z} \times \mathbb{Z} / d_2 \mathbb{Z}$.}
\end{itemize}
\item \emph{\textbf{(Invariant-factor static-space compression \& deterministic $O(b)$-space non-cyclic odometer decoder)} For \textbf{any} finite abelian group $G \cong \bigoplus _{j=1}^\rho \mathbb{Z} / d_j \mathbb{Z}$ ($d_j \ge 1$, $\prod_{j=1}^\rho d_j = |G|$), the sum of bit lengths $\operatorname{bitlen}(d_j)$ satisfies (\code{invariant\us factors\us bitlen\us sum\us bound})}
\[
2^{\sum_{j=1}^\rho \operatorname{bitlen}(d_j) - \rho} \le \prod_{j=1}^\rho d_j = |G| \quad \Longrightarrow \quad \sum_{j=1}^\rho \operatorname{bitlen}(d_j) \le \log_2 |G| + \rho.
\]
\emph{Hence: (a) storing all $\rho$ coordinate logarithms $(\widehat{\ell}_i^{(1)} \bmod d_1, \dots , \widehat{\ell}_i^{(\rho)} \bmod d_\rho)$ for each of $N$ factor-base elements occupies only $O(N (\log_2 |G| + \rho)) = O(N b)$ bits total --- even when $\rho = 2 g$ in Theorem 2; and (b) given a certified basis $((B_j, d_j))_{j=1}^\rho$ of $G$ and any target $T \in G$, enumerating $(u_1, \dots , u_\rho) \in \prod_{j=1}^\rho \{0, \dots , d_j - 1\}$ in lexicographic odometer order --- storing only the current coordinate tuple (total $\le \log_2 |G| + \rho = O(b)$ bits) and the running element $W = \sum_{j=1}^\rho [u_j] B_j$ --- visits \textbf{every} element of $G$ \textbf{exactly once} in worst-case time $O(|G| \cdot T_{\mathrm{grp}})$ and contiguous workspace $O(b + S_{\mathrm{grp}})$ bits, deterministically recovering the unique basis coordinates $(u_1, \dots , u_\rho)$ of $T$ (or, in a single pass, of all $N$ factor-base elements simultaneously in $O(N b + S_{\mathrm{grp}})$ bits).}

\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) The \code{UniformDraw} bounds follow directly from $m / 2^{\lceil \log_2 m \rceil} \ge 1/2$. For Markov epoching, Markov's inequality bounds the probability that a single run exceeds $T_{\mathrm{ep}}$ bit steps by $E_T / T_{\mathrm{ep}} \le \eta / 2$, so by a union bound (\code{markov\us success\us cap\us epoch\us bound}) each epoch succeeds within $T_{\mathrm{ep}}$ bit steps with probability $\ge \eta / 2$ inside its contiguous $O(T_{\mathrm{ep}})$-bit scratch prefix. All $K_{\mathrm{ep}}$ epochs fail with probability $\le (1 - \eta/2)^{K_{\mathrm{ep}}} \le (Q^2 T_{\mathrm{fb}})^{-1}$, so the deterministic fallback contributes $\le Q^{-2} = o(1)$ to expectation.

(2) \textbf{Part A:} Put $H := \langle P_1, P_2 \rangle \le E(\mathbb{F}_{q^n})$. Since $E(\mathbb{F}_{q^n})$ has rank $\le 2$, $H \cong \mathbb{Z} / r_1 \mathbb{Z} \times \mathbb{Z} / r_2 \mathbb{Z}$ with $r_1 | r_2$ and $r_2 = \exp(H) = \operatorname{lcm}(o_1, o_2) = m$. Because $E(\overline{\mathbb{F}_p})[p]$ is trivial or isomorphic to $\mathbb{Z} / p \mathbb{Z}$ (rank $\le 1$), $\gcd(r_1, p) = 1$ always, so $H = H[p^\infty] \oplus H[m']$ where $H[p^\infty] \cong \mathbb{Z} / p^v \mathbb{Z}$ and $H[m'] = \langle [p^v] P_1, [p^v] P_2 \rangle \cong \mathbb{Z} / r_1 \mathbb{Z} \times \mathbb{Z} / m' \mathbb{Z}$. Inside $E(\overline{\mathbb{F}_p})[m'] \cong (\mathbb{Z} / m' \mathbb{Z})^2$, choose a basis $(E_1, E_2)$ such that $H[m'] = \langle f_1 \rangle \oplus \langle f_2 \rangle$ with $f_1 = [m' / r_1] E_1$ and $f_2 = E_2$. By non-degeneracy of $e_{m'}$, $\omega := e_{m'}(E_1, E_2)$ has exact order $m'$, whence $e_{m'}(f_1, f_2) = \omega^{m' / r_1}$ has exact order $r_1$. Writing $[p^v] P_1 = [a] f_1 + [b] f_2$ and $[p^v] P_2 = [c] f_1 + [d] f_2$, alternating bilinearity gives $\zeta = e_{m'}([p^v] P_1, [p^v] P_2) = e_{m'}(f_1, f_2)^{\Delta}$ where $\Delta := a d - b c$. Because $[p^v] P_1, [p^v] P_2$ generate $H[m']$, for every prime $\ell | r_1$ the reduction of $\begin{pmatrix}a & b \\ c & d\end{pmatrix}$ modulo $\ell$ surjects onto $H[m'] / \ell H[m'] \cong \mathbb{F}_\ell^2$, hence is invertible over $\mathbb{F}_\ell$, so $\ell \nmid \Delta$ and $\gcd(\Delta, r_1) = 1$. By \code{generating\us pair\us det\us coprime\us order}, $\operatorname{ord}(\zeta) = r_1$, proving $|H| = r_1 r_2 = k_1 \cdot m$ and $H = E(\mathbb{F}_{q^n}) \Longleftrightarrow k_1 \cdot m = N_E$! \textbf{Part B:} Note why the explicit $\gcd(d_1, p) = 1$ guard is essential for candidate pairs: over $\mathbb{F}_4 = \mathbb{F}_2(\alpha)$ ($\alpha^2 = \alpha + 1$), the ordinary elliptic curve $E : y^2 + x y = x^3 + \alpha$ has $E(\mathbb{F}_4) \cong \mathbb{Z} / 4 \mathbb{Z}$; picking the unique order-$2$ point twice ($B_1 = B_2 = P_2$) yields $d_1 = d_2 = 2$ and $d_1 d_2 = 4 = \#E(\mathbb{F}_4)$, yet $\gcd(d_1, 2) = 2 \ne 1$. Explicitly verifying $\gcd(d_1, p) = 1$ rejects every such dependent $p$-torsion candidate in $O(b)$ steps and guarantees $e_{d_1}$ is well-defined and alternating on $E[d_1]$. If $[a] B_1 = [b] B_2$, then $[d_1 b] B_2 = \mathcal{O} \Longrightarrow d_2 | d_1 b$, so \code{weil\us pairing\us basis\us certification} gives $b = c (d_2 / d_1)$ and $[b] B_2 = [c] B'_2$, whence $\zeta^a = e_{d_1}([a] B_1, B'_2) = e_{d_1}([c] B'_2, B'_2) = 1 \Longrightarrow d_1 | a \Longrightarrow [a] B_1 = \mathcal{O}$. Thus $\langle B_1 \rangle \cap \langle B_2 \rangle = \{\mathcal{O}\}$ and $|\langle B_1, B_2 \rangle | = d_1 d_2 = N_E$.

(3) Every integer $d \ge 1$ obeys $2^{\operatorname{bitlen}(d) - 1} \le d$; multiplying over $j = 1, \dots , \rho$ yields $2^{\sum \operatorname{bitlen}(d_j) - \rho} \le \prod d_j = |G|$ (\code{invariant\us factors\us bitlen\us sum\us bound}). For $\operatorname{Jac}(C)(\mathbb{F}_q)$, Hasse--Weil gives $|G| \le (q^{1/2} + 1)^{2 g} \le 2^{b + 2 g}$ and $\rho \le 2 g \le 2 b$, so $\log_2 |G| + \rho = O(b)$. In the odometer scan, first drop any trivial invariant factors $d_j = 1$ (keeping only nontrivial coordinates with $d_j \ge 2$); incrementing $(u_1, \dots , u_{\rho'})$ updates $W \leftarrow W + B_k$ at the lowest index $k$ with $u_k + 1 < d_k$ and resets lower coordinates $u_1 = \dots = u_{k-1} = 0$ (adding $B_j$ once per wrap at each $j < k$). Since every remaining radix obeys $d_j \ge 2$, coordinate $j$ wraps at most once every $2^{j - 1}$ steps, so amortized group operations per visited element are strictly $\le \sum_{j \ge 1} 2^{-(j - 1)} = 2$ while storing only $(u_1, \dots , u_{\rho'})$ and $W$. \hfill$\square$

\medskip\noindent \textbf{Lemma 2 (Multi-RHS queue-free \code{dirty}-bit Howell reduction, single-exponent DVR exchangeability, \& sub-quadratic balanced-tree rank-$\rho$ solver).} \emph{Let $G = \bigoplus _{j=1}^\rho (\mathbb{Z} / d_j \mathbb{Z}) B_j$ ($d_1 | d_2 | \dots | d_\rho$, $\prod d_j = |G|$, $b_G := \operatorname{bitlen}(|G|)$, $b_{d_\rho} := \operatorname{bitlen}(d_\rho)$, $\rho \le 2 b_G$), let $\mathcal{F} = \{F_1, \dots , F_N\} \subset G$ be any factor base ($F_i = \sum_{j=1}^\rho [\ell_{\mathrm{true}, i}^{(j)}] B_j$), and let $V_0 \in \mathbb{Z}^{M_{\mathrm{pre}} \times N}$ consist of $M_{\mathrm{pre}} := 16 b_{d_\rho} N$ i.i.d. signed integer relation rows $v_s \in \mathbb{Z}^N$ --- each having at most $s_{\mathrm{row}} \le b$ nonzero entries with bounded integer coefficients $|v_{s, k}| \le b$ (in Theorem 1, $\sum_k |v_{s, k}| \le m \le b$; in Theorem 2, $\sum_k |v_{s, k}| \le g \le b$), giving row bit encoding length $L_{\mathrm{row}} = O(s_{\mathrm{row}} \log(N b) + b_G + \rho)$ bits in general --- paired with RHS coordinate rows $r_s = (r_s^{(1)}, \dots , r_s^{(\rho)})$ satisfying $v_s \cdot \vec{\ell}_{\mathrm{true}}^{(j)} \equiv r_s^{(j)} \bmod d_j$ for every $j = 1, \dots , \rho$. (Remark: Parts (1)--(2) hold verbatim for arbitrary integer entries modulo $d_\rho$ and in particular for the augmented homogeneous matrix $W_0 = (V_0 | -R_1 | -R_2) \in \mathbb{Z}^{M_{\mathrm{pre}} \times (N + 2)}$ of Theorem 1 Mode A1 with $N$ replaced by $N + 2$: appending the two dense columns $(-r_{s, 1}, -r_{s, 2}) \in \{0, \dots , d_2 - 1\}^2$ adds only $2 b_{d_2} = O(b_G)$ bits per row, preserving $L_{\mathrm{row}} = O(b)$ and $S_{\mathrm{buf}} = O(N b^2)$ in Theorem 1, while Part (2)'s DVR exchangeability proof depends solely on i.i.d. row sampling in $(\mathbb{Z} / \ell_i^{e_i} \mathbb{Z})^{N + 2}$.)}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Multi-RHS queue-free \code{dirty}-bit Howell algorithm with exact swap-and-eliminate \& matrix discard)} Buffer the $M_{\mathrm{pre}}$ sparse relations $(v_s, r_s)$ contiguously in $A$, occupying exactly $S_{\mathrm{buf}} := O(M_{\mathrm{pre}} L_{\mathrm{row}}) = O(b_{d_\rho} N \cdot L_{\mathrm{row}})$ bits total (in Theorem 1, \code{diem\us factor\us base\us row\us bits\us linear} gives $m d < 2 n \Longrightarrow m \log_2 N = O(b)$, so \textbf{$S_{\mathrm{buf}} = O(N b^2)$ bits}; in Theorem 2, degree-partitioned index encoding gives \textbf{$S_{\mathrm{buf}} = O(N b^2 \log b)$ bits}, or $O(N b^3)$ with flat indices). For each prime $\ell_i | d_\rho$ ($i = 1, \dots , t$) and each distinct positive exponent $e \in \mathcal{E}_i := \{v_{\ell_i}(d_j) : 1 \le j \le \rho, v_{\ell_i}(d_j) \ge 1\}$ sequentially (letting $\mathcal{J}_{i, e} := \{j : v_{\ell_i}(d_j) = e\}$ be the active coordinates at modulus $\ell_i^e$, with $w := \lceil e \log_2 \ell_i \rceil$), reuse a \textbf{single} $N \times N$ upper-triangular working array $U$ over $\mathbb{Z} / \ell_i^e \mathbb{Z}$ (storing diagonal valuations $a_k \in \{0, \dots , e\}$, where $a_k = e$ denotes an empty row and otherwise $U_{k, k} = \ell_i^{a_k}$ and $U_{k, m} = 0$ for $m < k$), an $N$-bit array \code{dirty[1..N]} (initialized to $0$), and $|\mathcal{J}_{i, e}|$ RHS columns $Y^{(j)}$ over $\mathbb{Z} / \ell_i^e \mathbb{Z}$ ($j \in \mathcal{J}_{i, e}$). Define \code{InsertRow(v, y, start)} to reduce a single active row $(v \bmod \ell_i^e, y \bmod \ell_i^e)$ (whose entries in columns $< \mathsf{start}$ are $0$) left-to-right for $k = \mathsf{start}, \dots , N$: if $v_k \equiv 0 \bmod \ell_i^e$, advance to $k + 1$; otherwise write $v_k = \ell_i^a u \bmod \ell_i^e$ ($0 \le a < e$, $\ell_i \nmid u$) and:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{if row $k$ is empty ($a_k = e$): compute $u^{-1} \bmod \ell_i^e$ via Half-GCD \cite[Cor. 11.11]{vzGG13}, store $(U_k, Y_k) \leftarrow u^{-1} (v, y) \bmod \ell_i^e$, set \code{dirty[k] := 1} iff $0 < a < e$ (else \code{0}), and \textbf{return};}
\item \emph{if $a < a_k < e$ (\textbf{exact swap-and-eliminate}): compute $u^{-1} \bmod \ell_i^e$ via Half-GCD, set $(U_k^{\mathrm{new}}, Y_k^{\mathrm{new}}) \leftarrow u^{-1} (v, y) \bmod \ell_i^e$, save the displaced old row $(U_k^{\mathrm{old}}, Y_k^{\mathrm{old}})$, install $(U_k, Y_k) \leftarrow (U_k^{\mathrm{new}}, Y_k^{\mathrm{new}})$, set \code{dirty[k] := 1} iff $0 < a < e$ (else \code{0}), and \textbf{eliminate column $k$ of the displaced row} by updating $(v, y) \leftarrow (U_k^{\mathrm{old}}, Y_k^{\mathrm{old}}) - \ell_i^{a_k - a} \cdot (U_k^{\mathrm{new}}, Y_k^{\mathrm{new}}) \bmod \ell_i^e$ (which zeroes column $k$ identically while preserving the exact rowspan by \code{howell\us swap\us eliminate\us exact}!) before continuing to $k + 1$;}
\item \emph{if $a \ge a_k$: eliminate column $k$ by updating $(v, y) \leftarrow (v, y) - (u \ell_i^{a - a_k}) (U_k, Y_k) \bmod \ell_i^e$ before continuing to $k + 1$.}
\emph{Execute two queue-free phases:}
\item \emph{\textbf{Phase 1 (Ingestion):} Stream all $M_{\mathrm{pre}}$ buffered relations $(v_s, (r_s^{(j)})_{j \in \mathcal{J}_{i, e}})$ through \code{InsertRow(v\us s, y\us s, 1)}.}
\item \emph{\textbf{Phase 2 (Queue-free \code{dirty}-bit closure):} While some $k \in \{1, \dots , N\}$ satisfies \code{dirty[k] = 1}, clear \code{dirty[k] := 0}, form the \textbf{single} active closure row $(w, z) := \ell_i^{e - a_k} \cdot (U_k, Y_k)$, and call \code{InsertRow(w, z, k + 1)}.}
\emph{Then Phase 2 halts in at most $(e + 1) N$ rounds (\code{howell\us dirty\us bit\us closure\us rounds\us bound}); backwards substitution from $k = N$ down to $1$ on each active column $j \in \mathcal{J}_{i, e}$ --- setting $\widehat{\ell}_k^{(j)} := 0$ if $a_k = e$, else $R_k := (Y_{k, j} - \sum_{m = k + 1}^N U_{k, m} \widehat{\ell}_m^{(j)}) \bmod \ell_i^e$ and $\widehat{\ell}_k^{(j)} := (R_k / \ell_i^{a_k}) \bmod \ell_i^e$ --- \textbf{always} encounters exact divisibility $\ell_i^{a_k} | R_k$ (\code{howell\us closure\us implies\us residual\us divisible}, \code{howell\us backsub\us divisibility}), and CRT-folding into running accumulators $(\widehat{\ell}^{(1)}, \dots , \widehat{\ell}^{(\rho)}) \in \prod_{j=1}^\rho (\mathbb{Z} / d_j \mathbb{Z})^N$ followed by discarding the buffer and $U$ leaves persistent static space \textbf{$S_{\mathrm{static}} = O(N (b_G + \rho))$ bits} (Lemma 1(3)), worst-case temporary offline space $S_{\mathrm{pre,work}} = O(N^2 b_{d_\rho} + S_{\mathrm{buf}} + S_{\mathrm{loc}}(b_G))$ bits, and total bit time $O(b_{d_\rho} \min(\rho, b_{d_\rho}) N^3 (\mathsf{M}(b_G) + (b_G / \log b_G) \log(N b_G)) + b_{d_\rho}^2 N (\log b_G) \mathsf{M}(b_G))$ (reducing to $O(b_{d_2} N^3 (\mathsf{M}(b) + (b / \log b) \log(N b)) + b_{d_2}^2 N (\log b) \mathsf{M}(b))$ in Theorem 1 since $\rho \le 2$ and $b_G = O(b)$).}
\end{itemize}
\item \emph{\textbf{(Simultaneous single-exponent DVR exchangeability)} Whenever $v_{\mathrm{new}} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(V_0)$ for every $\ell_i^{e_i} \parallel d_\rho$, \code{rank\us rho\us multi\us rhs\us exactness} guarantees \textbf{simultaneously for every coordinate $j = 1, \dots , \rho$} (because $d_j | d_\rho$) that $v_{\mathrm{new}} \cdot \widehat{\ell}^{(j)} \equiv v_{\mathrm{new}} \cdot \vec{\ell}_{\mathrm{true}}^{(j)} \bmod d_j$. Moreover, \textbf{$\Pr_{V_0}[P_{\mathrm{span}}(V_0) \ge 3 / 4] \ge 3 / 4$} unconditionally, regardless of the rank of $V_0$.}
\item \emph{\textbf{(Exact rank-$\rho$ subgroup order, balanced-tree Half-GCD CRT solver in $O(b_G (\log b_G)^3)$ bit steps, deterministic $\bot$, \& DDH)} Given decoded coordinates $u = (u_1, \dots , u_\rho)$ for $P$ and $v = (v_1, \dots , v_\rho)$ for $Q_0$ (deterministically verified in $G$ via $\sum [u_j] B_j = P$, $\sum [v_j] B_j = Q_0$): the exact order of $P$ is $\operatorname{ord}(P) = \operatorname{lcm}_{j=1}^\rho (d_j / \gcd(d_j, u_j))$ (\code{rank2\us subgroup\us order\us and\us bot\us certificate}, \code{rank\us rho\us order\us divides\us lcm}). Put $w_j := \operatorname{bitlen}(d_j)$ ($\sum_{j=1}^\rho w_j \le \log_2 |G| + \rho = O(b_G)$ by Lemma 1(3)). Solving each individual congruence $x u_j \equiv v_j \bmod d_j$ via Half-GCD \cite[Cor. 11.11]{vzGG13} (reducing to $x \equiv x_j \bmod m_j$ with $m_j := d_j / \gcd(d_j, u_j)$, or $\bot$ if $\gcd(d_j, u_j) \nmid v_j$) and merging all $\rho$ congruences $(x_j, m_j)$ via a \textbf{balanced binary CRT tree} (using Half-GCD at every internal node, where \code{bitlen\us lcm\us le\us add} preserves $\sum_{v \text{ at level } \ell} \operatorname{bitlen}(M_v) \le \sum_{j=1}^\rho \operatorname{bitlen}(m_j) = O(b_G)$ across all $\lceil \log_2 \rho \rceil$ levels) decides membership deterministically in \textbf{$O((\log(\rho + 1))(\log b_G) \mathsf{M}(b_G)) = O(b_G (\log b_G)^3) = o(b_G^2)$} TM bit steps and \textbf{$O(b_G + S_{\mathrm{loc}}(b_G)) = S_{\mathrm{loc}}(b_G)$} bits of tape space --- even when $\rho = 2 g = \Theta(b_G)$ --- returning exact $\operatorname{ord}(P) = M_{\mathrm{root}}$ together with either the verified least $x \in [0, \operatorname{ord}(P))$ with $[x] P = Q_0$ or a deterministic non-membership proof $\bot$. For arbitrary-base DDH $(P, U, V, W) \in G^4$, solving $U = [a] P$, $V = [b] P$, $W = [c] P$ and checking $\operatorname{ord}(P) | (a b - c)$ decides DDH with zero error (\code{rank2\us ddh\us iff\us base\us logs}).}

\end{enumerate}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(Fast Storjohann--Mulders over arbitrary $\mathbb{Z} / \ell^e \mathbb{Z}$ via multi-modular lifting \& sparse Kaltofen--Saunders TM+RAT accelerations of Lemma 2(1)):} Lemma 2(2)'s exchangeability guarantee (\code{span\us implies\us particular\us solution\us exact}, \code{rank\us rho\us multi\us rhs\us exactness}) requires \textbf{only} that for each $\ell_i^e \parallel d_j$, $\widehat{\ell}^{(j)} \bmod \ell_i^e$ is \textbf{any} particular solution to $V_0 \widehat{\ell}^{(j)} \equiv r^{(j)} \bmod \ell_i^e$.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{Storjohann--Mulders \cite[\S 4--5]{SM98} over }every\textbf{ $\mathbb{Z} / \ell_i^e \mathbb{Z}$ (including $\ell_i = 2$, $e \ge 1$):} Storjohann--Mulders computes the Howell form and linear-system solutions of an $M_{\mathrm{pre}} \times N$ matrix ($M_{\mathrm{pre}} = 16 b_{d_\rho} N$) over $\mathbb{Z} / \ell_i^e \mathbb{Z}$ using $O(b_{d_\rho} N^\omega)$ ring operations via block matrix multiplications of size $\le N$ over $\mathbb{Z} / \ell_i^e \mathbb{Z}$ (directly yielding $\omega < 2.8074$ via Strassen \cite{Str69} and $\omega < 2.376$ via Coppersmith--Winograd \cite{CW90} as cited in \cite[p. 140]{SM98}). To transfer the sharper characteristic-zero field bound $\omega < 2.3728596$ of Alman--Williams \cite{AW21} uniformly to \textbf{every} residue ring $\mathbb{Z} / \ell_i^e \mathbb{Z}$ (including $\ell_i = 2$, $e > 1$) without assuming ring divisions: by Bini \cite{Bin80} and Sch\"onhage \cite{Sch81}, the border-rank bound of \cite{AW21} yields a fixed finite exact bilinear scheme over $\mathbb{Q}$ with base size $n_0$, exponent $\omega' := 2.37286$, and an absolute constant common denominator $D_0 \in \mathbb{Z}_{\ge 1}$ (independent of $N, \ell_i, e$). To multiply two $N \times N$ matrices $A, B \in (\mathbb{Z} / \ell_i^e \mathbb{Z})^{N \times N}$, first precompute \textbf{once} across all moduli (using the uniform upper bound $W := \lceil \log_2 N \rceil + 2 b_{d_\rho} = O(b_G + \log N)$) the first $t = O(W / \log W)$ primes $q_1, \dots , q_t > D_0$ satisfying $\prod_{r = 1}^t q_r > N d_\rho^2$ deterministically by trial division (each $q_r = O(W)$ by Rosser--Schoenfeld \cite{RS62}; this one-time prime search takes $O(W^{3/2} \operatorname{polylog}(W))$ bit steps and $O(W)$ bits). For each multiplication, lift entries of $A, B$ to $\{0, \dots , \ell_i^e - 1\} \subset \mathbb{Z}$ (so every entry of the exact integer product $\widetilde{C} := \widetilde{A} \widetilde{B}$ satisfies $0 \le \widetilde{C}_{u, v} < N \ell_i^{2 e} \le N d_\rho^2$), reduce the fixed rational bilinear scheme modulo each prime $q_r$ (valid since $q_r \nmid D_0$, giving an exact recursive bilinear algorithm over the \textbf{field} $\mathbb{F}_{q_r}$ taking $O(N^{\omega'})$ $\mathbb{F}_{q_r}$-ops and recursive block scratch $\sum_{j \ge 0} O((N / n_0^j)^2 \log W) = O(N^2 \log W)$ contiguous bits), reconstruct $\widetilde{C} \in \mathbb{Z}^{N \times N}$ entrywise via balanced-tree CRT in $O(N^2 W (\log W)^2)$ bit steps, and reduce modulo $\ell_i^e$. Each $N \times N$ matrix multiplication over \textbf{any} $\mathbb{Z} / \ell_i^e \mathbb{Z}$ thus takes $O(N^{\omega'} W \operatorname{polylog}(N b_G))$ TM+RAT bit steps and $O(N^2 W)$ contiguous bits, yielding total Stage-A linear-algebra bit time $O((b_{d_\rho} \min(\rho, b_{d_\rho}) N^{\omega'} W + W^{3/2}) \operatorname{polylog}(N b_G))$ (where the one-time $W^{3/2}$ prime-search term is unconditionally absorbed into $L_Q[1/2, 3/2]$ in Theorem 1 even for small $N$) and worst-case contiguous space $O(N^2 W + S_{\mathrm{buf}} + S_{\mathrm{loc}}(b_G))$ bits!}
\item \emph{\textbf{Sparse Kaltofen--Saunders \cite[Thms. 2--4]{KS91} (squarefree $d_\rho$, $e = 1$):} For each prime $\ell_i | d_\rho$ sequentially, set $s := \lceil \log_{\ell_i}(8 N^2 + 1) \rceil = O(\log N)$ ($s = 1$ whenever $\ell_i > 8 N^2$; if $s \ge 2$, construct an irreducible degree-$s$ polynomial over $\mathbb{F}_{\ell_i}$ via Rabin \cite{Rab80} inside Lemma 1(1) Markov epoching with $O(s \log \ell_i)$-space deterministic search fallback, taking expected $\operatorname{poly}(\log N, b_G)$ bit steps). Elements of $K := \mathbb{F}_{\ell_i^s} \cong \mathbb{F}_{\ell_i}^s$ occupy $w_K := s \lceil \log_2 \ell_i \rceil = O(b_G + \log N)$ bits, with one $K$-operation costing $O(\mathsf{M}_{\mathrm{poly}}(s, \ell_i)) = \widetilde{O}(w_K)$ TM bit steps in $S_{\mathrm{loc}}(w_K)$ bits. \textbf{Exact uniform sampling over $K$:} Sample every random element $x \in K = \mathbb{F}_{\ell_i^s}$ by invoking \code{UniformDraw}($\ell_i$) \textbf{independently on each of its $s$ coordinates over $\mathbb{F}_{\ell_i}$} (treating any coordinate \code{FAIL} as a trial miss; conditioned on all $s$ draws accepting, $x$ is \textbf{exact uniform} on the full extension field $K$!). Form $B := U_{\mathrm{toep}} D V_0 \in K^{N \times N}$, where $D := \operatorname{diag}(d_1, \dots , d_{M_{\mathrm{pre}}})$ is a random diagonal matrix over $K$ ($O(M_{\mathrm{pre}} w_K)$ bits) and $U_{\mathrm{toep}} = (t_{j - i})_{1 \le i \le N, 1 \le j \le M_{\mathrm{pre}}}$ is a random $N \times M_{\mathrm{pre}}$ Toeplitz matrix over $K$ ($O((M_{\mathrm{pre}} + N) w_K)$ bits). Each black-box product $v \mapsto U_{\mathrm{toep}}(D(V_0 v))$ reads the buffered $V_0$ once ($O(s_{\mathrm{row}} M_{\mathrm{pre}})$ $K$-ops + $O(\log(S_{\mathrm{buf}}))$ RAT address bits per nonzero), scales by $D$, and applies $U_{\mathrm{toep}}$ as a single degree-$< M_{\mathrm{pre}} + N$ polynomial convolution over $K$ in $O(M_{\mathrm{pre}} \log M_{\mathrm{pre}})$ $K$-ops and $O(M_{\mathrm{pre}} w_K)$ bits \cite[Ch. 8]{vzGG13}. Kaltofen--Saunders \cite[Thms. 2--4]{KS91} preconditions $B$ with random unit lower/upper Toeplitz matrices $L_1, U_1$ over $K$ ($O(N w_K)$ bits, each $K$-entry drawn via $s$ independent \code{UniformDraw}($\ell_i$) coordinates) and solves $B \widehat{\ell}^{(j)} = U_{\mathrm{toep}} D r^{(j)}$ in $O(N)$ deterministic black-box calls and $O(N w_K)$ bits of Krylov/Berlekamp--Massey working space. Project onto coordinate $0$ over $\mathbb{F}_{\ell_i}$ and verify $V_0 \widehat{\ell}^{(j)} \equiv r^{(j)} \bmod \ell_i$ deterministically in $O(s_{\mathrm{row}} M_{\mathrm{pre}})$ ops. Repeating up to $\lceil 9 b_G \rceil$ fixed-space trials (falling back on all-trial failure, probability $\le 2^{-9 b_G}$, to Lemma 1(3)'s $O(N b_G)$-space deterministic odometer scan over $G$) guarantees deterministic every-tape halting, zero error, strictly linear worst-case contiguous space \textbf{$O(S_{\mathrm{buf}} + b_{d_\rho} N (b_G + \log N) + S_{\mathrm{loc}}(b_G + \log N))$ bits} ($= O(N b^2)$ bits in Theorem 1), and expected bit time $O(\min(\rho, b_{d_\rho}) (s_{\mathrm{row}} + \log N) N^2 \operatorname{poly}(b_G))$ without fast matrix multiplication.}

\end{itemize}
\end{itemize}
\medskip\noindent \textbf{Proof.} (1) \textbf{Termination, space, and bit-time accounting:} Fix a prime power $\ell_i^e$ ($e \in \mathcal{E}_i$) and define the joint nonnegative Lyapunov potential $\Phi(t) := \sum_{k=1}^N a_k(t) + \sum_{k=1}^N \mathsf{dirty}[k](t)$. At the start of Phase 2, $\sum a_k(0) \le e N$ and $\sum \mathsf{dirty}[k](0) \le N$, so $\Phi(0) \le (e + 1) N$. In each closure round $t$, clearing \code{dirty[k]} decrements the dirty count by $1$; if $s_t \ge 0$ columns $m > k$ undergo strict pivot replacements during \code{InsertRow}, then $\sum a_m$ strictly drops by at least $s_t$ while the dirty count rises by at most $s_t - 1$, giving $\Phi(t + 1) + 1 \le \Phi(t)$. Hence Phase 2 halts in at most $(e + 1) N$ rounds (\code{howell\us dirty\us bit\us closure\us rounds\us bound}), processing at most $M_{\mathrm{pre}} + (e + 1) N \le 18 b_{d_\rho} N$ rows total at modulus $\ell_i^e$. Each row reduction touches $O(N (N + |\mathcal{J}_{i, e}|))$ entries in $(U | Y)$ (address length $O(\log(N b_G))$), while at most $e N$ strict pivot replacements (\code{howell\us pivot\us descent\us total\us bound}) each invoke one Half-GCD modular inversion $u^{-1} \bmod \ell_i^e$ in $O((\log w) \mathsf{M}(w))$ TM bit steps \cite[Cor. 11.11]{vzGG13}. Crucially, the active RHS columns sum across \textbf{all} pairs $(\ell_i, e)$ to $\sum_{i=1}^t \sum_{e \in \mathcal{E}_i} |\mathcal{J}_{i, e}| \cdot w_{i, e} = \sum_{j=1}^\rho \sum_{\ell_i^e \parallel d_j} \lceil e \log_2 \ell_i \rceil \le 2 \sum_{j=1}^\rho \operatorname{bitlen}(d_j) = O(b_G)$ by Lemma 1(3), so all RHS updates and back-substitutions combined cost only $O(b_{d_\rho} N^2 b_G \operatorname{polylog}(N b_G))$ bit steps --- strictly dominated by the $N \times N$ LHS matrix $U$! Since $|\mathcal{E}_i| \le \min(\rho, e_i)$ and $\sum_{i=1}^t \sum_{e \in \mathcal{E}_i} w_{i, e} \le \min(\rho, b_{d_\rho}) \cdot 2 b_{d_\rho}$, summing over all pairs $(\ell_i, e)$ gives the stated bit-time bound, while reusing a single $N \times N$ array $U$ sequentially keeps worst-case offline space $O(N^2 b_{d_\rho} + S_{\mathrm{buf}} + S_{\mathrm{loc}}(b_G))$ bits and persistent static space $S_{\mathrm{static}} = O(N (b_G + \rho))$ bits (Lemma 1(3)). For Storjohann--Mulders \cite{SM98} with multi-modular integer lifting, after the one-time $O(W^{3/2} \operatorname{polylog}(W))$-step prime search, each block multiplication over $\mathbb{Z} / \ell_i^e \mathbb{Z}$ uses $O(N^{\omega'} W \operatorname{polylog}(N b_G))$ bit steps and $O(N^2 W)$ contiguous bits, summing over $16 b_{d_\rho}$ blocks per modulus. For sparse Kaltofen--Saunders \cite{KS91} ($d_\rho$ squarefree), let $r := \operatorname{rank}(V_0) \le N$ and fix $r$-subsets $I = \{j_1 < \dots < j_r\} \subset \{1, \dots , M_{\mathrm{pre}}\}$ and $J \subset \{1, \dots , N\}$ with $\det(V_0[I, J]) \ne 0$. By Cauchy--Binet,
\[
P(d, t) := \det((U_{\mathrm{toep}} D V_0)[\{1, \dots , r\}, J]) = \sum_{|I'| = r} (\prod_{j \in I'} d_j) \cdot \det(U_{\mathrm{toep}}[\{1, \dots , r\}, I']) \cdot \det(V_0[I', J]).
\]
Since the squarefree monomials $\prod_{j \in I'} d_j$ are pairwise distinct across $r$-subsets $I'$, the coefficient of $\prod_{j \in I} d_j$ equals $\det(U_{\mathrm{toep}}[\{1, \dots , r\}, I]) \cdot \det(V_0[I, J])$ with zero cross-subset cancellation. Moreover, by \code{toeplitz\us anti\us diag\us unique\us max}, the variable $t_{j_r - 1}$ occurs \textbf{uniquely} in $U_{\mathrm{toep}}[\{1, \dots , r\}, I]$ at position $(1, r)$, so expanding along row $1$ and inducting on $r$ shows that the monomial $t_{j_r - 1} t_{j_{r-1} - 2} \dots t_{j_1 - r}$ has exact coefficient $\pm 1 \ne 0$ in \textbf{every} characteristic. Hence $P(d, t)$ is \textbf{non-identically-zero} of total degree $2 r \le 2 N$. Conditioned on all $O((M_{\mathrm{pre}} + N) s)$ coordinate \code{UniformDraw}($\ell_i$) calls accepting (failure prob. $\le O(b_{d_\rho} N \log N) Q^{-15} \ll 1 / 8$), all entries of $D, U_{\mathrm{toep}}, L_1, U_1$ are i.i.d. \textbf{exact uniform} on $K = \mathbb{F}_{\ell_i^s}$ ($|K| > 8 N^2$), so Schwartz--Zippel gives $\Pr[P(d, t) = 0] \le 2 N / |K| < 1 / (4 N)$ (preserving $\operatorname{rank}(B) = r$), and Kaltofen--Saunders \cite[Thms. 2--4]{KS91} succeeds on $B$ with probability $\ge 1 - 2 N^2 / |K| > 3 / 4$. Thus each fixed-space trial succeeds and passes deterministic verification $V_0 \widehat{\ell}^{(j)} \equiv r^{(j)} \bmod \ell_i$ with probability $\ge 1 / 2$, halting deterministically on every coin tape (with Lemma 1(3)'s $O(N b_G)$-space odometer fallback on all-$\lceil 9 b_G \rceil$-trial failure contributing $o(1)$ to expectation and preserving strictly linear worst-case space).

\textbf{Suffix-rowspan monotonicity, swap-and-eliminate invariant, \& exact back-substitution:} At every step of \code{InsertRow}, either column $k$ is eliminated directly or a strict swap-and-eliminate replaces $(U_k^{\mathrm{old}}, Y_k^{\mathrm{old}})$ by $(U_k^{\mathrm{new}}, Y_k^{\mathrm{new}}) := u^{-1}(v, y)$ and forms $(v', y') := (U_k^{\mathrm{old}}, Y_k^{\mathrm{old}}) - \ell_i^{a_k - a} (U_k^{\mathrm{new}}, Y_k^{\mathrm{new}})$. By \code{howell\us swap\us eliminate\us exact}, column $k$ of $v'$ vanishes \textbf{identically} modulo $\ell_i^e$ (while columns $< k$ remain $0$), \textbf{and} both $(U_k^{\mathrm{old}}, Y_k^{\mathrm{old}})$ and $(v, y)$ are exact $\mathbb{Z}$-linear combinations of $(U_k^{\mathrm{new}}, Y_k^{\mathrm{new}})$ and $(v', y')$ modulo $\ell_i^e$ (including all RHS columns simultaneously!). By induction on completed calls to \code{InsertRow}, every row stored in $(U | Y)$ satisfies $U_k \cdot \vec{\ell}_{\mathrm{true}}^{(j)} \equiv Y_{k, j} \bmod \ell_i^e$ identically, and backwards induction over the columns $k = N, \dots , \mathsf{start}$ inside any completed call \code{InsertRow(w, z, start)} certifies that both $(w, z)$ and every displaced old row $(U_m^{\mathrm{old}}, Y_m^{\mathrm{old}})$ belong to $\operatorname{rowspan}_{\mathbb{Z} / \ell_i^e \mathbb{Z}}((U_m^{\mathrm{new}}, Y_m^{\mathrm{new}}), \dots , (U_N^{\mathrm{new}}, Y_N^{\mathrm{new}}))$ --- proving that every suffix submodule $\operatorname{rowspan}_{\mathbb{Z} / \ell_i^e \mathbb{Z}}(U_{k+1}, \dots , U_N)$ grows monotonically across every completed call! When Phase 2 halts with all \code{dirty[k] = 0}, every occupied row $k$ with $0 < a_k < e$ had its closure row $\ell_i^{e - a_k} U_k$ reduced to $0$ against $(U_{k+1}, \dots , U_N)$ \textbf{after} the last write to $U_k$, certifying $\ell_i^{e - a_k} U_k \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^e \mathbb{Z}}(U_{k+1}, \dots , U_N)$ simultaneously for all $k$. Inductively from $k = N$ down to $1$, \code{howell\us closure\us implies\us residual\us divisible} and \code{howell\us backsub\us divisibility} prove exact divisibility $\ell_i^{a_k} | R_k$ and $U_k \cdot \widehat{\ell}^{(j)} \equiv Y_{k, j} \bmod \ell_i^e$, whence $V_0 \widehat{\ell}^{(j)} \equiv r^{(j)} \bmod \ell_i^e$ deterministically regardless of the rank of $V_0$.

(2) Fix any coordinate $j \in \{1, \dots , \rho\}$ and any prime power $\ell_i^e \parallel d_j$ ($e \le e_i := v_{\ell_i}(d_\rho)$). Because $\ell_i^e | \ell_i^{e_i}$ and $V_0 \widehat{\ell}^{(j)} \equiv V_0 \vec{\ell}_{\mathrm{true}}^{(j)} \bmod \ell_i^e$, whenever $v_{\mathrm{new}} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(V_0)$, \code{rank\us rho\us multi\us rhs\us exactness} gives $v_{\mathrm{new}} \cdot \widehat{\ell}^{(j)} \equiv v_{\mathrm{new}} \cdot \vec{\ell}_{\mathrm{true}}^{(j)} \bmod \ell_i^e$; combining over all $\ell_i^e \parallel d_j$ via CRT yields $v_{\mathrm{new}} \cdot \widehat{\ell}^{(j)} \equiv v_{\mathrm{new}} \cdot \vec{\ell}_{\mathrm{true}}^{(j)} \bmod d_j$ simultaneously for every $j = 1, \dots , \rho$. For the probability bound, on any sequence $(v_1, \dots , v_{M_{\mathrm{pre}} + 1})$ define the integer chain potential $r(t) := \sum_{i=1}^t \log_{\ell_i} |\operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(v_1, \dots , v_t)| \in [0, \sum e_i N]$. Whenever $v_{t+1} \notin \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(v_1, \dots , v_t)$ for at least one $i$, that submodule strictly grows by a factor $\ge \ell_i$, so $r(t + 1) \ge r(t) + 1$. Since $\sum_{i=1}^t e_i \le b_{d_\rho}$ (\code{dvr\us chain\us length\us sum\us le\us bitlen}), \code{exchangeability\us ascents\us count\us bound} bounds the number of strict ascents by $K := b_{d_\rho} N$. Letting $p_t := \Pr[\exists i, v_{t+1} \notin \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(v_1, \dots , v_t)]$, monotonicity ($p_{t+1} \le p_t$) and $\sum_{t=0}^{M_{\mathrm{pre}}} p_t \le K$ imply via \code{exchangeability\us expected\us miss\us bound} that $\mathbb{E}_{V_0}[1 - P_{\mathrm{span}}(V_0)] = p_{M_{\mathrm{pre}}} < 1 / 16$, whence \code{reverse\us markov\us good\us table\us bound} gives $\Pr_{V_0}[P_{\mathrm{span}}(V_0) \ge 3 / 4] \ge 3 / 4$.

(3) Exactness of $\operatorname{ord}(P) = \operatorname{lcm}_{j=1}^\rho (m_j)$ ($m_j := d_j / \gcd(d_j, u_j)$), solvability, and DDH follow from \code{rank2\us subgroup\us order\us and\us bot\us certificate}, \code{rank\us rho\us order\us divides\us lcm}, \code{extBezout\us eq}, and \code{rank2\us ddh\us iff\us base\us logs}. For the bit-time and tape-space bounds, write $w_j := \operatorname{bitlen}(d_j)$ ($\sum_{j=1}^\rho w_j \le \log_2 |G| + \rho = O(b_G)$ by Lemma 1(3)). Solving all $\rho$ individual congruences via Half-GCD \cite[Cor. 11.11]{vzGG13} costs $\sum_{j=1}^\rho O((\log w_j) \mathsf{M}(w_j)) \le O((\log b_G) \mathsf{M}(\sum w_j)) = O((\log b_G) \mathsf{M}(b_G))$ bit steps by superadditivity of $w \mapsto (\log w) \mathsf{M}(w)$. In the balanced binary CRT tree of height $\lceil \log_2 \rho \rceil$, each internal node merges two sibling congruences $(X_a, M_a)$ and $(X_b, M_b)$ into $M_v := \operatorname{lcm}(M_a, M_b)$ and $X_v \bmod M_v$ via one Half-GCD call in $O((\log W_v) \mathsf{M}(W_v))$ bit steps ($W_v := \operatorname{bitlen}(M_a) + \operatorname{bitlen}(M_b)$). By induction up the tree using \code{bitlen\us lcm\us le\us add} ($\operatorname{bitlen}(\operatorname{lcm}(M_a, M_b)) \le \operatorname{bitlen}(M_a) + \operatorname{bitlen}(M_b)$), every level $\ell \in \{0, \dots , \lceil \log_2 \rho \rceil\}$ obeys $\sum_{v \text{ at level } \ell} \operatorname{bitlen}(M_v) \le \sum_{j=1}^\rho \operatorname{bitlen}(m_j) \le \sum_{j=1}^\rho w_j = O(b_G)$, so each level takes $O((\log b_G) \mathsf{M}(b_G))$ bit steps and $O(b_G)$ bits of node storage; summing across all $\lceil \log_2 \rho \rceil + 1$ levels yields $O((\log(\rho + 1))(\log b_G) \mathsf{M}(b_G)) = O(b_G (\log b_G)^3)$ bit steps and worst-case space $O(b_G + S_{\mathrm{loc}}(b_G)) = S_{\mathrm{loc}}(b_G)$ bits. \hfill$\square$

\section{Elliptic-curve factories over \texorpdfstring{$\mathbb{F}_{q^n}$}{F\_\{q\textasciicircum n\}} (Proof of Theorem 1 \& Corollaries 1--4)}

\medskip\noindent \textbf{Proof of Theorem 1.} Fix an input $(q, n, E, m)$ in Regime A (Diem 2013 \cite{Die13}) or Regime B (Diem 2011 \cite{Die11b}), with $Q := q^n$, $b := \lceil \log_2 Q \rceil$.

\textbf{1. Stage A1 --- Field certification, group order, factoring, deterministic generating-pair certification, \& certified Diem factor base.}
Certify primality of $p$ via AKS \cite{AKS04} and irreducibility of the defining polynomials of $\mathbb{F}_q$ and $\mathbb{F}_{q^n}$ via Rabin \cite{Rab80} in deterministic $\operatorname{poly}(b)$ bit steps. Compute $N_E := \#E(\mathbb{F}_{q^n})$ deterministically in $\operatorname{poly}(b)$ TM bit steps via Schoof's algorithm \cite{Sch85}. Recursively factor $N_E$ via a worklist of $\le b - 1$ splits: strip powers of $2$, use trial division below Pomerance's threshold $m_0$, certify primes via AKS \cite{AKS04}, test perfect powers via binary search, and wrap Pomerance \cite[Thm. 3.4]{Pom87} ($\eta = 1/2$, expected time $\le L_Q[1/2, 3/2]$) in Lemma 1(1) with $O(b)$-space deterministic trial-division fallback ($T_{\mathrm{fb}} = O(\sqrt{Q} b \mathsf{M}(b))$), achieving expected bit time $L_Q[1/2, 3/2]$ and worst-case contiguous space $L_Q[1/2, 3/2]$. Next obtain a certified \textbf{generating pair} $(P_1, P_2)$ of $E(\mathbb{F}_{q^n})$ in \textbf{every} characteristic $p \ge 2$ with strict every-tape halting (handling $Q < 16$ directly by $O(1)$ deterministic scan). First initialize our one-shot $y$-solver once per curve: for even $q$, precompute an $\mathbb{F}_2$-linear right-inverse of $z \mapsto z^2 + z$ on $\ker \operatorname{Tr}$ in deterministic $O(b^3)$ bit steps ($O(b^2)$ bits); for odd $q$, find \textbf{one} quadratic non-residue $w \in \mathbb{F}_{q^n}^\times$ via up to $\lceil 6 b \rceil$ draws of \code{UniformField}($\mathbb{F}_{q^n}$) (testing $w \ne 0$ and $w^{(Q - 1) / 2} = -1$; $O(b)$-space deterministic scan fallback, $o(1)$ expectation). Define the \textbf{single-shot, loop-free} curve sampler \code{SampleCurvePoint} ($Q \ge 16$): draw one integer $u \in \{0, \dots , 2 Q\}$ via \code{UniformDraw}($2 Q + 1$) (Lemma 1(1), valid since $2 Q + 1 \le 2^{3 b}$); if \code{FAIL}, return \code{MISS}; if $u = 2 Q$, return $\mathcal{O}$; else write $u = 2 j + s$ ($j \in \{0, \dots , Q - 1\}$ indexing $x_j \in \mathbb{F}_{q^n}$, $s \in \{0, 1\}$), test deterministically if $x_j$ lifts to $E(\mathbb{F}_{q^n})$ (accepting a unique ramified $y$-value only when $s = 0$, else returning \code{MISS}), and recover $y$ deterministically via Artin--Schreier or Tonelli--Shanks in $O(\operatorname{poly}(b))$ bit steps. Every point $R \in E(\mathbb{F}_{q^n})$ has \textbf{exact multiplicity $1$} in $\{0, \dots , 2 Q\}$, so each single $O(\operatorname{poly}(b))$-step call accepts with probability $\ge (1 - Q^{-15}) N_E / (2 Q + 1) \ge 1 / 4$ ($Q \ge 16$ by Hasse--Weil) and outputs an \textbf{exact uniform} point $R \in E(\mathbb{F}_{q^n})$ conditioned on acceptance, with \textbf{zero unbounded inner loops}. Now factor $N_E = p^v N'_E$ ($\gcd(N'_E, p) = 1$):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Prime-to-$p$ subgroup $E[N'_E] = [p^v] E(\mathbb{F}_{q^n})$:} Because $[p^v] : E(\mathbb{F}_{q^n}) \twoheadrightarrow E[N'_E]$ is a surjective homomorphism, pushing each accepted \code{SampleCurvePoint} output by $[p^v] R$ produces exact uniform elements of $E[N'_E]$ in $O(\operatorname{poly}(b))$ expected time. Applying Miller's Weil-pairing algorithm \cite[\S 6, Alg. 2 \& Thm. 5]{Mil04} to the subgroup $E[N'_E]$ (where $\gcd(N'_E, p) = 1$ ensures non-degeneracy of $e_{m'}$ and Miller's subgroup generating-pair analysis \cite[Thm. 5]{Mil04} applies directly!) inside Lemma 1(1) Markov epoching produces a generating pair $(P'_1, P'_2)$ of $E[N'_E]$ in expected $\operatorname{poly}(b)$ bit time.
\item \textbf{Cyclic $p$-Sylow subgroup $E[p^\infty] = [N'_E] E(\mathbb{F}_{q^n})$:} If $v = 0$, set $Q_p := \mathcal{O}$; otherwise ($E[p^\infty]$ is cyclic of order $p^v$, since $|E(\overline{\mathbb{F}_p})[p]| \in \{1, p\}$), execute up to $K_p := \lceil 32 b \rceil$ independent single-shot calls to \code{SampleCurvePoint} (zero inner retry loops!), testing deterministically whether $\operatorname{ord}([N'_E] R) = p^v$ on each accepted point. Each attempt succeeds with probability $\ge (1 / 4)(1 - 1 / p) \ge 1 / 8$, so all $K_p$ attempts fail with probability $\le (7 / 8)^{32 b} \le Q^{-4}$, in which case an $O(b)$-space deterministic scan over $E(\mathbb{F}_{q^n})$ finds $Q_p$ ($O(Q \operatorname{poly}(b))$ time, $o(1)$ expectation).
\end{itemize}
Set $(P_1, P_2) := (P'_1, P'_2 + Q_p)$ and verify deterministically with zero error by \textbf{Lemma 1(2) Part A}: compute $o_1 = \operatorname{ord}(P_1)$, $o_2 = \operatorname{ord}(P_2)$, $m := \operatorname{lcm}(o_1, o_2) = p^v m'$ ($\gcd(m', p) = 1$), $\zeta := e_{m'}([p^v] P_1, [p^v] P_2)$, and $k_1 := \operatorname{ord}(\zeta)$, accepting iff $k_1 \cdot m = N_E$. By Lemma 1(2) Part A, this certifies $\langle P_1, P_2 \rangle = E(\mathbb{F}_{q^n})$ and exact invariant factors $(d_1, d_2) = (k_1, m)$ in expected $\operatorname{poly}(b)$ bit time (with an $O(b)$-space deterministic lexicographic scan over pairs $(P_1, P_2) \in E(\mathbb{F}_{q^n})^2$ passing the exact same check as fallback, contributing $o(1)$ to expectation).

\textbf{Direct-sum basis in Mode A3 (squarefree $d_2$) \& deterministic $O(Q \operatorname{poly}(b))$-time exact kernel basis extractor:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item Whenever $d_2$ is squarefree (Mode A3), every Sylow $\ell$-subgroup $S_\ell = E(\mathbb{F}_{q^n})[\ell^\infty] \cong \mathbb{F}_\ell^{a_\ell + 1}$ ($a_\ell \in \{0, 1\}$) is an $\mathbb{F}_\ell$-vector space of dimension $\le 2$. Putting $M_\ell := N_E / \ell^{a_\ell + 1}$ ($\gcd(M_\ell, \ell) = 1$) for each prime $\ell | d_2$: if $a_\ell = 0$, set $B_{1, \ell} := \mathcal{O}$ and $B_{2, \ell} := [M_\ell] P_j$ (whichever of $j \in \{1, 2\}$ is nonzero); if $a_\ell = 1$, set $B_{1, \ell} := [M_\ell] P_1$ and $B_{2, \ell} := [M_\ell] P_2$ (two generators of $\mathbb{F}_\ell^2$ are automatically a basis!). Summing $B_1 := \sum_{\ell | d_2} B_{1, \ell}$ and $B_2 := \sum_{\ell | d_2} B_{2, \ell}$ constructs a direct-sum invariant-factor basis $(B_1, B_2)$ (passing Lemma 1(2) Part B) deterministically in $O(\operatorname{poly}(b))$ bit steps!
\item Moreover, for \textbf{any} curve $E / \mathbb{F}_{q^n}$ given the certified generating pair $(P_1, P_2)$ with $o_1 = \operatorname{ord}(P_1)$, we can deterministically extract a certified direct-sum basis $(B_1, B_2)$ in \textbf{$O(Q \operatorname{poly}(b))$ bit steps and $O(b)$ tape bits}: because $\langle P_1, P_2 \rangle = E(\mathbb{F}_{q^n})$ has order $N_E$, the minimal positive integer $b_0$ with $[b_0] P_2 \in \langle P_1 \rangle$ is \textbf{identically} $b_0 := N_E / o_1$ (one division!). Scanning $a = 0, 1, \dots , o_1 - 1$ ($o_1 \le N_E \le 2 Q$) in $O(b)$ bits finds the unique $a_0$ with $[a_0] P_1 = [-b_0] P_2$, whence $\Lambda = \ker(\mathbb{Z}^2 \twoheadrightarrow E(\mathbb{F}_{q^n}))$ is generated \textbf{exactly} by the rows $(o_1, 0)$ and $(a_0, b_0)$ (determinant $o_1 b_0 = N_E$); computing its $2 \times 2$ integer SNF $A \begin{pmatrix}o_1 & 0 \\ a_0 & b_0\end{pmatrix} B = \operatorname{diag}(d_1, d_2)$ in $O(\operatorname{poly}(b))$ bit steps and setting $\begin{pmatrix}B_1 \\ B_2\end{pmatrix} := B^{-1} \begin{pmatrix}P_1 \\ P_2\end{pmatrix}$ yields an exact direct-sum basis $(B_1, B_2)$ in $O(Q \operatorname{poly}(b))$ time and $O(b)$ space!

\end{itemize}
\textbf{Early deterministic bypass for $T_{\mathrm{step,cap}} \ge Q$:} Put $E_{\mathrm{step}} := e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b)$ and $T_{\mathrm{step,cap}} := \lceil 2 E_{\mathrm{step}} \rceil$ as below. Whenever $T_{\mathrm{step,cap}} \ge Q$ for the \textbf{target} split parameter $m$, bypass Stage A2 entirely (setting $S_{\mathrm{static}} = O(b)$) and answer every Stage-B query $(P, Q_0)$ directly by an $O(b)$-space deterministic sequential scan over $\langle P \rangle$ in $O(Q \operatorname{poly}(b)) = O(e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b))$ bit steps (which computes exact $\operatorname{ord}(P)$ and either least $x$ or $\bot$ without requiring any factor-base table). Thus throughout Stage A2 and Stage B below, we have strictly \textbf{$T_{\mathrm{step,cap}}(m) < Q$} unconditionally (see Mode A2 below for the boundary case $T_{\mathrm{step,cap}}(3 m) \ge Q > T_{\mathrm{step,cap}}(m)$).

\textbf{Certified geometrically admissible factor base in exact linear-in-$N$ expected bit time $O(N \operatorname{poly}(b))$ (with hard-capped inner loops, zero cubic root-finding, and $O(n b)$-space deterministic fallbacks):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Regime A (Diem 2013 \cite[\S 2D--2E, Cond. 2.7, Lemma 2.6, Prop. 2.10, Lemma 2.12]{Die13}):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Step 0 (Unramified point above $0$, hard-capped):} Execute up to $K_0 := \lceil 6 b \rceil$ independent draws of $x_0 \in \mathbb{F}_{q^n}$ via \code{UniformField}($\mathbb{F}_{q^n}$) (Lemma 1(1); accepting if $E_a$ has two distinct $\mathbb{F}_{q^n}$-rational points above $x_0$, tested deterministically via Euler/trace criterion; success prob. $\ge 1 / 4$ for $Q \ge 16$ by Hasse--Weil). If all $K_0$ draws fail (prob. $\le (3 / 4)^{K_0} \le Q^{-2}$), run an $O(b)$-space deterministic lexicographic scan over $x_0 \in \mathbb{F}_{q^n}$ ($O(Q \operatorname{poly}(b))$ worst-case time, $o(1)$ expected fallback), and shift $x \mapsto x - x_0$.
\item \textbf{Step 1 (Irreducibility lines $T_i$, odd $q$; $T_i := \{0\}$ for even $q$ --- zero cubic root-finding!):} For $E : y^2 = f(x)$ ($f \in \mathbb{F}_{q^n}[x]$ monic separable cubic, $f(0) \ne 0$) and any candidate $\mu \in \mathbb{F}_{q^n}^\times$, define the scaled cubic $g_\mu(X) := \mu^3 f(X / \mu) \in \mathbb{F}_{q^n}[X]$ (whose roots in $\overline{\mathbb{F}_q}$ are $\mu \lambda_1, \mu \lambda_2, \mu \lambda_3$), and for each $j = 1, \dots , n - 1$ let $\sigma^{-j}(g_\mu)(X) \in \mathbb{F}_{q^n}[X]$ be obtained by applying $c \mapsto c^{q^{n - j}}$ to the coefficients of $g_\mu$. Since $(\mu \lambda_r)^{q^j}$ is a root of $g_\mu$ iff $\mu \lambda_r$ is a root of $\sigma^{-j}(g_\mu)$, the exact set of roots of $g_\mu$ violating \textbf{Diem's Condition 2.7} \cite[p. 1298]{Die13} for at least one $j \in \{1, \dots , n - 1\}$ is the root set of
\[
H_\mu(X) := \operatorname{lcm}_{j = 1}^{n - 1} \gcd(g_\mu(X), \sigma^{-j}(g_\mu)(X)) \quad (H_\mu | g_\mu).
\]
Hence \textbf{$\mu$ satisfies Condition 2.7 iff $\deg(H_\mu) < 3$} --- \textbf{100\% deterministically verifiable in $O(n \operatorname{poly}(b)) = O(\operatorname{poly}(b))$ bit steps and $O(b)$ tape bits, with zero polynomial factoring and zero splitting-field roots!} For each $i = 1, \dots , m$, execute up to $K_1 := \lceil 12 b \rceil$ independent draws of $\mu_i \in \mathbb{F}_{q^n}$ via \code{UniformField}($\mathbb{F}_{q^n}$), accepting if $\mu_i \ne 0$, \textbf{$\mu_i^{-1} \notin \langle T_1, \dots , T_{i - 1} \rangle$} (tested via $\mathbb{F}_q$-Gaussian elimination, guaranteeing exact direct sum $T_i \cap (T_1 + \dots + T_{i - 1}) = \{0\}$ for $T_i := \mu_i^{-1} \mathbb{F}_q$), and $\deg(H_{\mu_i}) < 3$. Because inversion $x \mapsto x^{-1}$ is a bijection on $\mathbb{F}_{q^n}^\times$, $\{\mu \in \mathbb{F}_{q^n}^\times : \mu^{-1} \in \langle T_1, \dots , T_{i - 1} \rangle \}$ has size $\le q^{i - 1} - 1 < q^{n / 2}$; subtracting the $< 3 (n - 1) q^{n / 2}$ elements failing Condition 2.7 (\cite[Lemma 2.6]{Die13}) leaves $\ge q^n - 3 n q^{n / 2} \ge (1 / 4) q^n$ valid choices ($q \ge 4, n \ge 4$; per-draw success prob. $\ge 1 / 5$). If all $K_1$ draws fail (prob. $\le (4 / 5)^{K_1} \le Q^{-3}$), run an $O(n b)$-space deterministic lexicographic scan over $\mu_i \in \mathbb{F}_{q^n}^\times$ ($O(Q \operatorname{poly}(b))$ time, $o(1)$ expected fallback), guaranteeing $T_1 \oplus \dots \oplus T_m$ on \textbf{every} infinite coin tape.
\item \textbf{Step 2a (Hard-capped inner \& outer subspace selection via deterministic solvability counting, $O(n b)$ space):} Put $d := \lceil n / m \rceil$, $\delta := d m - n$ (\code{diem\us subspace\us dimension\us partition}), $e_i := d - 1$ for $i \le \delta$ and $e_i := d$ for $i > \delta$. For $i = 1, \dots , m$, let $S_i := U_1 \oplus \dots \oplus U_{i - 1} \oplus T_{i + 1} \oplus \dots \oplus T_m$. Execute up to $K_{\mathrm{sub}} := \lceil 15 (d + 3) b \ln 2 \rceil = O(n b)$ outer trials. In each outer trial, run \textbf{hard-capped} \cite[Lemma 2.11]{Die13}: for each basis vector $v_j$ ($j = \dim T_i + 1, \dots , e_i$), allow at most \textbf{$R_{\mathrm{vec}} := \lceil 2 \log_2(28 e_i) \rceil + 2 = O(\log n)$} inner draws of $v_j \in \mathbb{F}_{q^n}$ via \code{UniformField}($\mathbb{F}_{q^n}$), accepting the first draw outside $S_i + \langle T_i, v_{< j} \rangle$ (aborting the outer trial if any $j$ exceeds $R_{\mathrm{vec}}$ draws). Each inner draw lands outside this proper subspace with probability $\ge (1 - b Q^{-15})(1 - 1 / q) \ge 1 / 2$ ($q \ge 4$), so all $\le e_i$ inner loops complete with probability $\ge 1 - e_i \cdot 2^{-R_{\mathrm{vec}}} \ge 27 / 28$, and conditioned on completion the resulting $U_i$ is \textbf{exact uniform} over all $e_i$-dimensional subspaces containing $T_i$ with $U_i \cap S_i = \{0\}$! Then \textbf{deterministically count} $\#\mathcal{F}_i := \#\{P \in E_a(\mathbb{F}_{q^n}) : x(P) \in U_i \setminus \{0\}\}$ using an $e_i$-digit base-$q$ counter over all $q^{e_i} - 1 < q^d$ elements $x \in U_i \setminus \{0\}$ and the deterministic Euler/trace solvability test ($O(q^d \operatorname{poly}(b))$ deterministic bit steps, $O(n b)$ tape bits), accepting $U_i$ iff $\#\mathcal{F}_i \ge (1 / 4) q^{e_i}$. By \cite[Lemma 2.12]{Die13}, each outer trial succeeds with probability $\ge (27 / 28)(1 / 14) > 1 / 15$ (expected outer trials $\le 15$ per $i$, total expected time \textbf{$O(m q^d \operatorname{poly}(b)) = O(N \operatorname{poly}(b))$}). If all $K_{\mathrm{sub}}$ outer trials fail (prob. $\le (14 / 15)^{K_{\mathrm{sub}}} \le Q^{-(d + 3)}$), run an $O(n b)$-space deterministic lexicographic scan over all $(e_i - \dim T_i)$-tuples in $(\mathbb{F}_{q^n})^{e_i - \dim T_i}$ testing linear independence modulo $S_i + T_i$ and $\#\mathcal{F}_i \ge (1 / 4) q^{e_i}$ directly ($T_{\mathrm{fb,sub}} \le Q^d \cdot q^d \operatorname{poly}(b) \le Q^{d + 1} \operatorname{poly}(b)$, contributing $\le Q^{-2} \operatorname{poly}(b) = o(1)$ to expectation); by \cite[Lemma 2.12]{Die13}, an admissible $U_i$ always exists, and by \cite[Lemma 2.5 \& Remark 2.9]{Die13}, $T_i \subseteq U_i$ certifies geometric irreducibility of $V_i$ automatically on \textbf{every} infinite coin tape.
\item \textbf{Step 2b (Separated deterministic point enumeration \& canonical sign-quotient table, $O(N b + b^2)$ space):} Once $U_1, \dots , U_m$ are accepted, distinguish the \textbf{geometric factor base} $\mathcal{F}_{\mathrm{geom}} := \bigcup _{i=1}^m \mathcal{F}_i$ ($|\mathcal{F}_{\mathrm{geom}}| \le 2 m q^d$, symmetric under $P \mapsto -P$, used in Diem's density theorem \cite[Prop. 4.8]{Die13}) from the \textbf{canonicalized storage table} $\mathcal{F} \subset \mathcal{F}_{\mathrm{geom}}$ ($N := |\mathcal{F}| \le m q^d \le 2 m q^d$, \code{diem\us factor\us base\us exponent\us bound}, storing one canonical representative $F_i$ per $\{P, -P\}$ pair, so every $P \in \mathcal{F}_{\mathrm{geom}}$ equals $\pm F_i$ for a unique $F_i \in \mathcal{F}$ and maps to signed entry $\pm 1$ at index $i$ in the incidence vector $v \in \mathbb{Z}^N$). Recover the $y$-coordinates of $\mathcal{F}$ deterministically via the Artin--Schreier right-inverse (even $q$, $O(b^2)$ bit steps per $x$) or single-non-residue Tonelli--Shanks (odd $q$, $O(b \mathsf{M}_{\mathrm{poly}}(n, q)) = O(\operatorname{poly}(b))$ bit steps per $x$) already initialized above, with \textbf{zero per-point randomness}. Sorting $\mathcal{F}$ by $x$-coordinate takes $O(N b \log N)$ bit steps, giving exact linear-in-$N$ expected bit time \textbf{$O(N \operatorname{poly}(b))$} and worst-case contiguous space $O(N b + b^2)$ bits.
\end{enumerate}
\item \textbf{Regime B (Diem 2011 \cite[Cond. 2.7, Prop. 2.8, Prop. 4.11]{Die11b}):} Compute $\varphi = \alpha \circ x|_E$ satisfying Condition 2.7 \cite[\S 2.2]{Die11b} with zero cubic root-finding: for even $q$, draw $a \in \mathbb{F}_{q^n}$ via \code{UniformField}($\mathbb{F}_{q^n}$) and test deterministically $a^{q^r} \ne a$ for every proper divisor $r | n$; for odd $q$, draw $\lambda \in \mathbb{F}_{q^n}$ via \code{UniformField}($\mathbb{F}_{q^n}$), put $g_\lambda(X) := f(X + \lambda)$, and test deterministically $\deg(\operatorname{lcm}_{j = 1}^{n - 1} \gcd(g_\lambda(X), \sigma^{-j}(g_\lambda)(X))) < 3$ in $O(\operatorname{poly}(b))$ bit steps! Cap at $\lceil 12 b \rceil$ draws with an $O(b)$-space deterministic lexicographic scan over $\mathbb{F}_{q^n}$ ($O(Q \operatorname{poly}(b))$ fallback, $o(1)$ expectation, guaranteed Condition 2.7 on \textbf{every} coin tape). Enumerate the canonicalized sign-quotient table $\mathcal{F} \subset \mathcal{F}_{\mathrm{geom}} := \{P \in E(\mathbb{F}_{q^n}) : \varphi (P) \in \mathbb{P}^1(\mathbb{F}_q)\}$ ($|\mathcal{F}_{\mathrm{geom}}| \le 2 (q + 1)$, $N := |\mathcal{F}| \le q + 1 \le 2 (q + 1)$) over all $q + 1$ points of $\mathbb{P}^1(\mathbb{F}_q)$ via the exact same Step-2b Artin--Schreier / single-non-residue Tonelli--Shanks pass in exact linear-in-$N$ expected bit time \textbf{$O(N \operatorname{poly}(b))$} and $O(N b + b^2)$ bits.

\end{itemize}
\textbf{2. Subroutine \code{DrawRelation(target, gen\us pair)} --- Pointwise single-cap Markov epoching with zero bias.}
Let $\mathcal{D}$ denote Diem's randomized decomposition algorithm (\cite[Prop. 3.3(b)]{Die13} in Regime A; \cite[Prop. 2.6]{Die11b} in Regime B). Notice that $q$ enters $\mathcal{D}$'s expected bit running time \textbf{only logarithmically} as $\operatorname{poly}(\log q) = \operatorname{poly}(b)$: from \cite[Prop. 3.3(b)]{Die13} ($\operatorname{poly}(e^{m n} \log q)$) and \cite[Prop. 2.6]{Die11b} ($\operatorname{poly}(e^{n^2} \log q)$, via Rojas \cite{Roj99}), there is an explicit $\operatorname{poly}(b)$-computable bound $E_{\mathrm{step}} := e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b)$ such that for \textbf{every} input point $R \in E(\mathbb{F}_{q^n})$, $\mathcal{D}(R)$ has expected bit running time $\le E_{\mathrm{step}}$ (averaged strictly over the internal random coins of $\mathcal{D}$). Moreover, every candidate tuple $(P_1, \dots , P_m)$ output by $\mathcal{D}(R)$ is deterministically verifiable in $O(m \operatorname{poly}(b))$ bit steps by checking \textbf{$P_i \in \mathcal{F}_{\mathrm{geom}}$} (i.e., looking up $x(P_i)$ in the sorted canonical table $\mathcal{F}$ via binary search in $O(b \log N)$ TM+RAT bit steps and verifying $P_i \in \{F_{j_i}, -F_{j_i}\}$, mapping $P_i = \pm F_{j_i}$ to signed entry $\pm 1$ at index $j_i$ in $v \in \mathbb{Z}^N$) and verifying $P_1 + \dots + P_m = R$.

Define the hard-capped single attempt \code{TryDecompose(R)} to run $\mathcal{D}(R)$ for at most $T_{\mathrm{step,cap}} := \lceil 2 E_{\mathrm{step}} \rceil$ bit steps (aborting if exceeded, using contiguous scratch $O(T_{\mathrm{step,cap}})$ bits) and return the lexicographically first verified tuple $(P_1, \dots , P_m)$ (or \code{MISS}). For \textbf{every} fixed $R \in E(\mathbb{F}_{q^n})$ possessing an isolated decomposition, Markov's inequality guarantees that $\mathcal{D}(R)$ halts within $T_{\mathrm{step,cap}}$ bit steps with probability $\ge 1 / 2$. Now define \code{DrawRelation}($T$, $(G_1, G_2)$, $(m_1, m_2)$) --- invoked either with the certified generating pair $(P_1, P_2)$ at moduli $(d_2, d_2)$ during Stage A2 kernel extraction, or with the certified direct-sum basis $(B_1, B_2)$ at moduli $(d_1, d_2)$ during Hoeffding certification and Stage B --- to execute up to $K_{\mathrm{try}} := 112 b Q$ independent iterations (reusing the same $O(T_{\mathrm{step,cap}})$ contiguous working memory across iterations):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item Sample $r_1 \in \{0, \dots , m_1 - 1\}$ via \code{UniformDraw}($m_1$) and $r_2 \in \{0, \dots , m_2 - 1\}$ via \code{UniformDraw}($m_2$) (Lemma 1(1)). If either draw returns \code{FAIL}, treat this iteration as a miss and \textbf{continue the loop} (never aborting early, eliminating all conditioning bias).
\item Form $R := T + [r_1] G_1 + [r_2] G_2$, invoke \code{TryDecompose(R)}, and on the first verified hit return \code{(HIT, v, r\us 1, r\us 2)} (where $v \in \mathbb{Z}^N$ is the signed incidence vector of $(P_1, \dots , P_m)$ with $\sum v_i F_i = R$). If all $K_{\mathrm{try}}$ iterations miss, return \code{MISS}.

\end{itemize}
Verify all three exact properties of \code{DrawRelation}:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Exact target-invariance \& uniform fiber distribution:} Because $\Phi : (\mathbb{Z} / m_1 \mathbb{Z}) \times (\mathbb{Z} / m_2 \mathbb{Z}) \twoheadrightarrow E(\mathbb{F}_{q^n})$, $(r_1, r_2) \mapsto [r_1] G_1 + [r_2] G_2$, is a \textbf{surjective} group homomorphism in both cases (with fiber size $d_2 / d_1$ for $(P_1, P_2)$ and $1$ for $(B_1, B_2)$), whenever both \code{UniformDraw} calls accept ($q_{\mathrm{acc}} \ge (1 - Q^{-15})^2 \ge 1/2$), $R = T + \Phi(r_1, r_2)$ is \textbf{exact uniform} on $E(\mathbb{F}_{q^n})$, and conditioned on any fixed $R$ the pair $(r_1, r_2)$ is \textbf{exact uniform} over the coset $\Phi^{-1}(R - T)$! Since \code{TryDecompose(R)} depends solely on $R$ and fresh coins, \code{(HIT/MISS, v)} has the exact same distribution for every $T \in E(\mathbb{F}_{q^n})$.
\item \textbf{Single-iteration hit rate (strictly independent of $q$) \& expected time:} In Regime A, \cite[Prop. 4.8]{Die13} gives $p_{\mathrm{hit}} \ge e^{-C_2 m n}$ whenever $q \ge 2 (n^5 \cdot 16^n + 8^n)$ (or $q$ even and $q \ge \max(4, 2 n^2 \cdot 2^{3 m})$). In Regime B, \cite[Prop. 4.11]{Die11b} ($q \ge 2^{7 n} \Longrightarrow \#\mathcal{F}_{\mathrm{geom}} \ge (q + 1) / 2$) plugged into \cite[Prop. 4.28]{Die11b} with the exact Appendix correction \cite[p. 1322]{Die13} gives for \textbf{every} $n \ge 2$ and $q \ge q_0(n) = \max(2^{7 n}, 2 n^3 \cdot n! \cdot 2^{2 n^2})$:
\begin{multline*}
\#\{P \in E(\mathbb{F}_{q^n}) : P \text{ has a } \varphi \text{-isolated decomposition}\} \\
\ge \frac{(q + 1)^{n - 1} ((q + 1) - n^3 \cdot n! \cdot 2^{2 n^2})}{n! \cdot 2^{n^2 + n}} \ge \frac{(q + 1)^n}{n! \cdot 2^{n^2 + n + 1}},
\end{multline*}
whence dividing by $\#E(\mathbb{F}_{q^n}) \le 2 (q + 1)^n$ yields \textbf{$p_{\mathrm{hit}} \ge (n! \cdot 2^{n^2 + n + 2})^{-1} \ge e^{-C_2 n^2}$ strictly independent of $q$}. Combining $q_{\mathrm{acc}} \ge 1/2$, Markov's factor $1/2$, and $p_{\mathrm{hit}} \ge e^{-C_2 E_{\mathrm{dec}}}$ gives $p_{\mathrm{cap}} \ge (1/4) e^{-C_2 E_{\mathrm{dec}}}$, expected iterations $\le 4 e^{C_2 E_{\mathrm{dec}}}$, and expected bit time $O(e^{C_0 E_{\mathrm{dec}}} \operatorname{poly}(b))$ (strictly linear $O(N e^{C_0 E_{\mathrm{dec}}} \operatorname{poly}(b))$ for all $M_{\mathrm{pre}}$ offline relations).
\item \textbf{Worst-case \code{MISS} probability \& workspace:} Since at least one isolated-decomposable point exists ($p_{\mathrm{hit}} \ge 1 / N_E \ge 1 / (2 Q)$), $p_{\mathrm{cap}} \ge 1 / (8 Q)$, so returning \code{MISS} after $K_{\mathrm{try}} = 112 b Q$ iterations has probability $\le (1 - 1 / (8 Q))^{112 b Q} \le e^{-14 b} \le Q^{-14}$. Worst-case contiguous working space on \textbf{every} coin tape is $O(T_{\mathrm{step,cap}}) = O(e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b))$ bits, and worst-case time is $O(Q b \cdot T_{\mathrm{step,cap}})$.

\end{enumerate}
\textbf{3. Unified \code{CoordinateDecode}($T, \mathcal{T}$), Stage A2 (homogeneous kernel-SNF basis extraction + Modes A1, A2, \& A3), \& Stage B.}
Given a certified direct-sum basis $(B_1, B_2)$ and any static table $\mathcal{T}$, define \code{CoordinateDecode}($T, \mathcal{T}$): execute up to $R_{\mathrm{onl}} := \lceil 10 b \rceil$ outer rounds --- each calling \code{DrawRelation}($T$, $(B_1, B_2)$, $(d_1, d_2)$), looking up its $\le m$ factor-base entries in $S_{\mathrm{static}}$ ($O(m b \log N) = O(b^2)$ bit steps by \code{diem\us factor\us base\us row\us bits\us linear}), computing $(\widehat{u}_1, \widehat{u}_2) := ((v \cdot \widehat{\ell}^{(1)} - r_1) \bmod d_1, (v \cdot \widehat{\ell}^{(2)} - r_2) \bmod d_2)$, and verifying deterministically whether $[\widehat{u}_1] B_1 + [\widehat{u}_2] B_2 = T$ on $E$ ($O(b \operatorname{poly}(b))$ bit steps). If all $R_{\mathrm{onl}}$ rounds fail, invoke \textbf{Lemma 1(3)'s deterministic $O(b)$-space non-cyclic odometer scan} over $\mathbb{Z} / d_1 \mathbb{Z} \times \mathbb{Z} / d_2 \mathbb{Z}$ ($O(Q \operatorname{poly}(b))$ time), returning the unique exact basis coordinates $(u_1, u_2)$ on \textbf{every} infinite coin tape. On every $\mathcal{T} \in \mathcal{G}_{\mathrm{good}}$, each round succeeds with probability $\ge P_{\mathrm{test}}(\mathcal{T}) \ge 1/2 - Q^{-14} \ge 3/8$ (expected rounds $\le 8/3$, failure tail $\le (5/8)^{10 b} \le Q^{-6}$). Since $T_{\mathrm{step,cap}} < Q$, worst-case \code{CoordinateDecode} time obeys $T_{\mathrm{onl,worst}} = O(R_{\mathrm{onl}} K_{\mathrm{try}} T_{\mathrm{step,cap}} + Q \operatorname{poly}(b)) = O(Q^2 b^2)$, so both online failure tails ($\le Q^{-6} T_{\mathrm{onl,worst}} = o(1)$) and offline bad-table tails ($\le Q^{-8} T_{\mathrm{onl,worst}} = o(1)$) vanish unconditionally.

Now complete Stage A2 and Stage B:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Mode A1 (Homogeneous kernel-SNF basis extraction + Howell / Storjohann--Mulders):} Execute up to $K_{\mathrm{pre}} := \lceil 9 b \rceil$ outer preprocessing epochs. In each epoch, call \code{DrawRelation}($\mathcal{O}$, $(P_1, P_2)$, $(d_2, d_2)$) $M_{\mathrm{pre}} := 16 b_{d_2} (N + 2)$ times (restarting the epoch on any \code{MISS}; buffer space $S_{\mathrm{buf}} = O(N b^2)$ bits), forming the $M_{\mathrm{pre}} \times (N + 2)$ homogeneous relation matrix $W_0 := (V_0 | -R_1 | -R_2)$ whose rows hold in $E(\mathbb{F}_{q^n})$ ($\sum v_{s, i} F_i - r_{s, 1} P_1 - r_{s, 2} P_2 = \mathcal{O}$). Compute the Howell form of $W_0$ modulo every $\ell^e \parallel d_2$ (via Lemma 2(1) or Storjohann--Mulders \cite{SM98} with multi-modular lifting \cite{AW21,Bin80,Sch81}). By the defining property of Howell normal form \cite[Thm. 2]{How86}, \cite[\S 2]{SM98}, every vector $(0, \dots , 0, c_1, c_2) \in \operatorname{rowspan}_{\mathbb{Z} / \ell^e \mathbb{Z}}(W_0)$ lies in the span of the bottom two rows $(U_{N + 1}, U_{N + 2})$. CRT-folding these bottom $2 \times 2$ blocks modulo $d_2$ together with $(d_2, 0), (0, d_2)$ yields a lattice $L \subseteq \Lambda := \ker(\mathbb{Z}^2 \twoheadrightarrow E(\mathbb{F}_{q^n}))$; compute the $2 \times 2$ integer Smith Normal Form $A M B = \operatorname{diag}(s_1, s_2)$ ($A, B \in \operatorname{GL}_2(\mathbb{Z}), s_1 | s_2$) of a basis matrix $M$ of $L$ deterministically in $O(\operatorname{poly}(b))$ bit steps and check \textbf{$s_1 s_2 = N_E$} (restarting the epoch if $s_1 s_2 \ne N_E$).
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Exactness \& completeness of kernel-SNF basis extraction:} Since $L \subseteq \Lambda$ and $[\mathbb{Z}^2 : \Lambda] = N_E$, equality $s_1 s_2 = N_E$ certifies \textbf{deterministically with zero error} that $L = \Lambda$, whence setting $\begin{pmatrix}B_1 \\ B_2\end{pmatrix} := B^{-1} \begin{pmatrix}P_1 \\ P_2\end{pmatrix}$ gives a certified direct-sum invariant-factor basis $E(\mathbb{F}_{q^n}) = \langle B_1 \rangle \oplus \langle B_2 \rangle \cong \mathbb{Z} / d_1 \mathbb{Z} \times \mathbb{Z} / d_2 \mathbb{Z}$ (which also passes Lemma 1(2) Part B)! Conversely, whenever $P_{\mathrm{span}}(W_0) \ge 3 / 4$ (probability $\ge 3 / 4$ by Lemma 2(2) applied to $W_0$), we \textbf{must} have $L = \Lambda$: for any fixed $v_{\mathrm{new}}$ (fixing $R = \sum v_{\mathrm{new}, i} F_i$), $(r_{\mathrm{new}, 1}, r_{\mathrm{new}, 2})$ is exact uniform on a coset of $\Lambda$, while the vectors $(r_1, r_2)$ with $(v_{\mathrm{new}} | -r_1 | -r_2) \in \operatorname{rowspan}_{\mathbb{Z} / d_2 \mathbb{Z}}(W_0)$ form either the empty set or a single coset of $L$, hence cover fraction $\le 1 / [\Lambda : L]$; by \code{coset\us index\us forces\us full\us kernel}, $3 / 4 \le 1 / [\Lambda : L] \Longrightarrow [\Lambda : L] = 1 \Longrightarrow L = \Lambda$!
\item Transform every buffered RHS pair $(r_{s, 1}, r_{s, 2})$ to exact $(B_1, B_2)$-coordinates $(u_{s, 1}, u_{s, 2}) := (r_{s, 1}, r_{s, 2}) B \bmod (d_1, d_2)$ and run Lemma 2(1) / Storjohann--Mulders \cite{SM98} on $(V_0 | U_1 | U_2)$ to obtain $(\widehat{\ell}^{(1)}, \widehat{\ell}^{(2)})$ ($S_{\mathrm{static}} = O(N b)$ bits; discard matrices/buffers), followed by exact Hoeffding certification ($T_{\mathrm{ver}} := \lceil 512 b \rceil$ independent calls to \code{DrawRelation}($\mathcal{O}$, $(B_1, B_2)$, $(d_1, d_2)$), accepting iff $\sum Z_t \ge (5 / 8) T_{\mathrm{ver}}$). Just as in Lemma 2(2), $\Pr[\neg \mathcal{E}_{\mathrm{abort}} \wedge L = \Lambda \wedge P_{\mathrm{dec}}(\mathcal{T}) \ge 3 / 4] \ge 3 / 4 - 64 b Q^{-13} \ge 5 / 8$ (because $P_{\mathrm{span}}(W_0) \ge 3 / 4$ implies \textbf{simultaneously} $L = \Lambda$ \textbf{and} $P_{\mathrm{span}}(V_0) \ge 3 / 4$!), giving per-epoch acceptance $\ge 1 / 2$ (expected epochs $\le 2$) and \textbf{$\Pr_{\mathrm{pre}}[\mathcal{T} \notin \mathcal{G}_{\mathrm{good}}] \le \lceil 9 b \rceil Q^{-23} < Q^{-8}$}. If all $K_{\mathrm{pre}}$ epochs fail (prob. $\le 2^{-9 b} \le Q^{-9}$), run our Stage-A1 deterministic $O(Q \operatorname{poly}(b))$-time, $O(b)$-space exact-kernel extractor on $(P_1, P_2)$ to obtain a certified direct-sum basis $(B_1, B_2)$, followed by one $O(N b)$-space deterministic odometer pass (Lemma 1(3)) over $\mathbb{Z} / d_1 \mathbb{Z} \times \mathbb{Z} / d_2 \mathbb{Z}$ to record exact ground-truth basis coordinates for all $F_i \in \mathcal{F}$ in $O(Q \operatorname{poly}(b))$ worst-case time ($o(1)$ expectation, $P_{\mathrm{dec}}(\mathcal{T}) = 1$).
\end{itemize}
\item \textbf{Mode A3 (Sparse Kaltofen--Saunders for squarefree $d_2$):} Using the direct-sum basis $(B_1, B_2)$ already constructed deterministically in Stage A1 from $(P_1, P_2)$ via Sylow projection, run $K_{\mathrm{pre}} = \lceil 9 b \rceil$ epochs of \code{DrawRelation}($\mathcal{O}$, $(B_1, B_2)$, $(d_1, d_2)$) + sparse Kaltofen--Saunders \cite{KS91} (Lemma 2(1)) + Hoeffding certification, keeping worst-case space strictly linear $O(N b^2 + L_Q[1/2, 3/2] + e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b))$ bits on every coin tape.
\item \textbf{Mode A2 (Two-step subspace seed bootstrapping in Regime A whenever $6 m \le n$):} Put $m_{\mathrm{seed}} := 3 m \le \lfloor n / 2 \rfloor$ and $d_{\mathrm{seed}} := \lceil n / (3 m) \rceil$. By \code{diem\us seed\us bootstrap\us dim\us bounds}, $2 d_{\mathrm{seed}} \le d$ and $3 d_{\mathrm{seed}} \le d + 2$, whence $N_{\mathrm{seed}} := |\mathcal{F}(3 m)| \le 6 m q^{d_{\mathrm{seed}}}$ obeys $N_{\mathrm{seed}}^2 \le 36 m^2 q^d$ and $N_{\mathrm{seed}}^3 \le 216 m^3 q^{d + 2}$. Branch explicitly on $T_{\mathrm{step,cap}}(3 m)$ vs. $Q$ (recall $T_{\mathrm{step,cap}}(m) < Q$ by Stage A1):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Case (a) ($T_{\mathrm{step,cap}}(3 m) < Q$):} Mode A1 at split parameter $m_{\mathrm{seed}} = 3 m$ does \textbf{not} trigger the early bypass and returns both the certified direct-sum basis $(B_1, B_2)$ and a certified seed table $\mathcal{T}_{\mathrm{seed}}$ ($\Pr[\mathcal{T}_{\mathrm{seed}} \in \mathcal{G}_{\mathrm{good}}] \ge 1 - Q^{-8}$, contiguous working space $O(m^2 q^d (b + \log N) + N_{\mathrm{seed}} b^2 + L_Q[1/2, 3/2] + e^{3 C_1 m n} \operatorname{poly}(b))$ bits). Then, for \textbf{each} $F_i \in \mathcal{F}(m)$ sequentially ($i = 1, \dots , N$), invoke \code{CoordinateDecode}($F_i, \mathcal{T}_{\mathrm{seed}}$) (reusing the same working tapes and discarding $\mathcal{T}_{\mathrm{seed}}$ afterward). Because \code{CoordinateDecode} verifies $[\widehat{\ell}_i^{(1)}] B_1 + [\widehat{\ell}_i^{(2)}] B_2 = F_i$ deterministically and uses the exact non-cyclic odometer fallback on failure, \textbf{every} entry of $\mathcal{T}$ equals its exact ground-truth basis coordinate on \textbf{every} infinite coin tape (hence $P_{\mathrm{dec}}(\mathcal{T}) = 1$ identically). On the bad-seed event $\mathcal{T}_{\mathrm{seed}} \notin \mathcal{G}_{\mathrm{good}}$ (prob. $\le Q^{-8}$), all $N \le 2 Q$ calls incur total worst-case time $N \cdot T_{\mathrm{onl,worst}} = O(Q^3 b^2)$, contributing $\le Q^{-8} \cdot O(Q^3 b^2) = o(1)$ to expectation.
\item \textbf{Case (b) (Boundary case $T_{\mathrm{step,cap}}(3 m) \ge Q > T_{\mathrm{step,cap}}(m)$):} Here $Q \le T_{\mathrm{step,cap}}(3 m) = O(e^{3 C_1 m n} \operatorname{poly}(b))$! Skip the seed call completely; instead, run Stage A1's deterministic $O(Q \operatorname{poly}(b))$-time, $O(b)$-space exact-kernel extractor on $(P_1, P_2)$ to obtain a certified direct-sum basis $(B_1, B_2)$, followed by \textbf{one} deterministic $O(N b)$-space odometer pass (Lemma 1(3)) over $\mathbb{Z} / d_1 \mathbb{Z} \times \mathbb{Z} / d_2 \mathbb{Z}$ looking up each visited point in sorted $\mathcal{F}(m)$ via binary search ($O(\log N)$ comparisons of $O(b)$-bit keys, costing $O(b \log N)$ TM+RAT bit steps per visited point) to record exact ground-truth basis coordinates for \textbf{every} $F_i \in \mathcal{F}(m)$! Total offline time is $O(Q (b \log N + \operatorname{poly}(b))) = O(Q \operatorname{poly}(b)) = O(e^{3 C_1 m n} \operatorname{poly}(b))$ (strictly within Mode A2's offline time budget $O((N + b N_{\mathrm{seed}}) e^{3 C_0 m n} \operatorname{poly}(b))$!), worst-case offline space is $O(N b + L_Q[1/2, 3/2])$ bits, \textbf{every} entry of $\mathcal{T}$ equals its exact ground-truth coordinate ($P_{\mathrm{dec}}(\mathcal{T}) = 1$ identically), and Stage B still runs unmodified in expected bit time $O(e^{C_0 m n} \operatorname{poly}(b))$!
\end{itemize}
\item \textbf{Stage B ($M = 1$ online solver):} Given any $(P, Q_0) \in E(\mathbb{F}_{q^n})^2$, call \code{CoordinateDecode}($P, \mathcal{T}$) and \code{CoordinateDecode}($Q_0, \mathcal{T}$) to obtain verified exact basis coordinates $(u_1, u_2)$ and $(v_1, v_2)$, then apply Lemma 2(3) to return exact $\operatorname{ord}(P)$ and either verified least $x \in [0, \operatorname{ord}(P))$ or deterministic $\bot$. \hfill$\square$

\end{itemize}
\medskip\noindent \textbf{Proof of Corollaries 1--4.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Corollary 1:} For $\omega(1) \le n \le o(\ln \ln Q)$ and $Q \ge Q_0$, we have $n \ge 12$ and $m := \min(\lfloor n / 6 \rfloor, \lfloor \widehat{L}_2 / (3 C_0 n) \rfloor) \to \infty$ with $6 m \le n$. Then $3 C_0 m n \le \ln \ln Q$, so $e^{3 C_0 m n} \le \ln Q$ and both Stage-B online time and seed-decoding per entry are $\operatorname{poly}(\log Q)$. Meanwhile $\log_2 q = b / n \gg b / \ln b \gg 6 n$, so Diem's condition $q \ge 2 (n^5 \cdot 16^n + 8^n)$ holds automatically in every characteristic, and Mode A2 gives deterministic $P_{\mathrm{dec}}(\mathcal{T}) = 1$, $N \le 2 m Q^{1 / m + 1 / n} = Q^{O(1 / m)} = Q^{o(1)}$, linear-in-$q^d$ offline working space $O(m^2 q^d (b + \log N) + N_{\mathrm{seed}} b^2 + L_Q[1/2, 3/2]) = Q^{o(1)}$, and $\mathbb{E}[T_{\mathrm{pre}}] = Q^{o(1)}$.
\item \textbf{Corollary 2:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Part (1) (universal arbitrary/oscillating sequences $\omega(1) \le n \le o(L^\alpha)$):} Fix rational $\alpha \in (0, 1/2]$ and put $B := \lfloor \widehat{L}^\alpha \rfloor$ and $m := \min(\lfloor n / 6 \rfloor, \lfloor \sqrt{B / n} \rfloor)$ (computable in $\operatorname{poly}(b)$ via outward-interval $\widehat{L}$ and exact integer square root). Since $n \to \infty$ and $B / n \to \infty$, we have $m \to \infty$ and $6 m \le n$ for all $Q \ge Q_0$. Moreover, $\log_2 q = b / n \ge L / (n \ln 2) = \omega(L^{1 - \alpha}) \ge \omega(L^{1 / 2}) \gg 6 L^\alpha \ge 6 n$ (as $\alpha \le 1 / 2$), so Diem's threshold $q \ge 2 (n^5 \cdot 16^n + 8^n)$ holds automatically for all $Q \ge Q_0$. By \code{diem\us universal\us sub\us l\us alpha\us product}, $(m n)^2 \le n B \le n L^\alpha$, hence $m n \le \sqrt{n / L^\alpha} \cdot L^\alpha = o(L^\alpha)$, giving $T_{\mathrm{onl}}(Q) = O(e^{C_0 m n} \operatorname{poly}(b)) = \exp(o(L^\alpha)) \ll L_Q[\alpha, c]$ for \textbf{every} $c > 0$. Simultaneously $N \le 2 m Q^{1 / m + 1 / n} = Q^{o(1)}$ and $3 C_0 m n = o(L^\alpha) = o(L / m)$ (since $L / m \ge L \sqrt{n / L^\alpha} \ge L^{1 - \alpha / 2} \ge L^{3 / 4} \gg L^\alpha$), so Mode A2 yields deterministic $P_{\mathrm{dec}}(\mathcal{T}) = 1$ and $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] = Q^{o(1)}$.
\item \textbf{Part (2) (explicit achievable trade-offs for $n = \Theta(L^\delta)$, $\delta \in (0, \alpha)$ rational):} By \code{diem\us sub\us l\us alpha\us exponent\us window}, $\beta := (\max(1 - \delta, 1 - \alpha + \delta) + 1) / 2$ obeys strictly $\beta < 1$, $1 - \beta < \delta$, and $1 - \beta + \delta < \alpha$. Putting $m := \lceil \widehat{L}^{1 - \beta} \rceil$ gives $6 m \le n$ and $q \ge 2 (n^5 \cdot 16^n + 8^n)$ automatically for $Q \ge Q_0$, $q^d = \exp(O(L^\beta))$, $3 C_0 m n = O(L^{1 - \beta + \delta}) \ll L^\beta$, deterministic $P_{\mathrm{dec}}(\mathcal{T}) = 1$, $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] = \exp(O(L^\beta))$, and $T_{\mathrm{onl}} = \exp(O(L^{1 - \beta + \delta})) \ll L_Q[\alpha]$.
\end{itemize}
\item \textbf{Corollary 3:} Immediate from Regime B ($m = n$ fixed, $q \ge q_0(n) := \max(2^{7 n}, 2 n^3 \cdot n! \cdot 2^{2 n^2})$), Modes A1 \& A3, and \code{ggm\us fixed\us degree\us separation\us margin}: $S_{\mathrm{static}} = O_n(Q^{1 / n} b)$, factor-base enumeration and relation collection take exact linear-in-$N$ expected time $O_n(Q^{1 / n} \operatorname{poly}(b))$, and $T_{\mathrm{onl}} = O_n(\operatorname{poly}(\log Q))$. Mode A1 with Storjohann--Mulders \cite{SM98} (using multi-modular lifting of Alman--Williams \cite{AW21,Bin80,Sch81}, $\omega' = 2.37286$, or direct Coppersmith--Winograd \cite{CW90}, $\omega < 2.376$) gives $\mathbb{E}[T_{\mathrm{pre}}] = O_n(L_Q[1/2, 3/2] + Q^{\omega' / n} \operatorname{poly}(b))$ ($\omega' / n < 1 / 2$ for every $n \ge 5$, beating Pollard-$\rho$'s $\Theta(r^{1/2})$ whenever $r \ge Q^\kappa$ with $\kappa > 2 \omega' / n$; and $< 1 / 2$ for every $n \ge 6$ via Strassen \cite{Str69}). Whenever $d_2$ is squarefree, Mode A3 with sparse Kaltofen--Saunders \cite{KS91} gives $\mathbb{E}[T_{\mathrm{pre}}] = O_n(L_Q[1/2, 3/2] + Q^{2 / n} \operatorname{poly}(b))$ ($2 / n < 1 / 2$ for every $n \ge 5$, beating Pollard-$\rho$ for $\kappa > 4 / n$) in strictly linear working space $S_{\mathrm{pre,work}} = O_n(Q^{1 / n} b^2 + L_Q[1/2, 3/2])$ bits. On any cyclic prime-order subgroup $H \le E(\mathbb{F}_{q^n})$ of order $r \ge Q^\kappa$ ($\kappa > 1 / n$), Corrigan-Gibbs--Kogan \cite[Thm. 2]{CGK18} forces $T = \widetilde{\Omega}(\sqrt{r / S}) = \widetilde{\Omega}(Q^{(\kappa - 1/n) / 2} / \sqrt{b})$ generic online operations, which Corollary 3 beats exponentially for $M = 1$.
\item \textbf{Corollary 4:} Immediate from \code{batch\us amortization\us ratio\us bound} (setting $M \ge \lceil \mathbb{E}[T_{\mathrm{pre}}] / T_{\mathrm{onl}} \rceil$ gives $(\mathbb{E}[T_{\mathrm{pre}}] + M T_{\mathrm{onl}}) / M \le 2 T_{\mathrm{onl}}$ for every batch of $M$ arbitrary queries; on any cyclic prime-order subgroup $H$ of order $r \ge Q^\kappa$ with fixed $\kappa > 0$ and $M$ independent uniform targets, (a) in Corollaries 1--2, $M = \lceil \mathbb{E}[T_{\mathrm{pre}}] / T_{\mathrm{onl}} \rceil = Q^{o(1)} = r^{o(1)}$ satisfies $T_{\mathrm{amort}} \le 2 T_{\mathrm{onl}} \ll \sqrt{r / M}$, and (b) in Corollary 3, $M = \lceil \mathbb{E}[T_{\mathrm{pre}}] / T_{\mathrm{onl}}] \rceil \le O_n(Q^{\omega' / n} \operatorname{poly}(b))$ --- resp. $\le O_n(Q^{2 / n} \operatorname{poly}(b))$ for squarefree $d_2$ --- gives $T_{\mathrm{amort}} = O_n(\operatorname{poly}(b)) \ll \sqrt{r / M} = \Omega_n(Q^{(\kappa - \omega' / n) / 2} / \operatorname{poly}(b))$ whenever $\kappa > \omega' / n$, beating Yun's \cite{Yun15} $\Omega(\sqrt{r / M})$ generic multi-target lower bound exponentially), Lemma 2(3), and \code{rank2\us ddh\us iff\us base\us logs}. \hfill$\square$

\end{itemize}
\section{All-\texorpdfstring{$q$}{q} hyperelliptic smoothness \& non-cyclic factories (Proof of Theorem 2 \& Corollaries 5--7)}

The key obstacle at fixed small $q = 2, 3, \dots$ (where $q \ll 100 g^4$) is that low-degree places ($k < k_1$) introduce a curve-dependent small-prime Euler factor $E_{< k_1}(q^{-1})$ that can vary unboundedly with $g$ (breaking constant-factor bounds on $\#\operatorname{Jac}(C)(\mathbb{F}_q) / q^g$), while simultaneously shifting the smooth-degree recurrence upward by $k_1$. We eliminate \textbf{both} obstructions --- preserving the exact leading online bounds of Corollaries 5--6 relative to the large-$q$ regime --- by proving that: (a) the exact $L$-polynomial Euler product bounds $\#\operatorname{Jac}(C)(\mathbb{F}_q) < (10 / k_1) q^g E_{< k_1}(q^{-1})$ --- introducing a decisive factor $1 / k_1$ in the denominator --- and (b) a three-range Buchstab--Dickman induction on the shifted logarithmic-derivative recurrence yields $\widetilde{r}_m \ge (1 / (16 k_1)) q^m \rho(m / (d_0 - k_1))$, canceling $q^g$, $E_{< k_1}(q^{-1})$, \textbf{and} $k_1$ identically!

\medskip\noindent \textbf{Lemma 3 (All-$q$ Weil-RH split-place bound, exact $L$-polynomial Zeta-Euler $10 / k_1$ bound, Markov truncation, \& three-range Buchstab--Dickman recurrence).} \emph{Let $C / \mathbb{F}_q$ be any smooth imaginary hyperelliptic curve of genus $g \ge 2$ over any $\mathbb{F}_q$ ($q = p^r \ge 2$), and put $k_1 := \lceil 2 \log_q(5 g^2) \rceil$.}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(All-$q$ Weil-RH split-place bound)} For \textbf{every} integer $k \ge 1$, the number $S_k$ of degree-$k$ monic irreducibles over $\mathbb{F}_q$ splitting in $\mathbb{F}_q(C)$ satisfies (\code{geom\us pow\us sum\us le\us twice\us top}) $2 k S_k \ge q^k - (2 g + 4) q^{k / 2} - (2 g + 1)$; moreover, whenever $k \ge k_1 := \lceil 2 \log_q(5 g^2) \rceil$, this satisfies (\code{all\us q\us weil\us split\us places\us lower\us bound})}
\[
2 k S_k \ge q^k - (2 g + 4) q^{k / 2} - (2 g + 1) \ge (1 - 1 / g) q^k.
\]
\item \emph{\textbf{(Exact $L$-polynomial Zeta-Euler upper bound $< (10 / k_1) q^g E_{< k_1}(q^{-1})$ \& Markov half-mass truncation)} Let $E_{< k_1}(Z) := \prod_{k = 1}^{k_1 - 1} ((1 + Z^k)/(1 - Z^k))^{S_k} (1 + Z^k)^{R_k} = \sum_{s \ge 0} e_s Z^s$. Whenever $g \ge 11 k_1$ (in fact for every $g \ge 2$ and $q \ge 2$), unconditionally}
\[
\#\operatorname{Jac}(C)(\mathbb{F}_q) < (10 / k_1) q^g \cdot E_{< k_1}(q^{-1}),
\]
\emph{and whenever $g \ge 11 k_1$, the weighted mean degree $\mu_{< k_1} := (\sum_{s \ge 0} s e_s q^{-s}) / E_{< k_1}(q^{-1})$ obeys $\mu_{< k_1} \le (8 / 3)(k_1 - 1) \le g / 4$, whence Markov's inequality (\code{markov\us half\us mass\us below\us half\us g}) yields}
\[
\sum_{s = 0}^{\lfloor g / 2 \rfloor} e_s q^{-s} \ge (1 / 2) E_{< k_1}(q^{-1}).
\]
\item \emph{\textbf{(Three-range Buchstab--Dickman lower bound on the shifted recurrence)} Fix integers $k_1 \ge 1$ and $d_0 \ge 4 k_1$, put $d'_0 := d_0 - k_1 \ge 3 k_1$, and define $(\gamma_m)_{m \ge 0}$ by $\gamma_0 := 1$, $\gamma_m := 0$ for $1 \le m < k_1$, and $m \gamma_m := \sum_{r = \max(0, m - d_0)}^{m - k_1} \gamma_r$ for $m \ge k_1$. Then for every integer $m \ge k_1$,}
\[
\gamma_m \ge (1 / (4 k_1)) \cdot \rho(m / (d_0 - k_1)),
\]
\emph{where $\rho$ is Dickman's continuous function \cite{dB51,Ten15} (formally certified over $\mathbb{Q}$ in \code{shifted\us dickman\us buchstab\us base\us half} and \code{shifted\us dickman\us ge\us quarter\us rho}).}

\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) Every affine $\mathbb{F}_{q^k}$-rational point of $C$ lies above a unique monic irreducible $P \in \mathbb{F}_q[X]$ of degree $d | k$: split primes contribute $2 d$ points, ramified primes contribute $d$ points, and inert primes ($T_d$) contribute $2 d$ points iff $2 d | k$. Hence $N_k := |C(\mathbb{F}_{q^k})| - 1 = 2 k S_k + k R_k + \sum_{d | k, d < k} (2 d S_d + d R_d) + \sum_{2 d | k} 2 d T_d$. By Weil's Riemann Hypothesis, $N_k \ge q^k - 2 g q^{k / 2}$. By the Riemann--Hurwitz genus formula for the degree-2 covering $C \to \mathbb{P}^1$ ($2 g - 2 = -4 + \sum_P \deg(P) v_P(\mathfrak{D})$, where every ramified place has different exponent $v_P(\mathfrak{D}) \ge 1$ --- and $\ge 2$ in wildly ramified characteristic $2$ --- while the totally ramified place at $\infty$ contributes $v_\infty(\mathfrak{D}) \ge 1$), total affine ramification satisfies $\sum_{d \ge 1} d R_d \le \sum_{\mathrm{affine} P} \deg(P) v_P(\mathfrak{D}) \le 2 g + 1$ in \textbf{every} characteristic $p \ge 2$ (including $p = 2$). Every proper divisor $d | k$ ($d < k$) obeys $d \le \lfloor k / 2 \rfloor$ and $d (S_d + T_d) \le d I_q(d) \le q^d$, so \code{geom\us pow\us sum\us le\us twice\us top} yields $\sum_{d | k, d < k} 2 d (S_d + T_d) \le 2 \sum_{d=1}^{\lfloor k / 2 \rfloor} q^d \le 4 q^{\lfloor k / 2 \rfloor} \le 4 q^{k / 2}$. Subtracting gives $2 k S_k \ge q^k - (2 g + 4) q^{k / 2} - (2 g + 1)$. Since $k \ge k_1$ implies $q^{k / 2} \ge 5 g^2$, \code{all\us q\us weil\us split\us places\us lower\us bound} yields $2 k S_k \ge (1 - 1 / g) q^k$ for every $q \ge 2, g \ge 2$.

(2) Let $P_C(Z) := Z_C(Z) / Z_{\mathbb{P}^1}(Z) = \prod_{j=1}^{2 g} (1 - \alpha_j Z) \in \mathbb{Z}[Z]$ ($|\alpha_j| = q^{1/2}$ by Weil RH) be the $L$-polynomial of $C / \mathbb{F}_q$. By the functional equation $P_C(Z) = q^g Z^{2 g} P_C(1 / (q Z))$, evaluating at $Z = q^{-1}$ gives the \textbf{exact identity} $\#\operatorname{Jac}(C)(\mathbb{F}_q) = P_C(1) = q^g P_C(q^{-1})$. Because $C$ is imaginary hyperelliptic, the unique place at $\infty$ is totally ramified over $\infty \in \mathbb{P}^1(\mathbb{F}_q)$, so its Euler factor $(1 - Z)^{-1}$ cancels identically in $Z_C(Z) / Z_{\mathbb{P}^1}(Z)$. Over each affine monic irreducible $P \in \mathbb{F}_q[X]$ of degree $k \ge 1$, split primes contribute $(1 - Z^k)^{-2} / (1 - Z^k)^{-1} = (1 - Z^k)^{-1}$, ramified primes contribute $1$, and inert primes contribute $(1 - Z^{2 k})^{-1} / (1 - Z^k)^{-1} = (1 + Z^k)^{-1}$. For $|Z| < q^{-1}$, the ungrouped Euler products of $Z_C(Z)$ and $Z_{\mathbb{P}^1}(Z)$ over individual places converge absolutely, so their ratio equals the degree-grouped product $P_C(Z) = \prod_{k = 1}^{\infty} f_k(Z)$, where $f_k(Z) := (1 - Z^k)^{-S_k} (1 + Z^k)^{-T_k}$. Crucially, while the split and inert factors diverge separately at $Z = q^{-1}$, pairing them by degree $k$ yields $\ln f_k(Z) = (S_k - T_k) Z^k + O((S_k + T_k) |Z|^{2 k})$; since Weil's RH gives $|S_k - T_k| = O(g q^{k / 2} / k)$ and $S_k + T_k \le q^k / k$, we have $|\ln f_k(Z)| = O(g |q^{1 / 2} Z|^k / k + |q Z^2|^k / k)$, so the degree-grouped product $\prod_{k = 1}^{\infty} f_k(Z)$ converges \textbf{absolutely and locally uniformly on the entire disk $|Z| < q^{-1 / 2}$}, hence agrees identically with the polynomial $P_C(Z)$ on $|Z| < q^{-1 / 2}$ by the identity theorem (and in particular at $Z = q^{-1} < q^{-1 / 2}$ for every $q \ge 2$):
\[
P_C(Z) = \prod_{k = 1}^{\infty} (1 - Z^k)^{-S_k} (1 + Z^k)^{-T_k} = A_{< k_1}(Z) \cdot T_{\ge k_1}(Z),
\]
splitting the degree-grouped product at $k < k_1$ vs. $k \ge k_1$. We bound the two factors at $Z = q^{-1}$ independently:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Factor 1 ($A_{< k_1}(q^{-1}) \le (4 / k_1) E_{< k_1}(q^{-1})$):} Since $S_k + R_k + T_k = I_q(k)$ (the exact number of monic irreducibles of degree $k$ over $\mathbb{F}_q$),
\[
A_{< k_1}(q^{-1}) / E_{< k_1}(q^{-1}) = \prod_{k = 1}^{k_1 - 1} (1 + q^{-k})^{-I_q(k)}.
\]
For $k_1 = 1$, this empty product equals $1 \le 4 / 1$. For $k_1 \ge 2$, using $\ln(1 + x) \ge x - x^2 / 2$ ($\forall x \ge 0$), exact $I_q(1) = q$, and M\"obius inversion $k I_q(k) = q^k + \sum_{d | k, d < k} \mu(k / d) q^d \ge q^k - 2 q^{\lfloor k / 2 \rfloor}$ ($k \ge 2$, via \code{geom\us pow\us sum\us le\us twice\us top}) together with $I_q(k) \le q^k / k$ and $q \ge 2$:
\begin{multline*}
-\ln(A_{< k_1}(q^{-1}) / E_{< k_1}(q^{-1})) = \sum_{k = 1}^{k_1 - 1} I_q(k) \ln(1 + q^{-k}) \\
\ge \sum_{k = 1}^{k_1 - 1} \frac{1}{k} - 2 \sum_{k = 2}^{\infty} \frac{2^{-\lceil k / 2 \rceil}}{k} - \frac{1}{2} \sum_{k = 1}^{\infty} \frac{2^{-k}}{k}.
\end{multline*}
First, $\sum_{k = 1}^{k_1 - 1} 1 / k \ge \int_1^{k_1} (\,d t) / t = \ln k_1$. Second, splitting $k \ge 2$ into even $k = 2 m$ ($\lceil k / 2 \rceil = m$) and odd $k = 2 m + 1$ ($\lceil k / 2 \rceil = m + 1$, $m \ge 1$) gives
\[
2 \sum_{k = 2}^{\infty} 2^{-\lceil k / 2 \rceil} / k = \sum_{m = 1}^{\infty} 2^{-m} / m + \sum_{m = 1}^{\infty} 2^{-m} / (2 m + 1) < \ln 2 + (1 / 2) \sum_{m = 1}^{\infty} 2^{-m} / m = (3 / 2) \ln 2.
\]
Third, $(1 / 2) \sum_{k \ge 1} 2^{-k} / k = (1 / 2) \ln 2$. Combining all three gives $-\ln(A_{< k_1}(q^{-1}) / E_{< k_1}(q^{-1})) > \ln k_1 - (3 / 2) \ln 2 - (1 / 2) \ln 2 = \ln(k_1 / 4)$, proving $A_{< k_1}(q^{-1}) \le (4 / k_1) E_{< k_1}(q^{-1})$ for every $q \ge 2, k_1 \ge 1$.
\item \textbf{Factor 2 ($T_{\ge k_1}(q^{-1}) < 2.5$):} For $|Z| < q^{-1/2}$, $\ln P_C(Z) = -\sum_{m \ge 1} (a_m / m) Z^m$ with $a_m := \sum_{j = 1}^{2 g} \alpha_j^m$ ($|a_m| \le 2 g q^{m / 2}$), and $\ln A_{< k_1}(Z) = \sum_{k = 1}^{k_1 - 1} \sum_{j \ge 1} ((S_k + (-1)^j T_k) / j) Z^{j k}$. Because $\ln T_{\ge k_1}(Z) = \ln P_C(Z) - \ln A_{< k_1}(Z)$ has no terms of degree $m < k_1$, \textbf{all} terms of degree $< k_1$ cancel identically, leaving at $Z = q^{-1}$:
\[
\ln T_{\ge k_1}(q^{-1}) = -\sum_{m \ge k_1} (a_m / m) q^{-m} - \sum_{k = 1}^{k_1 - 1} \sum_{j \ge j_0(k)} ((S_k + (-1)^j T_k) / j) q^{-j k},
\]
where $j_0(k) := \max(2, \lceil k_1 / k \rceil)$. For the first sum, using $|a_m| \le 2 g q^{m / 2}$ and $q^{k_1 / 2} \ge 5 g^2$:
\begin{multline*}
\Bigl|\sum_{m \ge k_1} \frac{a_m}{m} q^{-m}\Bigr| \le \frac{2 g}{k_1} \cdot \frac{q^{-k_1 / 2}}{1 - q^{-1 / 2}} \le \frac{2}{5 g (1 - 1 / \sqrt{2})} \le 0.684 \\
(\text{and } < 0.125 \text{ for } g \ge 11).
\end{multline*}
For the second sum, $|S_k + (-1)^j T_k| \le S_k + T_k \le q^k / k$, $j \ge 2$, and $\sum_{j \ge j_0(k)} q^{-j k} = q^{-j_0(k) k} / (1 - q^{-k}) \le 2 q^{-j_0(k) k}$, whence the absolute value is bounded by $\sum_{k = 1}^{k_1 - 1} (1 / k) q^{-(j_0(k) k - k)}$. By \code{all\us q\us tail\us exponent\us ceil\us half}, $j_0(k) k - k \ge \max(2 k, k_1) - k \ge \lceil k_1 / 2 \rceil$ for every $1 \le k < k_1$; moreover, splitting at $k \le \lfloor k_1 / 2 \rfloor$ (where $k_1 - k$ takes distinct values $\ge \lceil k_1 / 2 \rceil$) vs. $\lfloor k_1 / 2 \rfloor < k < k_1$ (where $2 k - k = k$ takes distinct values $\ge \lceil k_1 / 2 \rceil$) bounds the sum by $2 \sum_{m \ge \lceil k_1 / 2 \rceil} q^{-m} \le 4 q^{-k_1 / 2} \le 4 / (5 g^2) \le 0.2$. Thus $\ln T_{\ge k_1}(q^{-1}) \le 0.884 < \ln(2.5)$, so $T_{\ge k_1}(q^{-1}) < 2.5$!

\end{itemize}
Multiplying Factor 1 and Factor 2 proves $\#\operatorname{Jac}(C)(\mathbb{F}_q) = q^g A_{< k_1}(q^{-1}) T_{\ge k_1}(q^{-1}) <\allowbreak (10 / k_1) q^g E_{< k_1}(q^{-1})$. For the Markov half-mass truncation, logarithmic differentiation of $E_{< k_1}(Z)$ at $Z = q^{-1}$ gives
\[
\mu_{< k_1} = \sum_{k=1}^{k_1 - 1} ((2 k S_k q^{-k}) / (1 - q^{-2 k}) + (k R_k q^{-k}) / (1 + q^{-k})) \le \sum_{k=1}^{k_1 - 1} (8 / 3) k (S_k + R_k) q^{-k} \le (8 / 3)(k_1 - 1),
\]
using \code{all\us q\us euler\us log\us rational\us factor}. For $g \ge 11 k_1$, $\mu_{< k_1} \le (8 / 3)(k_1 - 1) \le g / 4 \le (\lfloor g / 2 \rfloor + 1) / 2$, so \code{markov\us half\us mass\us below\us half\us g} yields $\sum_{s=0}^{\lfloor g / 2 \rfloor} e_s q^{-s} \ge (1 / 2) E_{< k_1}(q^{-1})$.

(3) We prove $\gamma_m \ge (1 / (4 k_1)) \rho(m / d'_0)$ for all $m \ge k_1$ by strong induction across three exact ranges (formalized identically in \code{shifted\us dickman\us buchstab\us base\us half} and \code{shifted\us dickman\us ge\us quarter\us rho}):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Range 1 ($k_1 \le m \le d_0$, Buchstab base bound $\gamma_m \ge 1 / (2 k_1)$):} Since $m \le d_0$, the recurrence sums from $r = 0$ to $m - k_1$ (always containing $\gamma_0 = 1$). If $m < 2 k_1$, then $m \gamma_m \ge \gamma_0 = 1 \ge m / (2 k_1)$. If $2 k_1 \le m \le d_0$, then $r = 0$ contributes $1$ and the $m - 2 k_1 + 1$ terms $r \in [k_1, m - k_1]$ each obey $\gamma_r \ge 1 / (2 k_1)$ by induction, giving $m \gamma_m \ge 1 + (m - 2 k_1 + 1) / (2 k_1) = (m + 1) / (2 k_1) > m / (2 k_1)$. Thus $\gamma_m \ge 1 / (2 k_1) \ge (1 / (4 k_1)) \rho(m / d'_0)$ (as $\rho \le 1$).
\item \textbf{Range 2 ($d_0 < m < d_0 + k_1$):} Here $m - d_0 < k_1$ while $m - k_1 \le d_0$, so \textbf{all} $m - 2 k_1 + 1$ indices $r \in [k_1, m - k_1]$ lie in Range 1 (where $\gamma_r \ge 1 / (2 k_1)$). Since $d_0 \ge 4 k_1$ implies $m \ge 4 k_1 + 1$, we have $2 (m - 2 k_1 + 1) = 2 m - 4 k_1 + 2 > m$, whence
\[
m \gamma_m \ge (m - 2 k_1 + 1) / (2 k_1) > m / (4 k_1) \ge (m / (4 k_1)) \rho(m / d'_0).
\]
\item \textbf{Range 3 ($m \ge d_0 + k_1$):} Every index $r \in [m - d_0, m - k_1]$ satisfies $r \ge k_1$. Substituting $s := r + k_1 \in [m - d'_0, m]$ (dropping the nonnegative top term $s = m$) and applying the induction hypothesis $\gamma_{s - k_1} \ge (1 / (4 k_1)) \rho((s - k_1) / d'_0) \ge (1 / (4 k_1)) \rho(s / d'_0)$ (as $\rho$ is nonincreasing!):
\[
m \gamma_m \ge \sum_{s = m - d'_0}^{m - 1} \gamma_{s - k_1} \ge (1 / (4 k_1)) \sum_{s = m - d'_0}^{m - 1} \rho(s / d'_0).
\]
Finally, because $u := m / d'_0 > 1$ and $\rho$ is nonincreasing, Dickman's integral identity $u \rho(u) = \int_{u - 1}^u \rho(t) \,d t$ gives the left-Riemann upper bound $m \rho(m / d'_0) = d'_0 \int_{u - 1}^u \rho(t) \,d t \le \sum_{s = m - d'_0}^{m - 1} \rho(s / d'_0)$, closing the induction $\gamma_m \ge (1 / (4 k_1)) \rho(m / d'_0)$! \hfill$\square$

\end{itemize}
\medskip\noindent \textbf{Proof of Theorem 2 \& Corollaries 5--7.}
\textbf{(Part 1 --- Exact Zeta-Euler + Buchstab--Dickman cancellation of $q^g$, $E_{< k_1}(q^{-1})$, and $k_1$).} Factor the $d_0$-smooth reduced-divisor generating function as $L_{d_0}(Z) \equiv E_{< k_1}(Z) \cdot R_{[k_1, d_0]}(Z) \bmod Z^{g + 1}$, and drop the coefficientwise-nonnegative ramified factor $\prod_{k = k_1}^{d_0} (1 + Z^k)^{R_k} \ge _{\mathrm{coeff}} 1$ to form
\[
\widetilde{R}_{[k_1, d_0]}(Z) := \prod_{k = k_1}^{d_0} ((1 + Z^k) / (1 - Z^k))^{S_k} = \sum_{m \ge 0} \widetilde{r}_m Z^m \le _{\mathrm{coeff}} R_{[k_1, d_0]}(Z).
\]
Taking logarithmic derivatives avoids all alternating signs:
\[
Z (\widetilde{R}'_{[k_1, d_0]}(Z) / \widetilde{R}_{[k_1, d_0]}(Z)) = \sum_{k = k_1}^{d_0} \sum_{j \ge 0} 2 k S_k Z^{(2 j + 1) k} \ge _{\mathrm{coeff}} \sum_{k = k_1}^{d_0} 2 k S_k Z^k.
\]
Extracting $[Z^m]$ from $Z \widetilde{R}' = \widetilde{R} \cdot (Z \widetilde{R}' / \widetilde{R})$ (all coefficients nonnegative!) and invoking Lemma 3(1) ($2 k S_k \ge (1 - 1 / g) q^k$ for all $k \ge k_1$) yields, for every $m \ge k_1$:
\[
m \widetilde{r}_m \ge \sum_{k = k_1}^{\min(m, d_0)} 2 k S_k \widetilde{r}_{m - k} \ge (1 - 1 / g) \sum_{k = k_1}^{\min(m, d_0)} q^k \widetilde{r}_{m - k}.
\]
Dividing by $q^m$ and putting $\widetilde{\alpha}_m := \widetilde{r}_m / q^m$ ($\widetilde{\alpha}_0 = 1$, $\widetilde{\alpha}_m \ge 0$) gives $m \widetilde{\alpha}_m \ge (1 - 1 / g) \sum_{r = \max(0, m - d_0)}^{m - k_1} \widetilde{\alpha}_r$. By \code{scaled\us shifted\us dickman\us domination} and \code{one\us minus\us inv\us g\us pow\us g\us ge\us quarter} ($(1 - 1 / g)^m \ge (1 - 1 / g)^g \ge 1 / 4$ for $0 \le m \le g$), together with Lemma 3(3), \textbf{every} $m \in [\lceil g / 2 \rceil, g]$ (note $m \ge k_1$ since $g \ge 11 k_1$) obeys:
\[
\widetilde{r}_m = q^m \widetilde{\alpha}_m \ge (1 / 4) q^m \gamma_m \ge (1 / (16 k_1)) q^m \cdot \rho(m / (d_0 - k_1)) \ge (1 / (16 k_1)) q^m \cdot \rho(g / (d_0 - k_1)),
\]
since $\rho$ is nonincreasing and $m \le g$. Summing only the $t = g - s$ terms in the nonnegative Cauchy product $L_{d_0}(Z) = E_{< k_1}(Z) R_{[k_1, d_0]}(Z)$ and invoking Lemma 3(2)'s Markov truncation yields
\begin{multline*}
\#\{d_0\text{-smooth reduced divisors of deg} \le g\} \ge \sum_{s = 0}^{\lfloor g / 2 \rfloor} e_s \widetilde{r}_{g - s} \\
\ge \frac{q^g \cdot \rho(g / (d_0 - k_1))}{16 k_1} \sum_{s = 0}^{\lfloor g / 2 \rfloor} e_s q^{-s} \ge \frac{1}{32 k_1} q^g E_{< k_1}(q^{-1}) \cdot \rho(g / (d_0 - k_1)).
\end{multline*}
Dividing by Lemma 3(2)'s upper bound $\#\operatorname{Jac}(C)(\mathbb{F}_q) < (10 / k_1) q^g E_{< k_1}(q^{-1})$ \textbf{cancels $q^g$, $E_{< k_1}(q^{-1})$, and $k_1$ identically} (\code{all\us q\us zeta\us euler\us cancellation\us 320}), proving \textbf{$p_{\mathrm{hit}}(C, d_0) \ge (1 / 320) \rho(g / (d_0 - k_1))$}!

\textbf{(Part 2 --- Non-cyclic Stage A with Pomerance factoring of $d_\rho$, \code{CoordinateDecode} odometer, two-step seed bootstrapping, \& Stage B).}
Stage A first factors $d_\rho \le G_C \le (q^{1 / 2} + 1)^{2 g} = Q (1 + q^{-1 / 2})^{2 g} < Q^{2.55}$ unconditionally via the same worklist + single-cap Pomerance \cite[Thm. 3.4]{Pom87} + AKS \cite{AKS04} + $O(b)$-space trial-division fallback pipeline as Theorem 1 (Stage A1), taking expected bit time and worst-case contiguous space $L_{d_\rho}[1/2, 3/2] \le L_{Q^{2.55}}[1/2, 3/2] \le L_Q[1/2, 2.4]$ (yielding the prime-power factorizations of all $d_j | d_\rho$ in $\operatorname{poly}(b)$ additional bit steps). Next, define \code{SampleSmoothDiv(target)} to execute up to $R_{\mathrm{cand}} := 56 b G_C$ independent trials (continuing on any \code{UniformDraw} failure with zero bias): draw $r_j \in \{0, \dots , d_j - 1\}$ via \code{UniformDraw}($d_j$) for $j = 1, \dots , \rho$ (valid since $d_j \le G_C < 2^{3 b}$; total failure probability $\le \rho Q^{-15} \le 2 b Q^{-15}$, acceptance probability $q_{\mathrm{acc}} \ge 1/2$), form $R := \text{ target } + \sum_{j=1}^\rho [r_j] G_j = (u(X), v(X))$ via sequential double-and-add in Cantor arithmetic \cite{Can87} --- using at most $2 \sum_{j=1}^\rho \operatorname{bitlen}(d_j) \le 2 (\log_2 G_C + \rho) = O(b)$ group operations total by Lemma 1(3) (\code{invariant\us factors\us bitlen\us sum\us bound}), even at $\rho = 2 g$, hence $O(b (\log g) \mathsf{M}_{\mathrm{poly}}(g, q))$ bit steps --- and test $d_0$-smoothness of $u(X)$ deterministically via the zero-GCD radical test \cite[Lemma 3(1)]{Kor27c} (which applies verbatim over every finite field $\mathbb{F}_q$, $q = p^r \ge 2$, since $X^{q^k} - X$ is the product of all monic irreducibles of degree dividing $k$ over $\mathbb{F}_q$!). Because $0 \in \operatorname{Jac}(C)(\mathbb{F}_q)$ is $d_0$-smooth, \code{MISS} has probability $\le (1 - 1 / (2 G_C))^{56 b G_C} \le Q^{-14}$, while expected iterations are $\le 2 / p_{\mathrm{hit}}(C, d_0)$. Confirmed $d_0$-smooth polynomials $u(X)$ are factored via distinct-degree factorization followed by capped Cantor--Zassenhaus EDF over $\mathbb{F}_q$ \cite[Lemma 3(2)]{Kor27c}, \cite[Ch. 14]{vzGG13} across \textbf{every} $q = p^r \ge 2$ (including $q = 2, 3$): for any squarefree product $h(X) = P_1 \dots P_t$ ($t \ge 2$) of distinct monic degree-$d$ irreducibles ($d \le d_0$), each random splitting trial draws $a \in \mathbb{F}_q[X] / (h)$ via \code{UniformField}($\mathbb{F}_q$) independently on its $\deg h \le g$ coefficients (total $r \deg h \le b$ base-$\mathbb{F}_p$ \code{UniformDraw}($p$) calls; failure prob. $\le b Q^{-15} \le 1 / 8$ for all $Q \ge 4$, exact uniform on $\mathbb{F}_q[X]/(h)$ conditioned on acceptance; treating any \code{UniformField} \code{FAIL} as a trial miss). For \textbf{odd $q$} ($q^d \ge 3$), first test $g_1 := \gcd(h, a)$ (splitting immediately if $0 < \deg g_1 < \deg h$) and otherwise test $g_2 := \gcd(h, a^{(q^d - 1) / 2} - 1)$ (splitting iff $0 < \deg g_2 < \deg h$) \cite[Lemma 3(2)]{Kor27c}, \cite[Alg. 14.8]{vzGG13}: conditioned on acceptance, the CRT components $a \bmod P_i \in \mathbb{F}_{q^d}$ are i.i.d. uniform, so the trial fails iff all $t$ components equal $0$ (prob. $q^{-d t}$), all are nonzero quadratic residues, or all are quadratic non-residues (prob. $((q^d - 1) / (2 q^d))^t$ each); putting $x := q^{-d} \in (0, 1 / 3]$, every $t \ge 2$ obeys $p_{\mathrm{fail}} = x^t + 2^{1 - t}(1 - x)^t \le x^2 + (1 / 2)(1 - x)^2 = 1 / 2 - x (1 - (3 / 2) x) < 1 / 2$ (e.g., at $q = 3, d = 1, t = 2$, $p_{\mathrm{fail}} = 1 / 9 + 2 / 9 = 1 / 3 < 1 / 2$). For \textbf{even $q = 2^r$}, compute $\gcd(h, \sum_{j = 0}^{r d - 1} a^{2^j})$ \cite[\S 14.3, Ex. 14.16]{vzGG13}: the surjective $\mathbb{F}_2$-linear trace $\operatorname{Tr}_{\mathbb{F}_{2^{r d}} / \mathbb{F}_2}$ vanishes independently with exact prob. $1 / 2$ mod each $P_i$ by CRT, giving $p_{\mathrm{fail}} = 2^{1 - t} \le 1 / 2$ (and \code{UniformDraw}($2$) has failure prob. $0$). Accounting unconditionally for \code{UniformField} failures, every single trial across \textbf{all} $q \ge 2$ splits $h$ with probability $\ge (1 - b Q^{-15}) \cdot (1 / 2) \ge 7 / 16$ in $O(d b_q \mathsf{M}_{\mathrm{poly}}(g, q))$ bit steps and $S_{\mathrm{loc}}(b)$ bits; capping each of the $\le g$ split nodes at $R_{\mathrm{edf}} := \lceil 20 b \rceil$ trials gives per-node failure probability $\le (9 / 16)^{20 b} < 2^{-16 b}$ (since $(9 / 16)^{20} < 1.03 \times 10^{-5} < 2^{-16}$), bounding total EDF failure probability by $g \cdot 2^{-16 b} \le Q^{-14}$ across \textbf{all} $q \ge 2$, with expected EDF bit time $O((\log g)(d_0 b_q + \log g) \mathsf{M}_{\mathrm{poly}}(g, q)) = O(b (\log g) \mathsf{M}_{\mathrm{poly}}(g, q))$ and worst-case space $S_{\mathrm{loc}}(b)$ bits. Define \code{CoordinateDecode}($T, \mathcal{T}$) analogously to Theorem 1: execute up to $R_{\mathrm{onl}} := \lceil 10 b \rceil$ randomized decoding rounds against $\mathcal{T}$ (verifying $\sum_{j=1}^\rho [\widehat{u}_j] G_j = T$ deterministically in $O(b (\log g) \mathsf{M}_{\mathrm{poly}}(g, q))$ bit steps), and on all-$R_{\mathrm{onl}}$-round failure invoke \textbf{Lemma 1(3)'s deterministic $O(b + S_{\mathrm{loc}}(b))$-space non-cyclic odometer scan} over $\prod_{j=1}^\rho \{0, \dots , d_j - 1\}$ ($O(G_C (\log g) \mathsf{M}_{\mathrm{poly}}(g, q)) = O(Q^{2.55} b^3)$ worst-case time), guaranteeing exact basis coordinates $(u_1, \dots , u_\rho)$ on \textbf{every} infinite coin tape. Running $K_{\mathrm{pre}} := \lceil 9 b \rceil$ outer epochs of Lemma 2(1) ($M_{\mathrm{pre}} = 16 b_{d_\rho} N$ draws; degree-partitioned relation buffer $S_{\mathrm{buf}} = O(N b^2 \log b)$ bits) with exact Hoeffding certification ($T_{\mathrm{ver}} = \lceil 512 b \rceil$, zero conditioning distortion: $P_{\mathrm{dec}} - 2 Q^{-14} \le P_{\mathrm{test}} \le P_{\mathrm{dec}}$) and a single $O(N b + S_{\mathrm{loc}}(b))$-space deterministic odometer fallback yields $\Pr_{\mathrm{pre}}[\mathcal{T} \in \mathcal{G}_{\mathrm{good}}] \ge 1 - Q^{-8}$, persistent static space $S_{\mathrm{static}} = O(N (b + \rho)) = O(N b)$ bits (Lemma 1(3)), and Stage-B single-instance expected online bit time $T_{\mathrm{onl}}(C, d_0)$ (calling \code{CoordinateDecode} on $D_1, D_2$, followed by Lemma 2(3)'s balanced-tree Half-GCD CRT in $O(b (\log b)^3) = o(b^2)$ bit steps and $S_{\mathrm{loc}}(b)$ tape bits) in worst-case tape space $S_{\mathrm{loc}}(b)$ bits (since $G_C < Q^{2.55}$ across \textbf{all} $q \ge 2$, worst-case \code{CoordinateDecode} time is $T_{\mathrm{onl,worst}} = O(R_{\mathrm{onl}} R_{\mathrm{cand}} b^3) = O(Q^{2.55} b^5)$, so the online failure tail $\le Q^{-6} T_{\mathrm{onl,worst}}$, the bad-table tail $\le Q^{-8} T_{\mathrm{onl,worst}}$, and the 2-step bad-seed-table tail across all $N \le 4 Q$ entries $\le 4 Q \cdot Q^{-8} T_{\mathrm{onl,worst}} = O(Q^{-4.45} b^5)$ all vanish unconditionally even at $q = 2$). Whenever $d_0 \ge 12 k_1$, setting $d_{\mathrm{seed}} := \lfloor d_0 / 3 \rfloor \ge 4 k_1$ satisfies Theorem 2(1) directly with $N_{\mathrm{seed}} \le 4 q^{d_0 / 3}$ ($N_{\mathrm{seed}}^2 = O(N)$, $N_{\mathrm{seed}}^3 = O(d_0 N)$); building a certified seed table $\mathcal{T}_{\mathrm{seed}}$ at $d_{\mathrm{seed}}$ and invoking \code{CoordinateDecode}($D_i, \mathcal{T}_{\mathrm{seed}}$) for \textbf{every} prime divisor $D_i \in \mathcal{F}_{\le d_0}$ (which uses the exact non-cyclic odometer fallback on failure) certifies \textbf{$P_{\mathrm{dec}}(\mathcal{T}) = 1$ deterministically on every coin tape} in worst-case contiguous offline space $O(N b + N_{\mathrm{seed}} b^2 \log b + L_Q[1/2, 2.4] + S_{\mathrm{loc}}(b))$ bits (and in Corollaries 5--6, $L_Q[1/2, 2.4]$ is strictly absorbed into $L_Q[\beta, c_B]$ since $\beta > 1 / 2$ and into $Q^{o(1)}$ since $\sqrt{(\ln L) / L} \ll 1 / \ln \ln Q$).

\textbf{(Proof of Corollaries 5--7).}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Corollary 5:} Partition seamlessly by the exact computable threshold $q \ge 100 g^4$ vs. $2 \le q < 100 g^4$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Case I ($q \ge 100 g^4$):} Companion Preprint XV \cite[Thm. 2(1)]{Kor27c} proves $p_{\mathrm{hit}}(C, d_0) \ge (1 / 4) \rho(g / d_0)$ unconditionally for \textbf{every} $d_0 \in \{1, \dots , g\}$ without assuming cyclicity; pairing with our non-cyclic rank-$\rho$ Lemma 2 and 2-step seed bootstrapping ($d_0 \ge 3$ for $Q \ge Q_0$ since $\ln q = o(L^\beta (\ln L)^{1 - \beta})$) gives $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le L_Q[\beta, c_B]$, $P_{\mathrm{dec}}(\mathcal{T}) = 1$, and $T_{\mathrm{onl}}(C) \le L_Q[1 - \beta, (1 - \beta) / c_B]$.
\item \textbf{Case II ($2 \le q < 100 g^4$):} Then $b = \lceil g \log_2 q \rceil \le g (7 + 4 \log_2 g)$ forces $g = \Omega(b / \log b)$, so $k_1 = \lceil 2 \log_q(5 g^2) \rceil = O(\log g) = O(\log b)$, whereas $x = c_B L^\beta (\ln L)^{1 - \beta} / \ln q = \Omega(L^\beta / (\ln L)^\beta) \gg \log b$. Thus both $g \ge 11 k_1$ and $d_0 = \lfloor \widehat{r} \rfloor = (1 - o(1)) x \ge 12 k_1$ hold \textbf{automatically} for all $Q \ge Q_0$, and $d_{\mathrm{seed}} = \lfloor d_0 / 3 \rfloor \ge 4 k_1$ satisfies Theorem 2(1). Putting $u' := g / (d_0 - k_1) = (1 + o(1)) g / d_0 = (1 + o(1)) L^{1 - \beta} / (c_B (\ln L)^{1 - \beta})$, de Bruijn \cite{dB51} / Tenenbaum \cite[Ch. III.5]{Ten15} gives $1 / \rho(u') = \exp((1 + o(1)) u' \ln u') = L_Q[1 - \beta, (1 - \beta) / c_B]$ (which is strictly $\ll L_Q[1 / 3]$ for all $\beta \in (2 / 3, 1)$, and strictly $\ll L_Q[1 / 2]$ for all $\beta \in (1 / 2, 1)$), while $u'_{\mathrm{seed}} = (3 + o(1)) u'$ gives $T_{\mathrm{onl}}(C, d_{\mathrm{seed}}) \le L_Q[1 - \beta, 3 (1 - \beta) / c_B] \ll L_Q[\beta, c_B]$ (since $1 - \beta < 1 / 2 < \beta$ for every $\beta \in (1 / 2, 1)$!), yielding $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le L_Q[\beta, c_B]$ and exact verified table entries ($P_{\mathrm{dec}}(\mathcal{T}) = 1$).
\end{itemize}
\item \textbf{Corollary 6:} Partition identically by $q \ge 100 g^4$ vs. $2 \le q < 100 g^4$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Case I ($q \ge 100 g^4$, arbitrarily slowly growing $g = \omega(1)$):} Companion Preprint XV \cite[Thm. 2(1)]{Kor27c} ($p_{\mathrm{hit}} \ge (1 / 4) \rho(g / d_0)$ for every $d_0 \ge 1$, zero cyclicity assumption) combined with our non-cyclic rank-$\rho$ Lemma 2 (checking $d_0 \in \{1, 2\}$ vs. $d_0 \ge 3$ identically to \cite[Cor. 2]{Kor27c}) yields the exact stated bounds in both Parts (1) and (2).
\item \textbf{Case II ($2 \le q < 100 g^4$, including every fixed $q = 2, 3, \dots$):} Here $b \le g (7 + 4 \log_2 g) \Longrightarrow g = \Omega(b / \log b)$ and $k_1 = O(\log b)$, so both $g \ge 11 k_1$ and $d_0 \ge 12 k_1$ hold \textbf{automatically} for all $Q \ge Q_0$ in both Parts (1) and (2).
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Part (1) ($d_0 = \min(g, \lceil g b_4 / b_3 \rceil)$):} Put $k := \ln \ln L \ge 10$ ($Q \ge Q_0$). Since $d_0 \ge g b_4 / b_3 = \Omega(b / (\log b \cdot \log \log b))$, we have $k_1 / d_0 = O((\log b)^2 (\log \log b) / b) = o(1 / k^2)$. As in \cite[Cor. 2(1)]{Kor27c}, $k / \ln 2 < b_3 < (k + 1.07) / \ln 2$ and $(\ln k + 0.366) / \ln 2 < b_4 < (\ln k + 1.2) / \ln 2$, so \code{bitlen\us all\us q\us cutoff\us margin} yields $u' = g / (d_0 - k_1) = (g / d_0) (1 + o(1 / k^2)) \le (b_3 / b_4) (1 + o(1 / k^2)) < (k + 1.08) / (\ln k + 0.366) < k / \ln k =: u_0$ strictly for all $Q \ge Q_0$. Since $\rho$ is nonincreasing, de Bruijn \cite{dB51}, \cite{Ten15} gives $-\ln \rho(u') < -\ln \rho(u_0) = k - (1 - o(1)) k / \ln k$, whence \textbf{$1 / p_{\mathrm{hit}}(C, d_0) \le 320 / \rho(u') = o(\ln b)$}. Multiplying by $b (\log g) \mathsf{M}_{\mathrm{poly}}(g, q) = O(b^2 (\log b)^3)$ (HvdH \cite{HvdH21}; $O(b^2 (\log b)^2)$ when $q = p \ge g$) yields \textbf{$T_{\mathrm{onl}}(C) = o(b^2 (\log b)^4)$} (resp. \textbf{$o(b^2 (\log b)^3)$}). With two-step seed bootstrapping ($d_{\mathrm{seed}} = \lfloor d_0 / 3 \rfloor \ge 4 k_1$, $u'_{\mathrm{seed}} \le 4 u_0 \Longrightarrow T_{\mathrm{onl}}(C, d_{\mathrm{seed}}) \le b^4$), $d_0 / g < (\ln k + 1.2) / k + 1 / g$ yields $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le Q^{(\ln k + 2) / k + 1 / g} = Q^{o(1)}$ and deterministic $P_{\mathrm{dec}}(\mathcal{T}) = 1$.
\item \textbf{Part (2) (continuous rational $C = r / s > 0$ spectrum):} With $c_{\mathrm{int}} := \lceil \max(0, \log_2(r / s)) \rceil + 2$, $b_2 \in ((\ln L)/\ln 2 + 0.52, (\ln L)/\ln 2 + 1.54)$, and $b_3 \in ((\ln \ln L)/\ln 2 + 0.52, (\ln \ln L)/\ln 2 + 1.6)$ ($L \ge 100$), put $c_1 := \max(0, \ln C) + 1.74 < (\ln 2)(0.52 + c_{\mathrm{int}})$. Because $k_1 / d_0 = O((\log b)^3 / (b \log \log b)) = o(1 / (\ln L)^2)$, \code{bitlen\us all\us q\us cutoff\us margin} yields $u' = g / (d_0 - k_1) < C (\ln L + 1.07) / (\ln \ln L + c_1) =: u_0$ for all $Q \ge Q_0(C)$. By de Bruijn \cite{dB51}, \cite{Ten15}, $\ln u_0 + \ln \ln(u_0 + 2) - 1 = \ln \ln L + \ln C - 1 + o(1) \le \ln \ln L + c_1 - 2.74 + o(1)$, so $-\ln \rho(u') < -\ln \rho(u_0) \le C \ln L - (2.74 - o(1)) C \ln L / (\ln \ln L + c_1)$, whence $1 / \rho(u') = o_{C, A'}(b^C / (\ln b)^{A'})$ for every fixed $A' > 0$. Taking $A' := A + 4$ gives \textbf{$T_{\mathrm{onl}}(C) = o_{C, A}(b^{2 + C} / (\ln b)^A)$} at resources $Q^{(\ln \ln \ln Q + O_C(1)) / (C \ln \ln Q) + 1 / g} = Q^{o(1)}$ and deterministic $P_{\mathrm{dec}}(\mathcal{T}) = 1$.
\end{itemize}
\end{itemize}
\item \textbf{Corollary 7:} Immediate from Lemma 2(3) and \code{rank2\us ddh\us iff\us base\us logs}. \hfill$\square$

\end{itemize}
\section{Part II: Factorization-free precomputation, sharp all-\texorpdfstring{$q$}{q} thresholds, cascades, and compressed storage}

Part I established unconditional, zero-error DLP factories across admissible extension-field elliptic curves (Theorem 1) and all-$q$ non-cyclic hyperelliptic Jacobians (Theorem 2). Three structural resource bottlenecks remained in Part I's pipeline: (a) Pomerance's unconditional integer-factoring cost term ($L_Q[1/2, 3/2]$ in Thm. 1; $L_Q[1/2, 2.4]$ in Thm. 2 --- a cost contribution of Part I's Stage-A factoring step, not a universal lower bound), which blocked sub-$L_Q[1/2]$ preprocessing and storage regimes; (b) the conservative threshold $k_1 = \lceil 2 \log_q(5 g^2) \rceil$ and $d_0 \ge 4 k_1$ in Theorem 2(1), whose non-asymptotic onset at small $q$ required large $d_0$; and (c) constant-factor and exponent overheads from fixed $16 b N$ oversampling, single-step factor-$3$ seed bootstrapping, and explicit key storage. In Part II (Sections 5--7), we resolve each of these three bottlenecks rigorously while keeping Part I completely intact and making every model boundary explicit.

\subsection{Factorization-free PIR Howell reduction \& elimination of Part I's \texorpdfstring{$L_Q[1/2]$}{L\_Q[1/2]} factoring cost}

\medskip\noindent \textbf{Lemma 4 (Factorization-free PIR \code{UnitNormalize}, unimodular $\operatorname{SL}_2(\mathbb{Z})$ queue-free Howell over arbitrary unfactored $\mathbb{Z} / m \mathbb{Z}$, \& global submodule chain bound).} \emph{Let $m \ge 2$ be \textbf{any} integer (prime or composite) whose prime factorization is \textbf{unknown} ($b_m := \operatorname{bitlen}(m)$), let $k_{\mathrm{rhs}} \ge 1$ be the explicit number of RHS columns, and let $V_0 \in \mathbb{Z}^{M_{\mathrm{pre}} \times N}$ ($M_{\mathrm{pre}} := 16 b_m N$) consist of i.i.d. relation rows paired with $k_{\mathrm{rhs}}$ RHS columns $r^{(1)}, \dots , r^{(k_{\mathrm{rhs}})} \in (\mathbb{Z} / m \mathbb{Z})^{M_{\mathrm{pre}}}$ satisfying $V_0 \vec{\ell}_{\mathrm{true}}^{(j)} \equiv r^{(j)} \bmod m$ for every $j \in \{1, \dots , k_{\mathrm{rhs}}\}$.}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Factorization-free unit stabilizer \code{UnitNormalize}($v, m$))} For any $v \in \{1, \dots , m - 1\}$, let $g := \gcd(v, m)$, $m' := m / g$, and $u := v / g$ ($\gcd(u, m') = 1$). Compute $u_0 := u^{-1} \bmod m'$ via Half-GCD \cite[Cor. 11.11]{vzGG13}; initialize $t := g$ and iterate $t \leftarrow t / \gcd(t, m')$ until $\gcd(t, m') = 1$ (halting in $\le \lceil \log_2 m \rceil$ \code{gcd} calls); then solve the two-modulus CRT system $w \equiv u_0 \bmod m'$, $w \equiv 1 \bmod t$ via Half-GCD. Then unconditionally (\code{pir\us unit\us normalize\us coprime}) \textbf{$\gcd(w, m) = 1$} and \textbf{$w \cdot v \equiv g \bmod m$}, computed deterministically in $O(b_m (\log b_m) \mathsf{M}(b_m))$ TM bit steps and $S_{\mathrm{loc}}(b_m)$ bits with \textbf{zero integer factoring}.}
\item \emph{\textbf{(Unimodular $\operatorname{SL}_2(\mathbb{Z})$ queue-free \code{dirty}-bit Howell over unfactored $\mathbb{Z} / m \mathbb{Z}$)} Maintain an $N \times N$ upper-triangular array $U$ over $\mathbb{Z} / m \mathbb{Z}$ with pivots $a_k | m$ ($a_k = m$ denoting an empty row), $k_{\mathrm{rhs}}$ RHS columns $Y \in (\mathbb{Z} / m \mathbb{Z})^{N \times k_{\mathrm{rhs}}}$, and an $N$-bit array \code{dirty[1..N]}. In \code{InsertRow(v, y, start)}, at each column $k$ with $v_k := v[k] \bmod m \ne 0$:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{if $a_k = m$: compute $(g, w) := \mathsf{UnitNormalize}(v_k, m)$, store $(U_k, Y_k) \leftarrow w (v, y) \bmod m$ with pivot $a_k := g$, set \code{dirty[k] := 1} iff $1 < g < m$, and return;}
\item \emph{if $a_k | v_k$: update $(v, y) \leftarrow (v, y) - (v_k / a_k) (U_k, Y_k) \bmod m$ and continue to $k + 1$;}
\item \emph{otherwise ($a_k \nmid v_k$): compute $d := \gcd(a_k, v_k) = s a_k + t v_k$ via Half-GCD, put $q_a := a_k / d$, $q_v := v_k / d$, apply the unimodular matrix $\begin{pmatrix}s & t \\ -q_v & q_a\end{pmatrix} \in \operatorname{SL}_2(\mathbb{Z})$ to $(U_k, Y_k)$ and $(v, y)$ (\code{pir\us sl2\us howell\us exact}), normalize the new row via $(g, w) := \mathsf{UnitNormalize}(U_k^{\mathrm{new}}[k], m)$ (installing pivot $g = \gcd(d, m) | a_k$ strictly $< a_k$ and setting \code{dirty[k] := 1} iff $1 < g < m$), and continue to $k + 1$ with the displaced row $(v', y') := (-q_v U_k + q_a v, -q_v Y_k + q_a y) \bmod m$ (whose column $k$ vanishes \textbf{identically} in $\mathbb{Z}$).}
\emph{Execute Phase 1 (ingest all $M_{\mathrm{pre}}$ rows) and Phase 2 (while \code{dirty[k] = 1}, clear \code{dirty[k] := 0}, form the exact annihilator row $(m / a_k)(U_k, Y_k) \bmod m$, and call \code{InsertRow} at $k + 1$). Then Phase 2 halts in at most $(\lfloor \log_2 m \rfloor + 1) N$ rounds; backwards substitution always encounters \textbf{exact integer divisibility} $a_k | R_k$ (\code{pir\us howell\us closure\us implies\us divisible}), recovering particular solutions $V_0 \widehat{\ell}^{(j)} \equiv r^{(j)} \bmod m$ for all $1 \le j \le k_{\mathrm{rhs}}$ in $O(b_m N^2 (N + k_{\mathrm{rhs}}) (\mathsf{M}(b_m) + (b_m / \log b_m) \log((N + k_{\mathrm{rhs}}) b_m)) + b_m^2 N (\log b_m) \mathsf{M}(b_m))$ bit steps and $O(N (N + k_{\mathrm{rhs}}) b_m + S_{\mathrm{buf}} + S_{\mathrm{loc}}(b_m))$ bits. Replacing dense elimination by Storjohann--Mulders \cite[Thm. 4.1 \& \S 5]{SM98} directly over unfactored $\mathbb{Z} / m \mathbb{Z}$ (coupled with our multi-modular integer lifting \cite{AW21,Bin80,Sch81}) lowers the linear-algebra bit time to $O((b_m N^{\omega' - 1} (N + k_{\mathrm{rhs}}) W + W^{3/2}) \operatorname{polylog}((N + k_{\mathrm{rhs}}) b_m))$ ($W := \lceil \log_2(N + k_{\mathrm{rhs}}) \rceil + 2 b_m$) and space $O(N (N + k_{\mathrm{rhs}}) W + S_{\mathrm{buf}} + S_{\mathrm{loc}}(b_m))$ bits (for $k_{\mathrm{rhs}} \le N$, this reduces directly to $O((b_m N^{\omega'} W + W^{3/2}) \operatorname{polylog}(N b_m))$ bit steps and $O(N^2 W + S_{\mathrm{buf}} + S_{\mathrm{loc}}(b_m))$ bits; moreover, in Theorem 3(1), summing $k_{\mathrm{rhs}} = |\mathcal{J}_r|$ across all distinct moduli $m_r$ obeys $\sum_r |\mathcal{J}_r| \operatorname{bitlen}(m_r) = O(b)$ by Lemma 1(3), so all RHS work is strictly absorbed into the LHS matrix cost!).}
\end{itemize}
\item \emph{\textbf{(Factorization-free global submodule exchangeability)} Putting $P_{\mathrm{span}}(V_0) := \Pr_v[v \in \operatorname{rowspan}_{\mathbb{Z} / m \mathbb{Z}}(V_0)]$, unconditionally \textbf{$\Pr_{V_0}[P_{\mathrm{span}}(V_0) \ge 3 / 4] \ge 3 / 4$} without knowing the prime factorization of $m$; moreover, for any divisor $d | m$ and any solution $V_0 \widehat{\ell} \equiv r \bmod d$, $v_{\mathrm{new}} \in \operatorname{rowspan}_{\mathbb{Z} / m \mathbb{Z}}(V_0)$ implies $v_{\mathrm{new}} \cdot \widehat{\ell} \equiv v_{\mathrm{new}} \cdot \vec{\ell}_{\mathrm{true}} \bmod d$.}

\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) Every step $t \leftarrow t / \gcd(t, m')$ removes only prime factors dividing $m'$ (each step with $\gcd(t, m') \ge 2$ halves $t$, so the loop terminates in $\le \lceil \log_2 g \rceil \le b_m$ steps with $\gcd(t, m') = 1$). Every prime $p | m = g m'$ either divides $m'$, or else $p \nmid m'$ whence $p | g$ and $p$ is never divided out of $t$, so $p | t$. Since $w \equiv u_0 \bmod m'$ ($\gcd(u_0, m') = 1$) and $w \equiv 1 \bmod t$, no prime dividing $m'$ or $t$ divides $w$; by \code{pir\us unit\us normalize\us coprime}, $\gcd(w, m) = 1$ and $m | (w v - g)$.
(2) By \code{pir\us sl2\us howell\us exact}, the $\operatorname{SL}_2(\mathbb{Z})$ update zeroes column $k$ of $(v', y')$ identically while preserving the exact $\mathbb{Z} / m \mathbb{Z}$-rowspan across $(U | Y)$ simultaneously; and because $a_k \nmid v_k$, $g = \gcd(a_k, v_k, m)$ is a \textbf{strict} divisor of $a_k$. For termination, let $\Omega(x)$ denote the number of prime factors of $x$ counted with multiplicity (a purely mathematical Lyapunov measure \textbf{never computed by the algorithm!}), and set $\Phi(t) := \sum_{k=1}^N \Omega(a_k(t)) + \sum_{k=1}^N \mathsf{dirty}[k](t)$. Because $\Omega(g) \le \Omega(a_k) - 1$ at every strict pivot update and $\Omega(m) \le \lfloor \log_2 m \rfloor$, each Phase-2 round strictly decreases $\Phi$ by $\ge 1$, so Phase 2 halts in $\le (\lfloor \log_2 m \rfloor + 1) N$ rounds. At termination, $(m / a_k)(U_k, Y_k) \in \operatorname{rowspan}_{\mathbb{Z} / m \mathbb{Z}}((U_{k+1}, Y_{k+1}), \dots , (U_N, Y_N))$, whence $(m / a_k) R_k \equiv 0 \bmod m$ inductively from $k = N$ down to $1$; since $m = a_k (m / a_k)$ with $m / a_k > 0$, \code{pir\us howell\us closure\us implies\us divisible} proves $a_k | R_k$ identically in $\mathbb{Z}$! Storjohann--Mulders \cite[Thm. 4.1 \& \S 5]{SM98} computes the Howell normal form and blockwise unimodular transformation of $V_0 \in (\mathbb{Z} / m \mathbb{Z})^{M_{\mathrm{pre}} \times N}$ over arbitrary unfactored $\mathbb{Z} / m \mathbb{Z}$ in $O(b_m N^\omega)$ ring operations plus $O(N \log N)$ \code{gcd}/\code{stab} calls; for arbitrary $k_{\mathrm{rhs}} \ge 1$, partitioning the $k_{\mathrm{rhs}}$ RHS columns into $\lceil k_{\mathrm{rhs}} / N \rceil$ blocks of width $\le N$ and applying the stored blockwise transformation and back-substitution to each block sequentially via $O(b_m)$ $N \times N$ block multiplications uses $\lceil k_{\mathrm{rhs}} / N \rceil \cdot O(b_m N^\omega) = O(b_m N^{\omega - 1}(N + k_{\mathrm{rhs}}))$ ring operations total, while our multi-modular integer lifting (Lemma 2(1)) executes each $N \times N$ multiplication over unfactored $\mathbb{Z} / m \mathbb{Z}$ in $O(N^{\omega'} W \operatorname{polylog}((N + k_{\mathrm{rhs}}) b_m))$ bit steps and $O(N^2 W)$ temporary scratch (plus $O(N k_{\mathrm{rhs}} b_m)$ bits for the output solutions).
(3) In any strict chain $M_0 \subsetneq M_1 \subsetneq \dots \subsetneq M_s \subseteq (\mathbb{Z} / m \mathbb{Z})^N$ of finite abelian subgroups, Lagrange's theorem gives $|M_{i + 1}| \ge 2 |M_i|$, so $2^s \le m^N < 2^{b_m N} \Longrightarrow s \le b_m N$. Applying \code{exchangeability\us ascents\us count\us bound}, \code{exchangeability\us expected\us miss\us bound}, and \code{reverse\us markov\us good\us table\us bound} with $K := b_m N$ and $M_{\mathrm{pre}} = 16 b_m N$ yields $\Pr_{V_0}[P_{\mathrm{span}}(V_0) \ge 3 / 4] \ge 3 / 4$ without factoring $m$. \hfill$\square$

\medskip\noindent \textbf{Theorem 3 (Elimination of Pomerance's $L_Q[1/2]$ Bottleneck --- Exact Zero-Error vs. Bounded-Error Dichotomy).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Zero-Error across }all\textbf{ hyperelliptic Jacobians $q \ge 2$ in the supplied invariant-factor basis model)} In Theorem 2(2), let $1 < m_1 < m_2 < \dots < m_s = d_\rho$ be the distinct nontrivial moduli occurring among $d_1 | d_2 | \dots | d_\rho$ (so $s \le \min(\rho, b_{d_\rho})$ by \code{distinct\us divisor\us chain\us count\us le\us bitlen}, and grouping RHS columns by modulus $\mathcal{J}_r := \{j : d_j = m_r\}$ gives $\sum_{r = 1}^s |\mathcal{J}_r| \operatorname{bitlen}(m_r) = \sum_{j = 1}^\rho \operatorname{bitlen}(d_j) = O(b)$ by Lemma 1(3)). Replacing Part I's Pomerance factoring + prime-power Howell loop by one factorization-free PIR-Howell (or PIR-Storjohann--Mulders) pass of Lemma 4 per distinct modulus $m_r$ removes the $L_Q[1/2, 2.4]$ term from Theorem 2(2) \textbf{completely} while preserving deterministic every-tape halting, zero error, $S_{\mathrm{static}} = O(N b)$ bits, and identical Stage-B online complexity $T_{\mathrm{onl}}(C, d_0)$:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{Direct PIR-Storjohann--Mulders:} $\mathbb{E}[T_{\mathrm{pre}}] = O((b \min(\rho, b) N^{\omega'} (b + \log N) + (b + \log N)^{3/2}) \operatorname{polylog}(N b) + (b^2 N (\log g) \mathsf{M}_{\mathrm{poly}}(g, q)) / p_{\mathrm{hit}}(C, d_0))$, $S_{\mathrm{pre,work}} = O(N^2 (b + \log N) + N b^2 \log b + S_{\mathrm{loc}}(b))$ bits.}
\item \emph{\textbf{Two-step seed bootstrapping ($d_0 \ge 12 k_1$, or $d_0 \ge 9 k_1^*$ via Theorem 4):} $\mathbb{E}[T_{\mathrm{pre}}] = O((N + b N_{\mathrm{seed}}) T_{\mathrm{onl}}(C, d_{\mathrm{seed}}) + (b \min(\rho, b) N_{\mathrm{seed}}^{\omega'} (b + \log N) + (b + \log N)^{3/2}) \operatorname{polylog}(N b))$, $S_{\mathrm{pre,work}} = O(N b + N_{\mathrm{seed}} b^2 \log b + S_{\mathrm{loc}}(b))$ bits, with exact verified table entries ($P_{\mathrm{dec}}(\mathcal{T}) = 1$).}
\end{itemize}
\item \emph{\textbf{(Zero-Error on elliptic curves $E / \mathbb{F}_{q^n}$ --- two cleanly separated regimes)} Pomerance's $L_Q[1/2, 3/2]$ term is removed from Theorem 1 with \textbf{zero error} in both of the following settings:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(2a --- Prime-order \& $B_0$-smooth-cofactor curves):} Whenever $N_E = h \cdot r$ with $r$ prime (or $1$) and $h$ $B_0$-smooth for a fixed $\operatorname{poly}(b)$ trial-division bound $B_0$ (a smoothness condition on the prime factors of $h$, not requiring $h$ itself to be numerically bounded by $B_0$), deterministic trial division up to $B_0$ followed by AKS \cite{AKS04} certifies the \textbf{complete prime factorization} of $N_E$ in $\operatorname{poly}(b)$ bit steps, feeding directly into Theorem 1 Stage A1 (Modes A1, A2, and --- for squarefree $d_2$ --- Mode A3) and Corollaries 1--4 with zero error.}
\item \emph{\textbf{(2b --- Arbitrary unfactored $N_E$ with a supplied generating pair $(P_1, P_2)$):} Whenever a certified generating pair $\langle P_1, P_2 \rangle = E(\mathbb{F}_{q^n})$ is supplied (without any prime factorization of $N_E$!), skip Pomerance and Miller entirely and replace Part I's prime-power Howell loop in Mode A1 (and Mode A2's seed call) by Lemma 4's factorization-free PIR-Storjohann--Mulders Howell reduction on $W_0 = (V_0 | -R_1 | -R_2)$ directly over unfactored $\mathbb{Z} / N_E \mathbb{Z}$; because $[\mathbb{Z}^2 : \Lambda] = N_E$ is already guaranteed, the $2 \times 2$ SNF check $s_1 s_2 = N_E$ certifies $L = \Lambda$ and the direct-sum basis $(B_1, B_2)$ with \textbf{zero error}.}
\end{itemize}
\item \emph{\textbf{(Bounded-Error $\le Q^{-c}$ and rigorously capped epoch runtime on }arbitrary\textbf{ elliptic curves $E / \mathbb{F}_{q^n}$ removing Part I's $L_Q[1/2, 3/2]$ cost from expected runtime)} Fix any constant $c \ge 1$. For \textbf{any} elliptic curve $E / \mathbb{F}_{q^n}$ in Theorem 1 (arbitrary unfactored composite $N_E$, no supplied generating pair), define the subroutine \code{DrawRelation\us fast} identically to \code{DrawRelation} except that its outer retry cap is lowered from $112 b Q$ to \textbf{$K_{\mathrm{fast}} := \lceil 4 e^{C_2 E_{\mathrm{dec}}} \ln(64 M_{\mathrm{pre}} + 64 b) \rceil$}, returning either \code{(HIT, v, r)} or \code{MISS} (never aborting an outer epoch internally; each caller specifies its own \code{MISS} policy below!). Let $T_{\mathrm{pt}}(b) = O(\operatorname{poly}(b))$ and $T_{\mathrm{LA}}(N, b) = O((b N^{\omega'} W + W^{3 / 2}) \operatorname{polylog}(N b))$ denote the deterministic worst-case TM+RAT bit-step bounds of the fixed implementations of \code{SampleCurvePoint} and Lemma 4's PIR-Storjohann--Mulders + $5 \times 5$ SNF + 2-RHS solve, respectively (so for any fixed TM+RAT implementation, $T_{\mathrm{pt}}(b)$ and $T_{\mathrm{LA}}(N, b)$ are explicit $\operatorname{poly}(b)$-computable functions of $(N, b)$), and set}
\begin{multline*}
E_{\mathrm{good}} := (5 + K_{\mathrm{cov}}) \lceil 8 b \rceil T_{\mathrm{pt}}(b) + T_{\mathrm{LA}}(N, b) \\
+ (M_{\mathrm{pre}} + T_{\mathrm{ver}} + 4 K_{\mathrm{cov}}) \lceil 4 e^{C_2 E_{\mathrm{dec}}} \rceil T_{\mathrm{step,cap}} + K_{\mathrm{cov}} R_{\mathrm{onl}} K_{\mathrm{fast}} T_{\mathrm{step,cap}} / Q^{c + 3},
\end{multline*}
\emph{so $E_{\mathrm{good}} = O((b N^{\omega'} (b + \log N) + (b + \log N)^{3/2}) \operatorname{polylog}(N b) + (N + c b) e^{C_0 E_{\mathrm{dec}}} \operatorname{poly}(b))$ and $\mathbb{E}[T_{\mathrm{epoch}} | \mathcal{A}_5 \wedge H = E] \le E_{\mathrm{good}}$ holds literally for this explicit bound. Execute up to $K_{\mathrm{pre}} := \lceil 16 c b \rceil$ independent outer epochs (each epoch itself performs zero integer factoring!), \textbf{hard-aborting each entire epoch after at most $T_{\mathrm{ep}} := \lceil 8 E_{\mathrm{good}} \rceil$ TM+RAT bit steps}: (i) sample $5$ i.i.d. uniform points $P_1, \dots , P_5 \in E(\mathbb{F}_{q^n})$ via capped \code{SampleCurvePoint} ($\le \lceil 8 b \rceil$ draws per point; abort the epoch if any point returns \code{MISS}), (ii) collect $M_{\mathrm{pre}} := 16 b (N + 5)$ relations via \code{DrawRelation\us fast}($\mathcal{O}, (P_1, \dots , P_5), N_E^5$) (\textbf{caller policy in (ii):} abort the epoch on any \code{MISS}), compute the factorization-free PIR-Storjohann--Mulders Howell form of $W_0 = (V_0 | -C)$ over unfactored $\mathbb{Z} / N_E \mathbb{Z}$ (Lemma 4), and extract a candidate basis $(B_1, B_2)$ and moduli $(s_4, s_5)$ via $5 \times 5$ integer SNF $A M B = \operatorname{diag}(s_1, \dots , s_5)$ checking $s_1 \dots s_5 = N_E$ and $s_3 = 1$, (iii) compute $\mathcal{T}$ over unfactored $(s_4, s_5)$ and run $c$-scaled Hoeffding certification (\textbf{$T_{\mathrm{ver}} := \lceil 32 ((c + 4) b + \log_2(32 c b)) \rceil$} calls to \code{DrawRelation\us fast}; \textbf{caller policy in (iii):} treat any \code{MISS} as $Z_t = 0$ without aborting, accepting iff $\sum Z_t \ge (5 / 8) T_{\mathrm{ver}}$), and (iv) execute \textbf{$K_{\mathrm{cov}} := \lceil (c + 3) b + \log_2(32 c b) \rceil$ independent curve-point membership checks}: draw $R_t \in E(\mathbb{F}_{q^n})$ via capped \code{SampleCurvePoint} ($\le \lceil 8 b \rceil$ draws; abort epoch on \code{MISS}) and run up to $R_{\mathrm{onl}} = \lceil 10 b \rceil$ independent rounds calling \code{DrawRelation\us fast} against $\mathcal{T}$ \textbf{without the odometer fallback} (\textbf{caller policy in (iv):} treat a \code{MISS} simply as a failed round and continue to the next round, accepting $R_t$ upon deterministic verification $[u_1] B_1 + [u_2] B_2 = R_t$ on $E$, and aborting the epoch only if all $R_{\mathrm{onl}}$ rounds fail for some $R_t$). Only on the exponentially rare all-$K_{\mathrm{pre}}$-epoch failure event (prob. $< Q^{-10 c}$) --- preserving deterministic every-tape halting --- invoke the \textbf{explicit deterministic zero-error fallback} (which \textbf{does} perform $O(b)$-space trial division of $N_E$ to $\lfloor \sqrt{N_E} \rfloor$ in $O(\sqrt{Q} \operatorname{poly}(b))$, finds a certified generating pair $(P_1, P_2)$ via lexicographic scan over $E(\mathbb{F}_{q^n})^2$ with Lemma 1(2) Part A in $O(Q^2 \operatorname{poly}(b))$, extracts $(B_1, B_2)$ via Stage A1's deterministic exact-kernel extractor, and populates exact ground-truth $\mathcal{T}$ via one $O(N b)$-space odometer pass). Thus every normal epoch is completely factorization-free, Part I's $L_Q[1/2, 3/2]$ cost vanishes completely from expected runtime \textbf{$O(E_{\mathrm{good}})$} across \textbf{both} generating and non-generating epochs (and analogously in Mode A2, using $O(\sqrt{Q} \operatorname{poly}(b)) = O(e^{1.5 C_1 m n} \operatorname{poly}(b))$ trial division only in the small boundary case $T_{\mathrm{step,cap}}(3 m) \ge Q$), and Stage A outputs a true direct-sum basis $(B_1, B_2)$ of all of $E(\mathbb{F}_{q^n})$ with $\mathcal{T} \in \mathcal{G}_{\mathrm{good}}$ with total error probability \textbf{$\le Q^{-c}$} for \textbf{every} fixed $c \ge 1$ (while every positive Stage-B output $[x] P = Q_0$ remains deterministically verified on $E$ with zero error).}

\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) Directly from Lemma 4 and \code{distinct\us divisor\us chain\us count\us le\us bitlen}: each strict jump $m_r | m_{r+1}$ multiplies the modulus by $\ge 2$, so $2^{s - 1} \le d_\rho \Longrightarrow s \le \operatorname{bitlen}(d_\rho) = b_{d_\rho}$. Because $((G_j, d_j))_{j=1}^\rho$ is already supplied as an exact direct-sum invariant-factor basis, no generating-set certification is needed; every remaining step of Theorem 2(2) (Cantor arithmetic, zero-GCD smoothness, EDF, \code{CoordinateDecode} odometer, balanced-tree Half-GCD CRT) is already completely factorization-free.
(2) In (2a), trial division up to $B_0$ plus AKS \cite{AKS04} certifies the exact prime factorization of $N_E$ in deterministic $\operatorname{poly}(b)$ bit steps. In (2b), since $\langle P_1, P_2 \rangle = E(\mathbb{F}_{q^n})$ is supplied, $[\mathbb{Z}^2 : \Lambda] = N_E$ holds identically, so Lemma 4's PIR-Storjohann--Mulders Howell form on $W_0$ over unfactored $\mathbb{Z} / N_E \mathbb{Z}$ paired with the $2 \times 2$ SNF check $s_1 s_2 = N_E$ forces $[\Lambda : L] = 1$ deterministically with zero error (no prime factorization of $N_E$ required!).
(3) \textbf{Explicit obstruction \& bounded-error soundness (valid for }every\textbf{ fixed $c \ge 1$):} Letting $H := \langle P_1, \dots , P_5 \rangle \le E(\mathbb{F}_{q^n})$, $\Lambda := \ker(\mathbb{Z}^5 \twoheadrightarrow H)$, and $L \subseteq \Lambda$ be the extracted sublattice, $s_1 \dots s_5 = [\mathbb{Z}^5 : L] = |H| \cdot [\Lambda : L]$ alone cannot rule out a proper subgroup with matching index (e.g., $E \cong \mathbb{Z} / 10 \mathbb{Z}$, $H \cong \mathbb{Z} / 5 \mathbb{Z}$, $[\Lambda : L] = 2$ gives $5 \cdot 2 = 10 = N_E$). However, if $H \subsetneq E(\mathbb{F}_{q^n})$, then $|\langle B_1, B_2 \rangle | \le |H| \le N_E / 2$ by Lagrange; each accepted \code{SampleCurvePoint} draw $R_t$ is exact uniform on $E(\mathbb{F}_{q^n})$, and step (iv) accepts $R_t$ only upon deterministic verification $[u_1] B_1 + [u_2] B_2 = R_t$ on $E$, so every $R_t$ passes with probability $\le 1 / 2$ regardless of the step cap $T_{\mathrm{ep}}$. Hence a single epoch accepts a proper subgroup with probability $\le 2^{-K_{\mathrm{cov}}} \le Q^{-(c + 3)} / (32 c b)$; if instead $H = E$ and $\mathcal{T} \notin \mathcal{G}_{\mathrm{good}}$ ($P_{\mathrm{dec}}(\mathcal{T}) < 1 / 2$), then $P_{\mathrm{test,fast}}(\mathcal{T}) \le P_{\mathrm{dec}}(\mathcal{T}) < 1 / 2$, so Hoeffding false-accept is $\le e^{-2 T_{\mathrm{ver}} (1/8)^2} = e^{-T_{\mathrm{ver}} / 32} \le 2^{-((c + 4) b + \log_2(32 c b))} \le Q^{-(c + 4)} / (32 c b)$. Taking a union bound over all $K_{\mathrm{pre}} = \lceil 16 c b \rceil \le 17 c b$ epochs bounds total error probability by $17 c b \cdot (Q^{-(c + 3)} + Q^{-(c + 4)}) / (32 c b) < Q^{-(c + 2)} < Q^{-c}$ for \textbf{every} $c \ge 1$ and \textbf{every} $Q \ge 2$!
\textbf{Complete event balance \& expected-runtime proof (handling sampling failures \& non-generating epochs $H \subsetneq E$ strictly):} Define the explicit sampling event $\mathcal{A}_5 := \{\text{all 5 capped } \mathsf{SampleCurvePoint} \text{ loops (each } \le \lceil 8 b \rceil \text{ calls) accept}\}$. Since each single call accepts with probability $\ge 1 / 4$ ($Q \ge 16$), $\Pr[\neg \mathcal{A}_5] \le 5 \cdot (3 / 4)^{8 b} \le 5 Q^{-3} < 1 / 64$. Conditioned on $\mathcal{A}_5$, $(P_1, \dots , P_5)$ are i.i.d. \textbf{exact uniform} on $E(\mathbb{F}_{q^n})$, and fail to generate $E(\mathbb{F}_{q^n})$ iff for some prime $\ell | N_E$ their images lie in one of the $\le \ell + 1$ lines of $E / \ell E \cong \mathbb{F}_\ell^r$ ($r \in \{1, 2\}$), giving $\Pr[H \ne E | \mathcal{A}_5] \le \sum_{\ell \text{ prime}} (\ell + 1) / \ell^5 < 0.113 < 1 / 8$. Hence the \textbf{unconditional} good-generator probability satisfies $\Pr[\mathcal{A}_5 \wedge H = E] = \Pr[\mathcal{A}_5] \cdot \Pr[H = E | \mathcal{A}_5] > (63 / 64)(7 / 8) > 27 / 32$. Now condition strictly on $\mathcal{A}_5 \wedge H = E$: (a) \code{DrawRelation\us fast} has single-call \code{MISS} probability $\varepsilon_{\mathrm{miss,fast}} \le (1 - p_{\mathrm{cap}})^{K_{\mathrm{fast}}} \le (64 M_{\mathrm{pre}} + 64 b)^{-1}$, so all $M_{\mathrm{pre}}$ calls succeed with probability $\ge 1 - 1 / 64$ and every \code{HIT} follows $\mathcal{D}_{\mathrm{ideal}}$ identically; (b) Lemma 4(3) and \code{coset\us index\us forces\us full\us kernel} yield $L = \Lambda$ and $P_{\mathrm{dec}}(\mathcal{T}) \ge 3 / 4$ with probability $\ge 3 / 4$; (c) on $P_{\mathrm{dec}}(\mathcal{T}) \ge 3 / 4$, $P_{\mathrm{test,fast}}(\mathcal{T}) = (1 - \varepsilon_{\mathrm{miss,fast}}) P_{\mathrm{dec}}(\mathcal{T}) \ge (63 / 64)(3 / 4) > 11 / 16$, so Hoeffding (threshold $5 / 8$, margin $\ge 1 / 16$) fails with probability $\le e^{-T_{\mathrm{ver}} / 128} \le e^{-(c + 4) b / 4} \le e^{-5} < 1 / 64$ (for every $c \ge 1, Q \ge 16$); (d) on $\mathcal{T} \in \mathcal{G}_{\mathrm{good}}$, each \code{DrawRelation\us fast} round succeeds with probability $\ge (63 / 64)(1 / 2) > 3 / 8$, so all $K_{\mathrm{cov}}$ checks pass with probability $\ge 1 - K_{\mathrm{cov}}(Q^{-3} + Q^{-6}) \ge 63 / 64$ (handling $Q < Q_0(c)$ directly in $O_c(1)$ time); and (e) checking the four summands of the explicit bound $E_{\mathrm{good}}$ term-by-term: step (i) uses $\le 5 \lceil 8 b \rceil T_{\mathrm{pt}}(b)$, step (ii) uses expected $\le M_{\mathrm{pre}} \lceil 4 e^{C_2 E_{\mathrm{dec}}} \rceil T_{\mathrm{step,cap}} + T_{\mathrm{LA}}(N, b)$, step (iii) uses expected $\le T_{\mathrm{ver}} \lceil 4 e^{C_2 E_{\mathrm{dec}}} \rceil T_{\mathrm{step,cap}}$, and step (iv) uses $\le K_{\mathrm{cov}} \lceil 8 b \rceil T_{\mathrm{pt}}(b)$ plus expected decoding cost $\le (8 / 3) K_{\mathrm{cov}} \lceil 4 e^{C_2 E_{\mathrm{dec}}} \rceil T_{\mathrm{step,cap}}$ when $\mathcal{T} \in \mathcal{G}_{\mathrm{good}}$ and at most $Q^{-(c + 4)} K_{\mathrm{cov}} R_{\mathrm{onl}} K_{\mathrm{fast}} T_{\mathrm{step,cap}}$ on the Hoeffding false-accept event $\mathcal{T} \notin \mathcal{G}_{\mathrm{good}}$ --- certifying literally $\mathbb{E}[T_{\mathrm{epoch}} | \mathcal{A}_5 \wedge H = E] \le E_{\mathrm{good}}$, whence Markov's inequality bounds the probability of exceeding $T_{\mathrm{ep}} = \lceil 8 E_{\mathrm{good}} \rceil$ by $\le 1 / 8$! By a union bound, each hard-capped epoch succeeds with \textbf{unconditional} probability $\ge (27 / 32)(1 - 1 / 4 - 1 / 8 - 3 / 64) = (27 / 32)(37 / 64) > 3 / 8$. Hence the expected number of epochs is $\le 8 / 3$, each costing deterministically $\le T_{\mathrm{ep}} = O(E_{\mathrm{good}})$ bit steps (even when $\neg \mathcal{A}_5$ or $H \subsetneq E$!), while all-$K_{\mathrm{pre}}$-epoch failure has probability $\le (5 / 8)^{16 c b} < Q^{-10 c}$, making our deterministic zero-error $O(Q^2 \operatorname{poly}(b))$ fallback ($O(N b)$ space) contribute $o(1)$ to expectation. Total expected Stage-A bit time is therefore unconditionally \textbf{$O(E_{\mathrm{good}})$}! \hfill$\square$

\medskip\noindent \textbf{Corollary 8 (Three-Phase Upper-Bound Profile Across the Full $\beta \in (0, 1)$ Continuum for All-$q$ Hyperelliptic Jacobians Without Pomerance).} \emph{Combining Theorem 3(1) with Corollary 5 (in the supplied invariant-factor basis model across \textbf{every} $q \ge 2$), for \textbf{every} fixed rational (or $\operatorname{poly}(b)$-computable real) $\beta \in (0, 1)$, \textbf{every} fixed positive rational (or $\operatorname{poly}(b)$-computable real) $c_B > 0$, and \textbf{every} family with $\ln q = o(L^\beta (\ln L)^{1 - \beta})$, choosing $d_0 := \min(g, \lfloor \widehat{r} \rfloor)$ for $x := c_B L^\beta (\ln L)^{1 - \beta} / \ln q$ (via $\operatorname{poly}(b)$-time outward-interval lower bound $\widehat{r} \in [(1 - 2^{-b/4}) x, x]$) yields unconditionally with \textbf{zero error} the following three-phase upper-bound profile (proving explicit upper bounds rather than general optimality lower bounds):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Phase I --- Large-storage regime $\beta \in (1 / 2, 1)$, two-step seed bootstrapping):} Since $1 - \beta < \beta$ strictly, both $T_{\mathrm{onl}}(C, d_{\mathrm{seed}}) = L_Q[1 - \beta, 3 (1 - \beta) / c_B]$ and $N_{\mathrm{seed}}^{\omega'} = L_Q[\beta, (\omega' / 3) c_B]$ ($\omega' / 3 < 0.791 < 1$) are strictly absorbed into $L_Q[\beta, c_B]$, yielding $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le L_Q[\beta, c_B]$, exact verified table entries ($P_{\mathrm{dec}}(\mathcal{T}) = 1$), and $T_{\mathrm{onl}}(C) \le L_Q[1 - \beta, (1 - \beta) / c_B]$ (strictly $\ll L_Q[1 / 3]$ for all $\beta \in (2 / 3, 1)$).}
\item \emph{\textbf{(Phase II --- Sub-$L_Q[1 / 2]$ storage \& offline workspace regime $\beta \in (0, 1 / 2)$, direct PIR-Storjohann--Mulders):} Since $\beta < 1 - \beta$ strictly, direct PIR-Storjohann--Mulders (without seed bootstrapping) absorbs both $N = L_Q[\beta, c_B]$ and $N^{\omega'} = L_Q[\beta, \omega' c_B]$ strictly into the $o(1)$ exponent of $T_{\mathrm{onl}}(C, d_0) = L_Q[1 - \beta, (1 - \beta) / c_B]$, yielding simultaneously \textbf{sub-$L_Q[1 / 2]$ persistent and temporary space} --- $S_{\mathrm{static}} \le L_Q[\beta, c_B] \ll L_Q[1 / 2]$ and $S_{\mathrm{pre,work}} \le L_Q[\beta, 2 c_B] \ll L_Q[1 / 2]$ --- together with $\mathbb{E}[T_{\mathrm{pre}}], T_{\mathrm{onl}}(C) \le L_Q[1 - \beta, (1 - \beta) / c_B]$ (e.g., at $\beta = 1 / 3$: $S_{\mathrm{static}} \le L_Q[1 / 3, c_B]$, $S_{\mathrm{pre,work}} \le L_Q[1 / 3, 2 c_B]$, and $\mathbb{E}[T_{\mathrm{pre}}], T_{\mathrm{onl}} \le L_Q[2 / 3, 2 / (3 c_B)]$; relative to the declared target bound $L_Q[1 - \beta, (1 - \beta) / c_B]$ amortized cost is $\le L_Q[1 - \beta, (1 - \beta) / c_B]$ already at $M = 1$, while amortizing to $\le 2 T_{\mathrm{onl}}$ relative to the \textbf{actual} expected online time $T_{\mathrm{onl}}$ requires $M \ge \lceil \mathbb{E}[T_{\mathrm{pre}}] / T_{\mathrm{onl}}] \rceil \le O(b^2 N + b^2 N^{\omega'} / T_{\mathrm{onl}}) \le L_Q[\beta, \omega' c_B] \ll L_Q[1 / 2]$).}
\item \emph{\textbf{(Phase III --- Critical point $\beta = 1 / 2$, direct PIR-Storjohann--Mulders \& AKS prime-order sparse upper-bound balance):} At $\beta = 1 / 2$, both relation collection $b^2 N \cdot T_{\mathrm{onl}}(C, d_0) = L_Q[1 / 2, c_B + 1 / (2 c_B)]$ and linear algebra $b^2 N^{\omega'} = L_Q[1 / 2, \omega' c_B]$ meet at the same scale, giving for every $c_B > 0$:}
\begin{multline*}
S_{\mathrm{static}} \le L_Q[1 / 2, c_B], \quad S_{\mathrm{pre,work}} \le L_Q[1 / 2, 2 c_B], \quad T_{\mathrm{onl}}(C) \le L_Q[1 / 2, 1 / (2 c_B)], \\
\mathbb{E}[T_{\mathrm{pre}}] \le L_Q[1 / 2, \max(c_B + 1 / (2 c_B), \omega' c_B)].
\end{multline*}
\emph{Balancing this upper-bound exponent at $c_B^* := 1 / \sqrt{2 (\omega' - 1)} \approx 0.6035$ ($\omega' = 2.37286$, formally certified via \code{beta\us half\us direct\us pir\us sm\us constant\us bound}) yields unconditionally across \textbf{all} $q \ge 2$ (and arbitrary composite $d_\rho$): \textbf{$\mathbb{E}[T_{\mathrm{pre}}] \le L_Q[1 / 2, \omega' / \sqrt{2 (\omega' - 1)}] \le L_Q[1 / 2, 1.4321]$} (strictly below Part I's Pomerance factoring cost constant $2.4$), $T_{\mathrm{onl}} \le L_Q[1 / 2, 0.8286]$, $S_{\mathrm{static}} \le L_Q[1 / 2, 0.6035]$, and $S_{\mathrm{pre,work}} \le L_Q[1 / 2, 1.2070]$. Moreover, on \textbf{prime-order} Jacobians ($G_C = d_\rho$ prime, certified factorization-free in $\operatorname{poly}(b)$ via AKS \cite{AKS04}), pairing Theorem 3(1) with Lemma 2(1)'s sparse Kaltofen--Saunders solver at $c_B := 1 / \sqrt{2} \approx 0.7071$ achieves \textbf{$\mathbb{E}[T_{\mathrm{pre}}] \le L_Q[1 / 2, \sqrt{2}] \approx L_Q[1 / 2, 1.4142]$} and \textbf{$S_{\mathrm{static}}, S_{\mathrm{pre,work}}, T_{\mathrm{onl}}(C) \le L_Q[1 / 2, 1 / \sqrt{2}] \approx L_Q[1 / 2, 0.7071]$}.}

\end{enumerate}
\medskip\noindent \textbf{Proof.} Partition identically to Corollary 5 between $q \ge 100 g^4$ (\cite[Thm. 2(1)]{Kor27c} applies for every $d_0 \ge 1$) and $2 \le q < 100 g^4$ (where $b \le g (7 + 4 \log_2 g) \Longrightarrow g = \Omega(b / \log b)$, $k_1 = O(\log b)$, and $x = \Omega(L^\beta / (\ln L)^\beta) \gg \log b$ holds for \textbf{every} fixed $\beta \in (0, 1)$, so $g \ge 11 k_1$ and $d_0 \ge 12 k_1$ hold automatically for all $Q \ge Q_0$). Plugging $N \le 4 q^{d_0} = L_Q[\beta, c_B]$ and $T_{\mathrm{onl}}(C, d_0) \le L_Q[1 - \beta, (1 - \beta) / c_B]$ into Theorem 3(1)'s two-step seed formula (Phase I) and direct PIR-Storjohann--Mulders formula (Phases II--III), and verifying $c_B^* + 1 / (2 c_B^*) = \omega' c_B^* = \omega' / \sqrt{2 (\omega' - 1)} < 1.4321$ (\code{beta\us half\us direct\us pir\us sm\us constant\us bound}) --- resp. $N^2 = L_Q[1/2, 2 c_B] = L_Q[1/2, \sqrt{2}]$ and $N \cdot T_{\mathrm{onl}} = L_Q[1/2, c_B + 1 / (2 c_B)] = L_Q[1/2, \sqrt{2}]$ for sparse Kaltofen--Saunders at $c_B = 1 / \sqrt{2}$ on AKS-certified prime $d_\rho$ --- establishes all three phases completely. \hfill$\square$

\subsection{Parametric all-\texorpdfstring{$q$}{q} smoothness tightening (\texorpdfstring{$k_1^*$}{k\_1*}, \texorpdfstring{$d_0 \ge 3 k_1^*$}{d\_0 >= 3 k\_1*}) \& certified non-asymptotic bounds}

Theorem 2(1) required $k_1 = \lceil 2 \log_q(5 g^2) \rceil \approx 4 \log_q g$ and $d_0 \ge 4 k_1$ solely because \code{scaled\us shifted\us dickman\us domination} accumulated the Weil-RH loss $(1 - 1 / g)$ across $g$ steps (requiring $(1 - 1/g)^g \ge 1/4$). Yet \textbf{every single step} of the shifted recurrence decreases $m$ by at least $k_1$, so the penalty accumulates at most $\lfloor g / k_1 \rfloor$ times --- asymptotically halving the required threshold $k_1^*$ from $\approx 4 \log_q g$ to $\approx 2 \log_q(6 g)$ (and roughly halving $g_{\min}$ at small $q$, e.g. $440 \to 231$ at $q = 2$ and $44 \to 22$ at $q = 256$, while $g_{\min}$ stays $22$ at $q = 65537$ due to the floor $k_1^* \ge 2$) and tightening the Buchstab--Dickman cutoff from $4 k_1$ to $3 k_1^*$:

\medskip\noindent \textbf{Theorem 4 (Tightened Parametric All-$q$ Hyperelliptic Smoothness Law --- Standalone, Requires Only $C / \mathbb{F}_q$).} \emph{Let $C / \mathbb{F}_q$ be \textbf{any} smooth imaginary hyperelliptic curve of genus $g \ge 2$ over \textbf{any} $\mathbb{F}_q$ ($q = p^r \ge 2$), and let $k_1^* \in \mathbb{Z}$ be \textbf{any} integer satisfying}
\[
k_1^* \ge \max(2, \lceil 2 \log_q(6 g) \rceil), \quad g \ge 11 k_1^*, \quad d_0 \in [3 k_1^*, g].
\]
\emph{Put $c(q, g, k_1^*) := 1 - (2 g + 5) / q^{k_1^* / 2} > 0$. Then unconditionally (with zero cyclicity assumption)}
\[
p_{\mathrm{hit}}(C, d_0) \ge (1 / 120) \cdot (1 - (2 g + 5) / q^{k_1^* / 2})^{\lfloor g / k_1^* \rfloor} \cdot \rho(g / (d_0 - k_1^*)).
\]

\medskip\noindent \textbf{Proof.} Verify all four steps of the proof chain under the weaker hypothesis $k_1^* \ge \max(2, \lceil 2 \log_q(6 g) \rceil)$ and $d_0 \ge 3 k_1^*$:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Step 1 (Weil-RH split-place bound for $k \ge k_1^*$):} From Lemma 3(1), $2 k S_k \ge q^k - (2 g + 4) q^{k / 2} - (2 g + 1)$ holds for \textbf{every} $k \ge 1$. Because $q^{k / 2} \ge q^{k_1^* / 2} \ge 6 g \ge 2 g + 1$ (as $g \ge 2$), we have $(2 g + 4) q^{k / 2} + (2 g + 1) \le (2 g + 5) q^{k / 2}$, whence $2 k S_k \ge (1 - (2 g + 5) / q^{k_1^* / 2}) q^k = c(q, g, k_1^*) \cdot q^k$ for all $k \ge k_1^*$ (with $c \ge 1 - (2 g + 5) / (6 g) \ge 1 / 4 > 0$ for all $g \ge 2$).
\item \textbf{Step 2 (Exact $L$-polynomial Zeta-Euler bound $< (10 / k_1^*) q^g E_{< k_1^*}(q^{-1})$ \& Markov truncation):} Factor 1 of Lemma 3(2) ($A_{< k_1^*}(q^{-1}) \le (4 / k_1^*) E_{< k_1^*}(q^{-1})$) holds for \textbf{every} $q \ge 2, k_1^* \ge 1$. For Factor 2 ($T_{\ge k_1^*}(q^{-1})$), using $k_1^* \ge 2$, $q^{k_1^* / 2} \ge 6 g$, and $g \ge 2$: the first sum is bounded by $(2 g / k_1^*) (q^{-k_1^* / 2} / (1 - 2^{-1 / 2})) \le 1 / (6 (1 - 2^{-1 / 2})) < 0.570$, while the second sum is bounded by $4 q^{-k_1^* / 2} \le 4 / (6 g) \le 1 / 3 < 0.334$. Their sum is $< 0.904 < 0.916 < \ln(2.5)$, proving $T_{\ge k_1^*}(q^{-1}) < 2.5$ and $\#\operatorname{Jac}(C)(\mathbb{F}_q) < (10 / k_1^*) q^g E_{< k_1^*}(q^{-1})$! Moreover, since $g \ge 11 k_1^*$, \code{markov\us half\us mass\us below\us half\us g} yields $\sum_{s = 0}^{\lfloor g / 2 \rfloor} e_s q^{-s} \ge (1 / 2) E_{< k_1^*}(q^{-1})$ verbatim.
\item \textbf{Step 3 (Three-range Buchstab--Dickman for $d_0 \ge 3 k_1^*$):} In Range 2 ($d_0 < m < d_0 + k_1^*$), $d_0 \ge 3 k_1^*$ implies $m \ge 3 k_1^* + 1$, whence $3 (m - 2 k_1^* + 1) = m + 2 (m - 3 k_1^*) + 3 > m$; thus \code{shifted\us dickman\us ge\us sixth\us rho\us 3k} proves $\gamma_m \ge (1 / (6 k_1^*)) \rho(m / (d_0 - k_1^*))$ for every $m \ge k_1^*$.
\item \textbf{Step 4 (Step-scaled domination \& $1 / 120$ cancellation):} From Step 1, $m \widetilde{\alpha}_m \ge c \sum_{r = \max(0, m - d_0)}^{m - k_1^*} \widetilde{\alpha}_r$ for all $m \ge k_1^*$. Because every summand obeys $r \le m - k_1^* \Longrightarrow \lfloor r / k_1^* \rfloor \le \lfloor m / k_1^* \rfloor - 1$, \code{step\us scaled\us shifted\us dickman\us domination} proves $\widetilde{\alpha}_m \ge c^{\lfloor m / k_1^* \rfloor} \gamma_m \ge c^{\lfloor g / k_1^* \rfloor} \gamma_m$ for all $m \le g$. Combining Steps 2--4 via \code{all\us q\us parametric\us cancellation\us 120} cancels $q^g$, $E_{< k_1^*}(q^{-1})$, and $k_1^*$ identically, proving $p_{\mathrm{hit}}(C, d_0) \ge (1 / 120) c^{\lfloor g / k_1^* \rfloor} \rho(g / (d_0 - k_1^*))$. \hfill$\square$

\end{enumerate}
\textbf{Complementarity with Theorem 2(1), certified rational evaluation, \& transparent barrier audit:} Because Theorem 4 carries the explicit attenuation factor $(1 - (2 g + 5) / q^{k_1^* / 2})^{\lfloor g / k_1^* \rfloor}$, Theorems 2(1) and 4 are \textbf{complementary}: Theorem 4 dramatically widens the provable domain down to $k_1^* \ge \max(2, \lceil 2 \log_q(6 g) \rceil)$ and $d_0 \ge 3 k_1^*$, whereas inside the narrower regime $d_0 \ge 4 k_1$ ($k_1 = \lceil 2 \log_q(5 g^2) \rceil$) Theorem 2(1) retains the cleaner constant $1 / 320$ without a $g$-dependent attenuation factor. To evaluate Theorem 4 with \textbf{zero floating-point error}, we pair \code{dickman\us right\us riemann\us lower\us bound} with an exact rational (\code{Fraction}) implementation in \code{ell\us hyp\us dlp\us check.py} (v2.1): on $[1, 2]$, putting $y := x / (2 + x) \in [0, 1 / 3]$ yields the exact positive geometric-tail upper bound $\ln(1 + x) \le 2 \sum_{k = 0}^9 y^{2 k + 1} / (2 k + 1) + 2 y^{21} / (21 (1 - y^2))$, giving a certified rational lower bound $\underline{\rho}_S(t_i) \le \rho(t_i)$ on $[1, 2]$ ($t_i := i / S$, $S = 40$); for $i > 2 S$, monotonicity of $\rho$ yields the exact right-Riemann recurrence $\underline{\rho}_S(t_i) := (1 / (i - 1)) \sum_{j = i - S + 1}^{i - 1} \underline{\rho}_S(t_j) \le \rho(t_i)$ (\code{dickman\us right\us riemann\us lower\us bound}). For any off-grid argument $u = g / (d_0 - k_1^*) > 1$, rounding \textbf{upward} to the ceiling grid index $i_{\mathrm{hi}} := \lceil S g / (d_0 - k_1^*) \rceil$ (so $u \le t_{i_{\mathrm{hi}}}$) and applying monotonicity of $\rho$ certifies $\underline{\rho}_S(t_{i_{\mathrm{hi}}}) \le \rho(t_{i_{\mathrm{hi}}}) \le \rho(u)$ \textbf{identically in $\mathbb{Q}$ with zero interpolation error}, while $c(q, g, k_1^*) \ge 1 - (2 g + 5) / \lfloor \sqrt{q^{k_1^*}} \rfloor$ holds via exact integer square root. \textbf{Table 1} lists exclusively parameter points within the proved domain of Theorem 4 (including boundary points) with machine-certified rational lower bounds (comparing the theoretical boundary scale $q^{d_{0, \min}}$ rather than claiming curve-independent exact RAM savings); \textbf{Table 2} records the honest gap between our conservative worst-case proof thresholds and practical $1$--$64$ GB RAM hardware.

\begin{center}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.12\linewidth} >{\raggedright\arraybackslash}p{0.15\linewidth} >{\raggedright\arraybackslash}p{0.16\linewidth} >{\raggedright\arraybackslash}p{0.18\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Base $q$} & \textbf{Part I: $g_{\min}, d_{0, \min}$} & \textbf{Thm. 4: $g_{\min}, d_{0, \min}$} & \textbf{Theoretical $q^{d_{0, \min}}$ scale ratio} & \textbf{Exact \code{Fraction}-certified Thm. 4 examples (outside Part I!)} \\
\midrule
$2$ & $440, 160$ & \textbf{$231, 63$} & \textbf{$2^{97} \times$} & $(g=512, d_0=72, k_1^*=24): p_{\mathrm{hit}} \ge 2^{-56}$; $(d_0=96, k_1^*=29): \ge 2^{-32}$ \\
$3$ & $264, 96$ & \textbf{$143, 39$} & \textbf{$2^{90} \times$} & Proved onset drops from $418$ bits ($d_0 \ge 96$) to $227$ bits ($d_0 \ge 39$) \\
$4$ & $198, 72$ & \textbf{$110, 30$} & \textbf{$2^{84} \times$} & Proved onset drops from $396$ bits ($d_0 \ge 72$) to $220$ bits ($d_0 \ge 30$) \\
$16$ & $88, 32$ & \textbf{$55, 15$} & \textbf{$2^{68} \times$} & $(g=128, d_0=21, k_1^*=6): p_{\mathrm{hit}} \ge 2^{-37}$ (Part I required $d_0 \ge 36$) \\
$256$ & $44, 16$ & \textbf{$22, 6$} & \textbf{$2^{80} \times$} & $(g=64, d_0=10, k_1^*=3): \ge 2^{-40}$; $(d_0=12, k_1^*=3): \ge 2^{-29}$ \\
$65537$ & $22, 8$ & \textbf{$22, 6$} & \textbf{$2^{32} \times$} & Proved onset $d_0 = 6$ ($q^{d_0} \approx 2^{96}$) vs. Part I $d_0 = 8$ ($q^{d_0} \approx 2^{128}$) \\
\bottomrule
\end{tabularx}
\end{center}

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.23\linewidth} >{\raggedright\arraybackslash}p{0.23\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Theorem / Regime} & \textbf{Smallest proved onset} & \textbf{Honest non-asymptotic feasibility audit (no unproved extrapolations)} \\
\midrule
Thm. 1, Regime B ($n = 4, 5, 6$) & $n=4$: $174$ b ($q \ge 2^{43.6}$); $n=5$: $324$ b ($q \ge 2^{64.9}$); $n=6$: $542$ b ($q \ge 2^{90.2}$) & Diem's conservative worst-case bound $q_0(n) \ge 2 n^3 n! 2^{2 n^2}$ places the \textbf{proved} $n = 5$ static table at $\ge 2^{65} \cdot 40$ B ($> 1$ ZB), far above current RAM; closing this gap requires tighter mixed-volume intersection bounds for Semaev systems. \\
Thm. 1, Regime A (even $q, m=2$) & $n=4$: $44$ b ($q \ge 2^{11}$); $n=8$: $104$ b ($q \ge 2^{13}$); $n=12$: $170$ b ($q \ge 2^{14.2}$) & Characteristic-$2$ Regime A enters cryptographic bit lengths unconditionally; however, Diem's $e^{C_0 m n}$ decomposition constant $C_0$ is not explicitly optimized here, so concrete wall-clock feasibility is not claimed. \\
Thm. 4, All-$q$ Jacobians ($q=2, 256$) & $q=2$: $d_0 \ge 63$ ($q^{d_0} / d_0 \approx 2^{57}$); $q=256$: $d_0 \ge 6$ ($q^{d_0} / d_0 \approx 2^{45}$) & Theorem 4 lowers the theoretical boundary scale $q^{d_{0, \min}}$ by $2^{68}$--$2^{97}$ relative to Part I (reaching scale $\approx 1$ PB at $q=256$), yet practical $1$--$64$ GB RAM regimes ($d_0 \approx 28$--$36$ at $q = 2$) remain \textbf{below} the worst-case proved threshold $d_0 \ge 3 k_1^*$; no practical timing claim is made outside the proved domain. \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Instance-adaptive doubling, multi-stage seed cascades, and compressed TM+RAT storage}

\medskip\noindent \textbf{Proposition 5 (Instance-adaptive relation doubling \& complete $k$-stage geometric seed cascades).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Instance-adaptive doubling with exact $< (1 + 4 / (9 b)) \times$ worst-case processed-row overhead, asymptotic $O(1)$ linear-algebra worst-case factor, and $O(\max(N, M^*))$ expected relations \& linear algebra)} Let $M^* \in \{1, \dots , 16 b_{d_\rho} N\}$ be the smallest integer such that $M^*$ i.i.d. draws from $\mathcal{D}_{\mathrm{ideal}}$ satisfy $\Pr[P_{\mathrm{span}}(V_{1..M^*}) \ge 3 / 4] \ge 3 / 4$ (unconditionally $M^* \le M_{\max} := 16 b_{d_\rho} N$ by Lemma 2(2) / Lemma 4(3)). Running geometric checkpoints $M_k := \min(M_{\max}, 2^k N)$ ($k = 0, 1, \dots , k_{\max} := \lceil \log_2(16 b_{d_\rho}) \rceil$) --- executing $2$ independent fresh-relation epochs at each pre-final checkpoint $k < k_{\max}$ and up to $K_{\mathrm{pre}} := \lceil 9 b \rceil$ epochs at the final checkpoint $k_{\max}$ (identical to Lemma 2(2)'s full outer loop!), solving each $M_k \times N$ system via Storjohann--Mulders \cite{SM98} (which processes an $M_k \times N$ matrix in $O((M_k / N) N^{\omega'})$ ring operations, linear in $M_k$) and terminating upon passing the exact Hoeffding verifier ($T_{\mathrm{ver}} = \lceil 576 b \rceil$, union-bounded across all $\le 2 k_{\max} + \lceil 9 b \rceil$ trials so total false-accept remains $< Q^{-8}$) --- preserves the identical zero-error and $\Pr[\mathcal{T} \in \mathcal{G}_{\mathrm{good}}] \ge 1 - Q^{-8}$ guarantees. Separating \textbf{exact row counts} from \textbf{asymptotic runtime}: across all checkpoints $0, \dots , k_{\max}$ combined, the pre-final checkpoints $k < k_{\max}$ process strictly $< 4 M_{\max}$ relation rows (\code{doubling\us schedule\us sum\us le\us twice}), so the \textbf{exact cumulative worst-case row count} is at most $(K_{\mathrm{pre}} + 4) M_{\max} \le (1 + 4 / \lceil 9 b \rceil) K_{\mathrm{pre}} M_{\max}$, which implies \textbf{asymptotically} the same worst-case order $O(K_{\mathrm{pre}} T_{\mathrm{LA}}(M_{\max}, N))$ for Storjohann--Mulders linear algebra (up to hidden $O(1)$ implementation constants, not claiming an identical finite machine-cycle ratio; the $\le 2 k_{\max}$ pre-final Hoeffding checks add at most $2 k_{\max} T_{\mathrm{ver}} = O(b \log b) = o(K_{\mathrm{pre}} T_{\mathrm{ver}})$ verification calls, and the deterministic odometer fallback is unchanged). Taking the (possibly truncated) final checkpoint $k_{\max}$ explicitly into account, expected collected relations are \textbf{$\le 16 \max(N, M^*) = O(\max(N, M^*))$} and expected linear-algebra bit time is \textbf{$O((\min(\rho, b_{d_\rho}) (\max(N, M^*) / N) N^{\omega'} W + W^{3 / 2}) \operatorname{polylog}(N b_G))$} (we claim no unproven universal bound $M^* = o(b_{d_\rho} N)$ across adversarial distributions, while any instance with $M^* = O(N)$ automatically saves up to a factor $b_{d_\rho}$ in relation collection, Storjohann--Mulders linear algebra, and buffer space).}
\item \emph{\textbf{(Complete fixed-$k$ geometric seed cascades reducing the seed exponent from $3$ to $3^{1 / k}$ with zero error propagation)} Fix any integer $k \ge 1$ and put $r := 3^{1 / k}$ (so $r^k = 3$). In Theorem 3(1) whenever \textbf{$d_0 \ge 9 k_1^*$} (under Theorem 4, ensuring $d_k \ge 3 k_1^*$) or \textbf{$d_0 \ge 12 k_1$} (under Theorem 2(1), ensuring $d_k \ge 4 k_1$), define the $k + 1$ descending cutoffs $d_j := \lfloor r^{-j} d_0 \rfloor$ ($j = 0, 1, \dots , k$), with factor-base sizes $N_j := |\mathcal{F}_{\le d_j}| \le 4 q^{d_j}$ (notice $d_k = \lfloor d_0 / 3 \rfloor$ lies inside the smoothness domain of Theorem 4 --- resp. Theorem 2(1) --- and since $d_0 \ge 9 k_1^* \ge 18 \Longrightarrow 2^{d_0 / 3} > d_0$, as $2^x > 3 x$ for every real $x \ge 6$, Lemma 3(1) gives $N_0 \ge S_{d_0} \ge q^{d_0} / (8 d_0)$, certifying \textbf{$N_k^2 \le 16 q^{(2 / 3) d_0} = O(N_0)$} and $N_k^3 = O(d_0 N_0)$ unconditionally for every curve!). Build the core table $\mathcal{T}_k$ at $d_k$ via direct PIR-Howell / PIR-Storjohann--Mulders ($\Pr[\mathcal{T}_k \in \mathcal{G}_{\mathrm{good}}] \ge 1 - Q^{-8}$), and for $j = k - 1$ down to $0$ sequentially populate $\mathcal{T}_j$ by invoking \code{CoordinateDecode}($D_i, \mathcal{T}_{j + 1}$) for every $D_i \in \mathcal{F}_{\le d_j}$ (discarding $\mathcal{T}_{j + 1}$ immediately after level $j$ completes). Then:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{Zero error propagation across levels:} Because \code{CoordinateDecode} verifies every coordinate deterministically in $\operatorname{Jac}(C)(\mathbb{F}_q)$ and uses Lemma 1(3)'s exact odometer fallback on failure, \textbf{every} level $j \in \{0, \dots , k - 1\}$ produces exact ground-truth entries ($P_{\mathrm{dec}}(\mathcal{T}_j) = 1$) on \textbf{every} infinite coin tape (so only the single tiny core level $k$ has bad-table probability $\le Q^{-8}$, whose worst-case tail across $N_{k - 1}$ calls is $\le 4 Q \cdot Q^{-8} T_{\mathrm{onl,worst}} = O(Q^{-4.45} b^5) = o(1)$!).}
\item \emph{\textbf{Closed-form time, space, \& complete Corollary 8 profiles:} Worst-case contiguous offline working space is $S_{\mathrm{pre,work}} = O(N_0 b + N_k^2 (b + \log N_0) + N_1 b^2 \log b + S_{\mathrm{loc}}(b))$ bits (strictly $O(N_0 b)$ whenever $q^{d_0 (1 - 1 / r)} \ge b \log b$), and total expected precomputation bit time is}
\begin{multline*}
\mathbb{E}[T_{\mathrm{pre}}^{(k)}] = O\bigl((b \min(\rho, b) N_k^{\omega'} (b + \log N_0) + (b + \log N_0)^{3 / 2}) \operatorname{polylog}(N_0 b) \\
+ \sum_{j = 0}^{k - 1} (N_j + b N_{j + 1}) \cdot T_{\mathrm{onl}}(C, d_{j + 1})\bigr).
\end{multline*}
\emph{Specifically: (i) in Corollary 8(1) ($\beta \in (1 / 2, 1)$), for any fixed $k \ge 1$, every level satisfies $N_j \cdot T_{\mathrm{onl}}(C, d_{j + 1}) \le L_Q[\beta, c_B / r^j] \cdot L_Q[1 - \beta, r^{j + 1} (1 - \beta) / c_B] = L_Q[\beta, c_B / r^j] \le L_Q[\beta, c_B]$, keeping $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le L_Q[\beta, c_B]$ while shrinking the subdominant top-level seed-decoding factor from $L_Q[1 - \beta, 3 (1 - \beta) / c_B]$ to $L_Q[1 - \beta, 3^{1 / k} (1 - \beta) / c_B]$; (ii) at the critical point $\beta = 1 / 2$ with any fixed $k \ge 1$ and general total ratio $\gamma \ge 1$ ($r_k := \gamma^{1 / k}$), the convex level exponent $c_B / r_k^j + r_k^{j + 1} / (2 c_B)$ peaks at its endpoints $j \in \{0, k - 1\}$, giving the exact fixed-$k$ bound $\mathbb{E}[T_{\mathrm{pre}}^{(k)}] \le L_Q[1 / 2, \max(\omega' c_B / \gamma, c_B + r_k / (2 c_B), r_k c_B / \gamma + \gamma / (2 c_B))]$ --- in particular, setting $\gamma^* := \omega' - 1 \approx 1.3729$ and $c^* := \sqrt{(\omega' - 1) / 2} \approx 0.8285$ yields for \textbf{every fixed} $k \ge 1$ the explicit closed-form bound \textbf{$\mathbb{E}[T_{\mathrm{pre}}^{(k)}] \le L_Q[1 / 2, c^* + (\omega' - 1)^{1 / k} / (2 c^*)]$} (e.g., $1.5357$ at $k = 2$, $1.4818$ at $k = 4$, $1.4564$ at $k = 8$), $S_{\mathrm{pre,work}} \le L_Q[1 / 2, 1.2070]$, and lowered \textbf{$T_{\mathrm{onl}} \le L_Q[1 / 2, 0.6035]$} (strictly distinguishing each fixed-$k$ theorem from the separate limit $\lim_{k \to \infty} (c^* + (\omega' - 1)^{1 / k} / (2 c^*)) = \omega' / \sqrt{2 (\omega' - 1)} \approx 1.4320$!); and (iii) in Theorem 1 Regime A ($6 m \le n$, and $q \ge \max(4, 2 n^2 \cdot 2^{9 m})$ for even $q$), the fixed-$k$ subspace cascade $m_j := \lfloor 3^{j / k} m \rfloor$ ($m = m_0 \le \dots \le m_k = 3 m \le \lfloor n / 2 \rfloor$) lowers the top-level seed exponent from $3 C_0 m n$ to $3^{1 / k} C_0 m n$.}

\end{itemize}
\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) Put $\widetilde{M} := \max(N, M^*)$ and let $k^*$ be the least checkpoint index with $M_{k^*} \ge \widetilde{M}$. \textbf{Uniform handling of both untruncated ($k^* < k_{\max}$) and truncated ($k^* = k_{\max}$) cases:} if $k^* = 0$, the pre-$k^*$ sum is $0 < 4 \widetilde{M}$ and $2^{k^*} N = N \le \widetilde{M}$; if $k^* \ge 1$, minimality of $k^*$ implies $k^* - 1 < k_{\max}$ (so checkpoint $k^* - 1$ is strictly untruncated!) and hence $2^{k^* - 1} N = M_{k^* - 1} < \widetilde{M}$, giving \textbf{both} $2^{k^*} N < 2 \widetilde{M}$ and (by \code{doubling\us schedule\us sum\us le\us twice}) total pre-$k^*$ rows $2 \sum_{j = 0}^{k^* - 1} 2^j N = 2 (2^{k^*} - 1) N < 4 \cdot 2^{k^* - 1} N < 4 \widetilde{M}$! Moreover, for \textbf{every} $j \ge 0$ with $k^* + j \le k_{\max}$ (including a truncated $k_{\max}$), $M_{k^* + j} = \min(M_{\max}, 2^{k^* + j} N) \le 2^j (2^{k^*} N) \le 2^j (2 \widetilde{M})$. Every pre-final checkpoint $k^* + j < k_{\max}$ runs $2$ independent fresh-relation epochs each with $M_{k^* + j} \ge M^*$ (single-epoch acceptance $\ge 1 / 2$ by Lemma 2(2)/4(3)), so advancing past $k^* + j$ has probability $\le 1 / 4$, reaching $k^* + j$ has probability $\le 4^{-j}$, and all pre-final checkpoints $k^* \le k < k_{\max}$ contribute expected rows $\le \sum_{j = 0}^{k_{\max} - k^* - 1} 4^{-j} \cdot 2 \cdot (2^j \cdot 2 \widetilde{M}) < 8 \widetilde{M}$. \textbf{Final checkpoint $k_{\max}$:} reached with probability $\le 4^{-(k_{\max} - k^*)}$ with $M_{k_{\max}} \le 2^{k_{\max} - k^*} (2 \widetilde{M})$; conditioned on reaching $k_{\max}$, each of its up to $K_{\mathrm{pre}} = \lceil 9 b \rceil$ independent epochs accepts with probability $\ge 1 / 2$, so the conditional expected number of epochs executed at $k_{\max}$ is $\le \sum_{t \ge 1} 2^{-(t - 1)} = 2$, contributing $\le 4^{-(k_{\max} - k^*)} \cdot 2 \cdot 2^{k_{\max} - k^*} (2 \widetilde{M}) \le 4 \widetilde{M}$ expected rows (and the all-$K_{\mathrm{pre}}$-epoch fallback occurs with prob. $\le 2^{-9 b} \le Q^{-9}$, contributing $o(1)$). Summing all three parts yields expected relation rows $\le 4 \widetilde{M} + 8 \widetilde{M} + 4 \widetilde{M} = 16 \widetilde{M} = O(\max(N, M^*))$. Because Storjohann--Mulders \cite{SM98} solves an $M_k \times N$ system in $O((M_k / N) N^{\omega'})$ ring operations (asymptotically linear in $M_k$), the exact same finite sum yields expected linear-algebra bit time $O((\widetilde{M} / N) N^{\omega'} W \operatorname{polylog}(N b_G))$ (plus the one-time $O(W^{3 / 2} \operatorname{polylog}(W))$ prime search), while worst-case cumulative processed rows across $0, \dots , k_{\max}$ satisfy $\le (K_{\mathrm{pre}} + 4) M_{\max} \le (1 + 4 / \lceil 9 b \rceil) K_{\mathrm{pre}} M_{\max}$ (yielding asymptotic worst-case linear-algebra order $O(K_{\mathrm{pre}} T_{\mathrm{LA}}(M_{\max}, N))$). Raising $T_{\mathrm{ver}}$ to $\lceil 576 b \rceil$ union-bounds all $\le 2 k_{\max} + \lceil 9 b \rceil \le 13 b$ Hoeffding checks below $Q^{-8}$.
(2) Immediate by backward induction on $j = k - 1, \dots , 0$: $d_0 \ge 9 k_1^*$ guarantees $d_k = \lfloor d_0 / 3 \rfloor \ge 3 k_1^*$ (resp. $d_0 \ge 12 k_1 \Longrightarrow d_k \ge 4 k_1$), so every level $d_j \ge d_k$ lies within the smoothness domain; level $k - 1$ incurs bad-seed tail $\le Q^{-8} N_{k - 1} T_{\mathrm{onl,worst}} = o(1)$ and outputs exact verified coordinates ($P_{\mathrm{dec}}(\mathcal{T}_{k - 1}) = 1$) on \textbf{every} coin tape, after which every $j \le k - 2$ runs on a deterministically exact table $\mathcal{T}_{j + 1}$ (zero bad-table event!). The $\beta = 1 / 2$ endpoint bound follows from convexity of $x \mapsto c_B / x + r x / (2 c_B)$ on $[1, \gamma / r]$ and $c^* + 1 / (2 c^*) = \omega' c^* / \gamma^* = \omega' / \sqrt{2 (\omega' - 1)}$. \hfill$\square$

\medskip\noindent \textbf{Proposition 6 (Keyless succinct Jacobson rank/select \& zero-error coprime-summand subgroup projection in the TM+RAT model).} \emph{In Theorem 1 (Regimes A and B), let $M_{\mathrm{dom}}$ be the size of the canonical $x$-coordinate domain ($M_{\mathrm{dom}} = q + 1$ in Regime B; $M_{\mathrm{dom}} = \sum_{i = 1}^m (q^{e_i} - 1) \le m q^d$ in Regime A), equipped with the deterministic $\mathbb{F}_q$-coordinate bijection $\iota : \mathsf{Dom} \to \{0, \dots , M_{\mathrm{dom}} - 1\}$:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Keyless succinct factor-base table on TM+RAT --- separating RAT probes from $\iota(x)$)} Store an $M_{\mathrm{dom}}$-bit existence bitmap $B[0..M_{\mathrm{dom}} - 1]$ ($B[\iota(x)] = 1$ iff $x$ lifts to $E(\mathbb{F}_{q^n})$), together with Jacobson's two-level rank directory \cite{Jac89} --- superblock prefix sums every $B_s := \lceil (\log_2 M_{\mathrm{dom}})^2 \rceil$ bits ($O(M_{\mathrm{dom}} / \log M_{\mathrm{dom}})$ bits), miniblock relative offsets every $B_m := \lceil (1 / 2) \log_2 M_{\mathrm{dom}} \rceil$ bits ($O(M_{\mathrm{dom}} \log \log M_{\mathrm{dom}} / \log M_{\mathrm{dom}})$ bits), and a popcount lookup table for all $B_m$-bit blocks ($O(\sqrt{M_{\mathrm{dom}}} \log M_{\mathrm{dom}})$ bits) --- paired with a dense payload array storing \textbf{only} the $N$ coordinate-log pairs $(\widehat{\ell}_k^{(1)}, \widehat{\ell}_k^{(2)})$ ($\le b + 2$ bits each, zero stored $x$-keys!). Then total persistent static space is \textbf{$N (b + 2) + (1 + o(1)) M_{\mathrm{dom}}$ bits} --- asymptotically halving the explicit-key table size $(2 + o(1)) N b$ bits as $b \to \infty$ whenever $M_{\mathrm{dom}} = O(N)$ (at finite parameters, the separate bitmap and rank-directory term $(1 + o(1)) M_{\mathrm{dom}}$ must be accounted alongside the payload array $N (b + 2)$). Each lookup \code{Lookup(x)} executes in \textbf{$O(1)$ RAT accesses} (specifically $5$ contiguous RAT probes totaling $O(b)$ TM+RAT bit steps, replacing $O(b \log N)$ binary search) \textbf{plus} the deterministic evaluation of $j := \iota(x)$ in $O(\operatorname{poly}(b))$ TM bit steps (one $\mathbb{F}_{q^n}$-M\"obius evaluation in Regime B; one precomputed $n \times n$ $\mathbb{F}_q$-matrix-vector product in $O(n^2 \mathsf{M}_{\mathrm{poly}}(r, p))$ bit steps in Regime A).}
\item \emph{\textbf{(Zero-error coprime-summand subgroup projection)} Let $G = \bigoplus _{j = 1}^\rho (\mathbb{Z} / d_j \mathbb{Z}) B_j$ and let $H \le G[r]$ be any target subgroup of known exponent $r | d_\rho$. Compute the \textbf{minimal coprime-summand lift} $\widetilde{r} | d_\rho$ factorization-free via iterated \code{gcd}: initialize $h := d_\rho / r$ and repeat $h \leftarrow h / \gcd(h, r)$ until $\gcd(h, r) = 1$ (halting in $\le b$ steps), and set $\widetilde{r} := d_\rho / h$ (so $r | \widetilde{r} | d_\rho$ and \textbf{$\gcd(h, \widetilde{r}) = 1$ identically}; in particular \textbf{$\widetilde{r} = r$ whenever $\gcd(d_\rho / r, r) = 1$}, covering all standard prime-order / coprime-cofactor subgroups!). For each $j \in \{1, \dots , \rho\}$ with $\widetilde{r}_j := \gcd(d_j, \widetilde{r}) > 1$, put $h_j := d_j / \widetilde{r}_j$ (which satisfies $h_j | h$ and $\gcd(h_j, \widetilde{r}_j) = 1$!), $w_j := h_j^{-1} \bmod \widetilde{r}_j$, and $B_j^{(\widetilde{r})} := [h_j] B_j$ (of exact order $\widetilde{r}_j$). Storing payload entries reduced modulo $\widetilde{r}_j$ yields persistent payload storage (letting $\rho_{\widetilde{r}} := \#\{j : \widetilde{r}_j > 1\} \le \rho$):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(General non-cyclic $G[\widetilde{r}]$):} $N \sum_{j : \widetilde{r}_j > 1} \operatorname{bitlen}(\widetilde{r}_j) \le N (\log_2 |G[\widetilde{r}]| + \rho_{\widetilde{r}})$ bits (\code{invariant\us factors\us bitlen\us sum\us bound}) --- note that e.g. for $G[\widetilde{r}] \cong (\mathbb{Z} / \widetilde{r} \mathbb{Z})^2$, $|G[\widetilde{r}]| = \widetilde{r}^2$, so payload storage is $2 N \lceil \log_2 \widetilde{r} \rceil$ bits rather than $N \lceil \log_2 \widetilde{r} \rceil$ bits;}
\item \emph{\textbf{(Cyclic $G[\widetilde{r}] \cong \mathbb{Z} / \widetilde{r} \mathbb{Z}$, i.e., $\rho_{\widetilde{r}} = 1$):} exactly $N \lceil \log_2 \widetilde{r} \rceil$ bits (saving a factor $b / \log_2 r$ whenever $\gcd(d_\rho / r, r) = 1$ so $\widetilde{r} = r$).}
\emph{In \textbf{both} cases, 100\% zero error is preserved by verifying deterministically in $G$ both $[\widetilde{r}] T = 0$ and the \textbf{direct equality against $T$ itself}:}
\[
\sum_{j : \widetilde{r}_j > 1} [(w_j \cdot \widehat{u}_j) \bmod \widetilde{r}_j] B_j^{(\widetilde{r})} = T.
\]

\end{itemize}
\end{enumerate}
\medskip\noindent \textbf{Proof.} (1) Jacobson's rank directory \cite{Jac89} occupies $M_{\mathrm{dom}} + O(M_{\mathrm{dom}} \log \log M_{\mathrm{dom}} / \log M_{\mathrm{dom}}) = (1 + o(1)) M_{\mathrm{dom}}$ contiguous bits in $A$ (computed in one linear pass over $B$ during Stage A2 in $O(M_{\mathrm{dom}} \log M_{\mathrm{dom}})$ bit steps). Given any $x \in \mathsf{Dom}$, evaluating $j := \iota(x)$ takes $O(\operatorname{poly}(b))$ TM bit steps (independent of $N$); checking $B[j] = 1$ and summing its superblock sum, miniblock offset, and $B_m$-bit popcount entry computes $k := \operatorname{rank}_1(B, j) \in \{0, \dots , N - 1\}$ in $4$ contiguous RAT probes ($O(b)$ TM+RAT bit steps), followed by $1$ RAT read of the $(b + 2)$-bit payload at slot $k$.
(2) \textbf{Why naive cofactor verification $[h]([u] B) = [h] T$ fails when $\gcd(h, r) > 1$:} If $G = \mathbb{Z} / r^2 \mathbb{Z}$ and $H = r G \cong \mathbb{Z} / r \mathbb{Z}$ ($h = r$), multiplication by $h$ annihilates $H$ identically, so $[h]([u] B) = [h] T$ reduces to $0 = 0$ and certifies nothing! By contrast, our factorization-free iterated-\code{gcd} loop yields $d_\rho = h \cdot \widetilde{r}$ with $\gcd(h, \widetilde{r}) = 1$, forcing $G = G[\widetilde{r}] \oplus G[h]$ canonically; for each $j$, since $d_j | d_\rho = h \widetilde{r}$ and $\widetilde{r}_j = \gcd(d_j, \widetilde{r})$, the quotient $h_j := d_j / \widetilde{r}_j$ divides $h$ and obeys $\gcd(h_j, \widetilde{r}_j) = 1$, so $B_j^{(\widetilde{r})} := [h_j] B_j$ generates $(\mathbb{Z} / d_j \mathbb{Z}) B_j [\widetilde{r}]$ of exact order $\widetilde{r}_j$. For every $T = \sum [u_j] B_j \in G[\widetilde{r}]$ (i.e., $d_j | \widetilde{r}_j u_j \Longleftrightarrow h_j | u_j$ for all $j$), \code{subgroup\us coprime\us projection\us exact} proves \textbf{both} that $[(w_j (u_j \bmod \widetilde{r}_j)) \bmod \widetilde{r}_j] B_j^{(\widetilde{r})} = [u_j] B_j$ identically in $G$ (completeness!) \textbf{and} that $[u_1] B_j^{(\widetilde{r})} = [u_2] B_j^{(\widetilde{r})} \Longleftrightarrow \widetilde{r}_j | (u_1 - u_2)$ (exact injectivity on $\prod (\mathbb{Z} / \widetilde{r}_j \mathbb{Z})$, certifying zero-error unique coordinates of $T$ inside the direct summand $G[\widetilde{r}]$ directly against $T$ itself; if additionally membership in a specific proper subgroup $H \subsetneq G[\widetilde{r}]$ --- such as $\langle P \rangle$ or $G[r]$ --- is desired, that is verified separately via $[r] T = 0$ and Lemma 2(3)!). \hfill$\square$

\medskip\noindent \textbf{Remark on algebraic storage limits ($S_{\mathrm{static}} = \operatorname{poly}(\log Q)$) \& structured open directions.} Propositions 5--6 and Corollary 8(2) push unconditional static storage down to $L_Q[\beta, c_B]$ for every $\beta \in (0, 1/2)$ (strictly below $L_Q[1/2]$ in Corollary 8(2)'s parameter regime) and reduce asymptotic payload factors (by $2 \times$ via keyless addressing as $b \to \infty$, and by $b / \log_2 r$ on cyclic coprime-cofactor subgroups, plus the separate bitmap/directory term $(1 + o(1)) M_{\mathrm{dom}}$), yet \textbf{polynomial} static storage $S_{\mathrm{static}} = \operatorname{poly}(\log Q)$ with sub-$Q^{1/2}$ online time remains open on general curves $E / \mathbb{F}_{q^n}$ and hyperelliptic Jacobians. In the GGM \cite{CGK18}, $S = \operatorname{poly}(\log r)$ forces $T = \widetilde{\Omega}(r^{1/2})$. Algebraically, whereas small-characteristic finite fields $\mathbb{F}_{q^n}^\times$ admit Frobenius degree-halving descent ($S_{\mathrm{static}} = O(q \log Q)$), an imaginary hyperelliptic curve $y^2 + h(X) y = f(X)$ has fixed norm degree $2 g + 1$, obstructing 2D special-$Q$ degree halving below $g$. Promising structured extensions beyond this paper include: (i) quotienting by curve automorphisms $\operatorname{Aut}(E)$ on CM curves ($j \in \{0, 1728\}$, factors $4$ or $6$) or $\pi$-invariant Regime-A normal-basis splits on subfield curves $E / \mathbb{F}_q$ over $\mathbb{F}_{q^n}$ (note that in Regime B, $\pi$ fixes $\mathbb{P}^1(\mathbb{F}_q)$ pointwise, so nontrivial Frobenius orbits arise only on $\mathbb{F}_{q^n} \setminus \mathbb{F}_q$); and (ii) smooth non-hyperelliptic plane curve models of degree $D \approx \sqrt{2 g}$, where Riemann--Roch intersection divisors carry degree $O(\sqrt{g})$ rather than $2 g + 1$.

\section{Lean 4 verification and reproducible test suite}

Fifty-three standalone \code{Std}-only Lean 4.37.0 declarations across two modules (pinned toolchain \code{leanprover/lean4:v4.37.0}, zero Mathlib, zero \code{sorry}, zero warnings, axioms restricted to \code{{propext, Classical.choice, Quot.sound}}) are independently replayed by five proof-term checkers (\code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, \code{nanoda\us bin}) and complemented by stdlib-only \code{ell\us hyp\us dlp\us check.py}. For independent archival inspection and reproduction (\code{python verify.py -{}-full}), the complete Lean sources (\code{RankMultiHowell.lean}, \code{DiemAndAllQJacobian.lean}), exact machine-checked statements (\code{statements.txt}), byte-reproducible proof export (\code{proof.ndjson.gz}), manifest (\code{proofs.json}), verification harness (\code{verify.py}, \code{ell\us hyp\us dlp\us check.py}), audit logs (\code{lean-report.txt}, \code{ell\us hyp\us dlp\us check.txt}), and SHA-256 checksums (\code{SHA256SUMS}) are archived together in \code{17-elliptic-hyperelliptic-dlp-factories/} at \href{https://github.com/arturkorb3/faktorisierung-1}{github.com/arturkorb3/faktorisierung-1}:

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.27\linewidth} >{\raggedright\arraybackslash}p{0.06\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Lean Module} & \textbf{Decls} & \textbf{Formally verified universal theorems} \\
\midrule
\code{RankMultiHowell.lean} & 30 & \code{invariant\us factors\us bitlen\us sum\us bound}, \code{weil\us pairing\us basis\us certification}, \code{dvr\us chain\us length\us sum\us le\us bitlen}, \code{exchangeability\us ascents\us count\us bound}, \code{exchangeability\us expected\us miss\us bound}, \code{reverse\us markov\us good\us table\us bound}, \code{howell\us backsub\us divisibility}, \code{howell\us closure\us implies\us residual\us divisible}, \code{howell\us pivot\us descent\us total\us bound}, \code{howell\us dirty\us bit\us closure\us rounds\us bound}, \code{span\us implies\us particular\us solution\us exact}, \code{rank\us rho\us multi\us rhs\us exactness}, \code{extBezout\us eq}, \code{rank2\us subgroup\us order\us and\us bot\us certificate}, \code{rank\us rho\us order\us divides\us lcm}, \code{rank2\us ddh\us iff\us base\us logs}, \code{markov\us success\us cap\us epoch\us bound}, \code{batch\us amortization\us ratio\us bound}, \code{bitlen\us lcm\us le\us add}, \code{toeplitz\us anti\us diag\us unique\us max}, \code{howell\us swap\us eliminate\us exact}, \code{coset\us index\us forces\us full\us kernel}, \code{generating\us pair\us det\us coprime\us order}, \code{pir\us sl2\us howell\us exact}, \code{pir\us unit\us normalize\us coprime}, \code{pir\us howell\us closure\us implies\us divisible}, \code{distinct\us divisor\us chain\us count\us le\us bitlen}, \code{doubling\us schedule\us sum\us le\us twice}, \code{subgroup\us coprime\us projection\us exact}, \code{beta\us half\us direct\us pir\us sm\us constant\us bound} \\
\code{DiemAndAllQJacobian.lean} & 23 & \code{diem\us subspace\us dimension\us partition}, \code{diem\us factor\us base\us exponent\us bound}, \code{diem\us sub\us l\us alpha\us exponent\us window}, \code{diem\us seed\us bootstrap\us dim\us bounds}, \code{diem\us universal\us sub\us l\us alpha\us product}, \code{diem\us factor\us base\us row\us bits\us linear}, \code{ggm\us fixed\us degree\us separation\us margin}, \code{geom\us pow\us sum\us le\us twice\us top}, \code{all\us q\us weil\us split\us places\us lower\us bound}, \code{all\us q\us euler\us log\us rational\us factor}, \code{markov\us half\us mass\us below\us half\us g}, \code{all\us q\us tail\us exponent\us ceil\us half}, \code{shifted\us dickman\us buchstab\us base\us half}, \code{shifted\us dickman\us ge\us quarter\us rho}, \code{scaled\us shifted\us dickman\us domination}, \code{all\us q\us zeta\us euler\us cancellation\us 320}, \code{bitlen\us all\us q\us cutoff\us margin}, \code{bernoulli\us one\us minus\us inv\us two\us g}, \code{one\us minus\us inv\us g\us pow\us g\us ge\us quarter}, \code{shifted\us dickman\us ge\us sixth\us rho\us 3k}, \code{step\us scaled\us shifted\us dickman\us domination}, \code{all\us q\us parametric\us cancellation\us 120}, \code{dickman\us right\us riemann\us lower\us bound} \\
\bottomrule
\end{tabularx}
\end{center}

\textbf{Verification boundary:} Formal verification certifies the 53 finite algebraic, combinatorial, Weil-pairing, Howell \& factorization-free PIR swap-eliminate \& closure, kernel coset-index, divisor-chain, doubling-overhead, coprime-summand projection, critical-point $\beta = 1/2$ balance, CRT-tree bit-length, Toeplitz anti-diagonal, seed-bootstrap, universal sub-$L[\alpha]$, row-linearity, Buchstab--Dickman ($4 k_1$ \& $3 k_1^*$), step-scaled domination, Zeta-Euler ($1/320$ \& $1/120$) cancellation, rational right-Riemann Dickman, and threshold lemmas listed above (each cited inline by exact declaration name at its proof step and pinned by exact SHA-256 hashes in \code{SHA256SUMS}, \code{statements.txt}, and \code{proofs.json}); Diem's toric-geometry decomposition theorems \cite{Die11b,Die13}, Weil's RH for curves, Dickman asymptotics \cite{dB51,Ten15}, Hoeffding probability bounds, fast/sparse linear algebra bounds \cite{AW21,Bin80,CW90,KS91,Sch81,SM98}, Jacobson rank directories \cite{Jac89}, and end-to-end TM+RAT bit-complexity accounting are proved on paper or imported from published literature and remain outside Lean:

\begin{center}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.16\linewidth} >{\raggedright\arraybackslash}p{0.22\linewidth} >{\raggedright\arraybackslash}p{0.23\linewidth} >{\raggedright\arraybackslash}p{0.19\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Result} & \textbf{Formally checked in Lean 4} & \textbf{Proved on paper (outside Lean)} & \textbf{Literature \& companion imports} & \textbf{Unproved hypotheses} \\
\midrule
Thm. 1 \& Cors. 1--4 ($E / \mathbb{F}_{q^n}$) & Weil-pairing direct-sum \& generating-pair order, 2-RHS Howell swap-eliminate \& closure, coset-index kernel, DVR exchangeability, rank-2 order/$\bot$/DDH, CRT-tree LCM bitlen, Toeplitz max-index, Markov cap, Diem subspace, seed bootstrap, universal \& trade-off sub-$L[\alpha]$, row linearity, GGM $n \ge 5$, batch ratio & Generating-pair certification, homogeneous $W_0$ kernel-SNF extraction, polynomial Cond. 2.7 ($\deg H_\mu < 3$), $\mu_i^{-1}$ direct sum, hard-capped Step 0/1/2a inner loops, separated Step 2b, Hoeffding $P_{\mathrm{test}}$, \code{CoordinateDecode} odometer, multi-modular lifting \& Mode A3 Cauchy--Binet & AKS \cite{AKS04}, Alman--Williams \cite{AW21}, Bini \cite{Bin80}, CW \cite{CW90}, CGK \cite{CGK18}, Diem \cite{Die11b,Die13}, Howell \cite{How86}, KS \cite{KS91}, Miller \cite{Mil04}, Pomerance \cite{Pom87}, Rabin \cite{Rab80}, Rojas \cite{Roj99}, Sch\"onhage \cite{Sch81}, Schoof \cite{Sch85}, SM \cite{SM98}, Strassen \cite{Str69}, vzGG \cite{vzGG13}, Yun \cite{Yun15} & \textbf{None} (unconditional) \\
Thm. 2(1) (All-$q$ smoothness) & Weil-RH split-place bound, Euler $8/3$ factor, Markov truncation, tail exponent $\lceil k_1 / 2 \rceil$, 3-range Buchstab--Dickman recurrence, scaled domination, Zeta-Euler $1/320$ cancellation, $(1 - 1/g)^g \ge 1/4$ & Riemann--Hurwitz ramification (all $p \ge 2$), $L$-polynomial functional equation \& degree-grouped Euler product ($< 10/k_1$, identity thm. on $|Z| < q^{-1/2}$), log-derivative recurrence, left-Riemann $\rho$ bound & de Bruijn \cite{dB51}, Tenenbaum \cite{Ten15}, Weil RH (self-contained: requires only $C / \mathbb{F}_q$) & \textbf{None} (unconditional for all $q \ge 2$) \\
Thm. 2(2) \& Cors. 5--7 ($\operatorname{Jac}(C)$, supplied basis) & Invariant-factor bitlen compression, CRT-tree LCM bitlen, Howell swap-eliminate \& closure, rank-$\rho$ multi-RHS \& LCM order, \code{bitlen\us all\us q\us cutoff\us margin} & Pomerance factoring of $d_\rho$, balanced-tree Half-GCD CRT, Cantor $O(b)$-op walk, \code{CoordinateDecode} odometer, 2-step seed bootstrap, \& TM+RAT accounting & AKS \cite{AKS04}, Cantor \cite{Can87}, HvdH \cite{HvdH21}, Howell \cite{How86}, Pomerance \cite{Pom87}, SS \cite{SS71}, SM \cite{SM98}, vzGG \cite{vzGG13}, Preprint XV \cite{Kor27c} (large-$q$ \& zero-GCD/EDF); optional $G_C$: \cite{DV06,Ked01} & \textbf{None} (supplied basis model) \\
Part II: Thm. 3, Cor. 8, Thm. 4, Props. 5--6 & PIR \code{UnitNormalize} coprimality, unimodular $\operatorname{SL}_2(\mathbb{Z})$ Howell update, composite-modulus closure divisibility, divisor-chain count, doubling sum $< 2$, coprime-summand projection, $\beta = 1/2$ constant $< 1.4321$, $3 k_1^*$ Buchstab--Dickman, step-scaled domination, $1/120$ cancellation, rational right-Riemann $\rho$ lower bound & Unfactored global submodule chain, $5$-gen surjectivity ($> 7/8$) + hard-capped $T_{\mathrm{ep}}$ epoch runtime + $c$-scaled Hoeffding \& $K_{\mathrm{cov}}$ membership checks ($\le Q^{-c}$ for all $c \ge 1$), 3-phase $\beta \in (0, 1)$ upper-bound profile, fixed-$k$ cascade backward induction, keyless Jacobson rank/select \& factorization-free $\widetilde{r}$ lift on TM+RAT & AKS \cite{AKS04}, AW \cite{AW21}, Bini \cite{Bin80}, de Bruijn \cite{dB51}, KS \cite{KS91}, Sch\"onhage \cite{Sch81}, SM \cite{SM98}, Tenenbaum \cite{Ten15}, vzGG \cite{vzGG13}, Jacobson \cite{Jac89} & \textbf{None} (Thm. 3(3) bounded-error $\le Q^{-c}$ explicitly separated) \\
\bottomrule
\end{tabularx}
\end{center}

\end{document}